\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{hatwider}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{sea}{HTML}{006680}
\definecolor{clay}{HTML}{B13F10}
\definecolor{purple}{HTML}{6C4C98}
\definecolor{graphite}{HTML}{374454}
\colorlet{faInk}{graphite}
\colorlet{faLow}{sea}
\colorlet{faHigh}{clay}
\colorlet{faMark}{purple}
\colorlet{faRule}{faInk!59}

\tikzset{
  fa picture/.style={x=1mm,y=1mm,font=\small,text=faInk,draw=faInk,
    line width=.61pt,line cap=round,line join=round,
    >={Stealth[length=2.0mm,width=1.5mm]},
    every node/.style={draw=none,inner sep=1pt,outer sep=.2pt}},
  fa label/.style={font=\small},
  fa head/.style={font=\small\bfseries},
  fa map/.style={->,line width=.8pt},
  fa thin/.style={line width=.53pt},
  fa heavy/.style={line width=1.13pt},
  fa dash/.style={dash pattern=on 3.4pt off 2.5pt},
  fa rule/.style={draw=faRule,line width=.55pt},
  fa guide/.style={draw=faRule,line width=.5pt,densely dashed},
  fa axis/.style={->,draw=faInk,line width=.59pt},
  fa mark/.style={draw=faMark,line width=.95pt}
}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered,
pdftitle={Exact slow manifolds for fast reactions on the three-torus},
pdfauthor={Haibo Lu}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\ep}{\varepsilon}
\newcommand{\TT}{\mathbb T}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}

\newcommand{\D}{\mathrm D}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert#1\rVert}
\newcommand{\noo}[2]{\lVert#1\rVert_{#2}}
\newcommand{\sz}[1]{\lvert#1\rvert}
\newcommand{\CS}{C_{*}}

\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathcal V}
\newcommand{\scrC}{\mathcal C}

\newcommand{\op}{\operatorname}
\newcommand{\Sym}{\operatorname{sym}}
\newcommand{\wid}{\operatorname{wd}}
\newcommand{\partlab}[1]{\par\noindent\textbf{(#1)}\enspace}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\step}[2]{\head{Step #1. #2}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Exact slow manifolds for fast reactions]{Exact slow manifolds for fast reactions on the three-torus}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{2 January 2027}

\begin{document}
\begin{abstract}
We construct locally invariant slow manifolds for nonlinear fast reactions
on the cubic three-torus. Low modes of the slow field give coordinates
even when every Laplacian cutoff fails the classical gap test. Let the
reaction time $\ep\to0$ and the last retained energy $n\to\infty$, with
$\ep n\to\theta$ below the fast decay rate. On fixed balls it suffices
that the symmetric part of a spatially averaged response matrix have
eigenvalue spread uniformly below three. We prove $C^1$ convergence
from $H^4$ balls into $H^2$. For graphs through zero with uniformly
bounded slopes, uniform local normal domination is possible precisely
when the averaged response eigenvalues at zero have real parts of
spread $s<3$. The supremum of relative exponents over cuts and
neighborhoods is then $3-s$. For homogeneous reactions any fraction in
$(0,1)$ of the fast rate can be the sharp limiting product for uniformly
bounded, uniformly Lipschitz invariant graphs on a fixed ball.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Consider a fast reaction with relaxation time $\ep>0$ coupled to a diffusing
slow field. On the cubic three-torus $\TT^3=(\RR/2\pi\ZZ)^3$ we study
\begin{equation}\label{eq:pde}
 \begin{aligned}
 u_t&=d\Delta u+A(\xi)u+\ep^{-1}f(\xi,u,v),\\
 v_t&=\Delta v+g(\xi,u,v).
 \end{aligned}
\end{equation}
Here $d>0$, $\xi$ is the spatial point and both fields may be vector
valued. We assume smooth coefficients, an equilibrium at zero and
a smooth branch $u=h(\xi,v)$ of $f=0$ through zero. Along it the
eigenvalues of $f_u$ have real parts at most $-a<0$. The formal
limit is
\begin{equation}\label{eq:red}
 v_t^0=\Delta v^0+g(\xi,h(\xi,v^0),v^0),\qquad u^0=h(\xi,v^0).
\end{equation}
How much of $v$ can one prescribe freely on an invariant
manifold of \eqref{eq:pde}? The difficulty is visible even in a
constant-coefficient linearization. A sufficiently short wave of
the slow field can decay faster than the constant mode of the fast
field.

To split the slow field by decay rate, Hummel and Kuehn \cite[\S5]{HK}
introduced a second parameter. Kuehn and Sulzbach
\cite[Theorem~3.1 and \S3.1]{KS} constructed slow manifolds for fast reactions
under a spectral-gap condition, and in \cite[\S4, p.~34]{KS} they asked for
existence results and counterexamples when that condition fails.
Here the free coordinates are the \emph{current} Fourier coefficients of
$v$ with energy $|k|^2\le n$, including every multiplicity. The manifold
prescribes $u$ and the remaining coefficients of $v$. On
the cubic three-torus, the largest gap between consecutive represented energies
is three. We exhibit genuinely coupled nonlinear systems for which the spectral-gap
test in \cite[(Y7), (3.1)]{KS} fails at every cutoff of the slow Laplacian on
the Sobolev scale $Y_j=H^{2+2j}$, $0\le j\le1$, with equal weights on the
components.

\subsection{The response at the last retained energy}
Under slow diffusion alone, a perturbation in a Fourier mode of energy $n$
decays like $e^{-nt}$. Freezing the reaction derivatives on the critical branch,
we seek the leading fast response $\delta u=K_\theta\delta v$ at
$\theta=\ep n$ to a mode with
$\delta v_t=-n\delta v$. After multiplication by $\ep$, the frozen fast
equation includes the lower order term $\ep A K_\theta\delta v$.
The leading balance is
$-\theta K_\theta=-d\theta K_\theta+f_u K_\theta+f_v$. Thus we set
\begin{equation}\label{eq:transfer}
 \theta=\ep n,\qquad
 K_\theta=\big((d-1)\theta I-f_u\big)^{-1} f_v,\qquad
 M_\theta=g_v+g_u K_\theta .
\end{equation}
For $d=1$ or $\theta=0$, differentiation of $f(\xi,h(\xi,v),v)=0$
gives $K_\theta=h_v$. For unequal diffusivities these matrices can
differ at positive $\theta$, and the linearization of \eqref{eq:red}
alone may give an incorrect test.

For a real square matrix $B$, define its symmetric part and symmetric width by
\[
 \Sym B=(B+B^{\mathsf T})/2,\qquad
 \wid B=\lambda_{\max}(\Sym B)-\lambda_{\min}(\Sym B),
\]
and denote spatial averaging over $\TT^3$ by $\avg{\cdot}$. Let $\theta$ range
over a closed interval of positive length in $[0,a)$ and let $v$ range over a
fixed closed $H^4$ ball around zero inside the domain of the branch $h$. Our
first main result (Theorem~\ref{thm:graphs}) shows that the averaged width
condition
\begin{equation}\label{eq:introtest}
 \sup_{\theta,v}\wid\avg{M_\theta(\xi,v(\xi))}<3
\end{equation}
suffices for the existence of a locally invariant $C^1$ graph over the retained
modes on each strictly smaller ball, together with its exact reduced flow.
The scalar and skew-symmetric parts of the average and the spatial
oscillations of $M_\theta$ can all be large. For a scalar slow field the test
is automatic. The construction works for every sufficiently large $n$ in
an arithmetic progression and every $\ep>0$ with $\ep n$ in the interval.
For each sufficiently small $\ep$ we can therefore place $\ep n$ within
$O(\ep)$ of any prescribed interior point.

In Theorem~\ref{thm:limits} we compare solutions on the graph with
solutions of \eqref{eq:red}, pairing each initial slow field in a fixed
$H^4$ ball with its low-mode projection. On common bounded time intervals
inside the chart, the error in $H^2$ is $O(\ep+n^{-1})$, also for
Fr\'echet derivatives from $H^4$. The projected slow flow has this
accuracy even in $H^4$ from time zero.

To approximate the full graph in $H^4$, we apply the correction
$K_{\ep|k|^2}-h_v$ to each retained wave at the current field. With
unequal diffusivities and a branch depending on $v$, comparison with
$h$ alone can require a loss of exactly two derivatives for an $O(\ep)$
error (Proposition~\ref{prop:loss}). As $\ep\to0$, $n\to\infty$ and
$\ep n\to\Theta$ in the strict region of \eqref{eq:introtest}, we can
attain the least limiting $H^4$ derivative error at zero on \emph{retained}
increments. By Corollary~\ref{cor:min} this is the maximum of the
pointwise operator norm of $K_\rho(\xi,0)-h_v(\xi,0)$ over $\xi$ and
$0\le\rho\le\Theta$. We obtain the corresponding sharp local Lipschitz
error at every slow field in the ball. Propositions~\ref{prop:point}
and~\ref{prop:general} also give pointwise necessary conditions for
graphs over the entire slow field.

Equality in \eqref{eq:introtest} can rule out even a local Lipschitz graph germ
at an equilibrium, as Theorem~\ref{thm:sharp} demonstrates. For one
system with $d=1/2$, the supremum of the width over $v$ for $0\le\theta<1$
equals $5/3+(1-\theta/2)^{-1}$. We construct exact graphs with $\ep n\to1/2$ from
below. Conversely, every uniformly bounded, uniformly Lipschitz family of
locally invariant graphs on the same ball must eventually satisfy
$\ep(n-2)<1/2$ as $n\to\infty$ and $\ep\to0$. The upper bound
requires no attraction. Near the threshold, two Fourier modes of the
linearization resonate. An arbitrarily small nonzero coupling between
them suffices for the obstruction.

For larger cuts we also use the pole of the \emph{leading} response
$K_\rho$ at scaled energy $\rho=2$ at the zero equilibrium of this
example. If $\ep N\ge2$, some retained energy $i\le N$ satisfies
$0\le2-\ep i\le3\ep$. Proximity to the pole suffices even with the
lower order terms of the linearized system present.
Corollary~\ref{cor:hom} realizes the same sharp transition for
spatially homogeneous reactions at nonconstant equilibria. For every
$0<d<1$ we can prescribe any threshold strictly between zero and the
fast stability rate.

For normal domination we obtain an exact local criterion. Fix a limiting
product $\ep n\to\theta_0$ strictly below the weakest pointwise fast
decay rate at zero, with $\ep\to0$ and $n\to\infty$. Let $s(\theta_0)$
denote the spread of the real parts of the eigenvalues of
$\avg{M_{\theta_0}(\xi,0)}$. By Theorem~\ref{thm:optimal}, we can choose
cuts and a fixed neighborhood supporting locally invariant $C^1$ graphs
through zero with uniformly bounded slopes and uniform exponential normal
domination precisely when $s(\theta_0)<3$. The supremum of relative
exponents over these choices is then $3-s(\theta_0)$. The Jordan block
in Section~\ref{sec:optimal} shows that the supremum need not be attained.
For sufficiency we choose an inner product on the slow fields before
applying \eqref{eq:introtest}. For necessity we construct an approximate
normal mode and a dual test on tangent vectors. This requires only two
suitably directed waves near each cut, even when averaging on the full
band fails. For one reaction on a fixed ball, \eqref{eq:threebounds}
relates the optimal rate to the least limiting derivative error at zero.

\subsection{Spatial averaging and fast relaxation}
Mallet-Paret and Sell \cite{MS} constructed inertial manifolds for scalar
reaction--diffusion equations on the cube by spatial averaging. Near
suitable large energies, multiplication by a smooth function, compressed to a
band of Fourier modes, is close to multiplication by its spatial mean. Subsequent
developments include Kwean \cite[Theorems~3.2 and~4.2]{Kwean} and Kostianko,
Li, Sun, and Zelik \cite[\S\S4--6]{KLSZ}. In \cite[(4.4), Theorem~4.2]{KLSZ},
the proof of a strong cone inequality requires the compressed derivative to
approximate a \emph{scalar} operator, whereas for coupled systems the spatial
mean is itself a matrix \cite[\S7, after Lemma~7.19]{Zelik}. For
three-dimensional complex Ginzburg--Landau equations, Kostianko, Sun, and Zelik
\cite[\S3]{KSZ} combine spatial averaging with rapid temporal oscillations.

Several studies address partly dissipative systems. Shao \cite{Shao} combines
the graph transform with spatial averaging in higher dimensions, and Yan, Yin,
Yang, and Miranville \cite{Yan} construct an infinite-dimensional manifold for a
parabolic equation coupled to a second-order ODE on the torus. Closely related
to our projection is the work of Zhao and Wang \cite[Main Theorem]{ZW} on a
FitzHugh--Nagumo system whose recovery variable satisfies $y_t+\sigma y=\beta v$
for voltage $v$. Prescribing low modes of $v$ and solving for all of $y$, they
obtain a Lipschitz graph of fixed dimension for all large $\sigma$ by spatial
averaging on domains including a cube. In \eqref{eq:pde} both fields diffuse,
the derivative of the fast forcing can grow like $\ep^{-1}$, and the dimension
of the manifolds we construct diverges as $\ep\to0$.

Direct spatial averaging of the full derivative of \eqref{eq:pde} leaves terms
of size $\ep^{-1}$. We first subtract from the fast variation the leading
response \eqref{eq:transfer} to the band modes. On the critical branch the
direct slow term and the contribution through the fast equation then combine
to give $M_\theta$ (Figure~\ref{fig:center}). In the quadratic form we
weight the squared norm of the remaining fast variation by $\ep$ times a
large constant. Its rescaled forcing is small on the band and may be large
off it. Only the symmetric width of $\avg{M_\theta}$ enters the test. We
arrange both
the band separation and the full spectral gap of three along the same
arithmetic progression. To preserve a fixed domain as the width bound in
\eqref{eq:introtest} approaches three, we estimate variations in two Sobolev
norms, which also controls the slopes as the number of free coordinates grows.

Spectral counts at equilibria give obstructions to normal hyperbolicity
of inertial manifolds. See Mallet-Paret, Sell and Shao \cite{MSS}
on a four-dimensional cube and Romanov
\cite[Lemmas~3.2--3.3 and Proposition~3.4]{Rom} for a two-component
system on the three-dimensional Neumann cube. In the latter example
the real parts of the two reaction eigenvalues differ by $0,1,2,3$
at four respective equilibria. In Theorem~\ref{thm:optimal} the
corresponding quantity at \emph{one} equilibrium, for the averaged
response at a prescribed ratio, determines the optimal local rate.

Abstract counterexamples to inertial manifolds often rely on parity or
superexponential convergence arguments \cite[Theorems~4.1 and~4.4]{Z14}. In
Theorem~\ref{thm:sharp} we use the prescribed projection to exclude even
a Lipschitz graph. Such a graph would yield a linear graph whose forward
images have uniformly bounded slope. The real exponents in the linearized
system allow us to pass to a large-time limit of these images and obtain an
invariant linear graph. A resonant generalized eigenvector then gives a
nonzero vector on this graph whose projection vanishes.

\subsection{Which dynamics are reduced}
For a linear two-way system with equal principal diffusivities, Kuehn, Lehner,
and Sulzbach \cite[\S2.1 and Theorem~3.3]{KLS} obtain an exact graph over the
full slow field. Our nonlinear examples couple Fourier modes.
Engel, Hummel, and Kuehn \cite[(2.2), Theorem~3.1]{EHK} compare direct
and Galerkin slow manifolds under a contraction assumption on the splitting.
The exact graph for small cross diffusion in \cite[Theorem~2.1]{DKSTT} relies on
a gap assumption (G), and a generalized gap also enters the Holling model in
\cite[\S4, before Theorem~4.6 in the preprint]{Sul}. In thin domains, Kuehn
and Sulzbach \cite[Theorems~4.25 and~5.6]{Thin} separate the splitting
construction from the approximate asymptotic expansion.

Spectral renormalization \cite[Theorems~3.2, 4.5 and~8.3]{Ren} constructs
invariant manifolds for equations with modified high frequencies and derives
estimates for the original flow. In one space dimension a large natural gap can
suffice for the original PDE \cite[Remark~5.3]{Ren}, and on the periodic
three-dimensional cube Kuehn and Sulzbach \cite[Proposition~5.4]{Ren} compare a
scalar graph obtained by spatial averaging with the renormalized graph over the
projection of an attractor. Our proof extends the reactions outside a fixed
physical region. On the region of invariance the vector field agrees with
\eqref{eq:pde}, including its entire diffusion spectrum.

In the Neumann fold problem of \cite[(17), \S6]{Fold}, the critical
equation still contains the fast diffusion term $u_{xx}$.
Here the chosen branch solves $f=0$ pointwise.
The manifolds in
\cite[Theorems~A--C]{Lu} retain initial as well as current coordinates.
The normal domination bound in \cite[Proposition~4.3]{Lu} concerns a
different incoming strip, and the resolution thresholds in
\cite[Theorems~A--D]{LuT} concern tangent spaces at first hits.
Here $n$ specifies the free data of a graph for the full PDE.
Both equations retain all modes. We adapt the cutoff by initial
segments of the Fourier coefficients from \cite[\S5.1]{Lu}.

\head{Organization}
After the quantitative statements in Section~\ref{sec:statements}, the
arithmetic in Section~\ref{sec:shells} supplies both the separated bands
for existence and the crossing pairs for the obstructions in
Section~\ref{sec:obstruct}. It also gives the comparison with (Y7).
In Sections~\ref{sec:prepare}--\ref{sec:graph} we construct the graph
by a cone inequality for an auxiliary system. In
Sections~\ref{sec:uniform}--\ref{sec:flow} we return to the original
system, obtain a uniform formula for its graphs and prove domination,
tracking and convergence of the flows. We use short waves to test the
error bounds in Section~\ref{sec:sharpnorm} and to determine the optimal
local domination rate in Section~\ref{sec:optimal}.

\head{Conventions and notation}
We work with real-valued fields and pass to their complexifications for Fourier
calculations. The volume measure on $\TT^3$ is normalized to one. For each
$j\in\RR$, we define the Sobolev norm by
$\noo vj^2=\sum_{k\in\ZZ^3}(1+|k|^2)^j|\widehat v(k)|^2$, and write
$\nm v=\noo v4$. Product spaces carry the corresponding Hilbert product norms.
The same letters denote pointwise functions and the substitution operators they
induce on fields. Field derivatives are Fr\'echet derivatives. In
\eqref{eq:transfer} all reaction derivatives are evaluated at
$(\xi,h(\xi,v),v)$. We suppress $\xi$ when this causes no ambiguity.

\section{Slow coordinates and quantitative statements}\label{sec:statements}
We fix the physical ball before choosing the margin in the width test.
This order will allow us to approach a limiting ratio at which the width
reaches three while keeping the same domain for the graphs.

\subsection{Hypotheses and graph convention}
Let $u$ and $v$ have $l$ and $m$ real components, respectively, and let $A$ be a
smooth periodic matrix field on $\TT^3$. Fix radii $0<R<R_+$ and a Sobolev
embedding constant $c_4$ for $H^4(\TT^3)\subset C^0(\TT^3)$. Assume that $h$ is
smooth for $|v|\le c_4R_+$ and that $f$ and $g$ are smooth on a neighborhood of
the graph of $h$ in $(\xi,u,v)$. Assume pointwise that
\begin{equation}\label{eq:branch}
 \begin{gathered}
 h(\xi,0)=0,\qquad g(\xi,0,0)=0,\qquad f(\xi,h(\xi,v),v)=0,\\
 \max\Re\sigma(f_u(\xi,h(\xi,v),v))\le-a<0.
 \end{gathered}
\end{equation}
Fix $0<a_0<a$. Because $d>0$, the matrix $K_\theta$ in \eqref{eq:transfer} is
well defined and smooth for all $0\le\theta\le a_0$, including when $d<1$. We
define
\begin{equation}\label{eq:width}
 \Omega(\theta)=
 \sup_{\nm v\le R_+}\wid\avg{M_\theta(\xi,v(\xi))}.
\end{equation}
Since the derivatives of $M_\theta$ are uniformly bounded on the corresponding
compact pointwise set, $\Omega$ is a Lipschitz function of $\theta$. The width
of a symmetric matrix is the maximum difference between two unit Rayleigh
quotients. Thus a pointwise upper bound on $\wid M_\theta$ suffices,
although spatial averaging can yield a smaller bound.

For each cutoff $n$, let $P=P_n$ denote the Fourier projection onto modes with
$|k|^2\le n$, set $Q=I-P$, and let $B_R$ denote the open ball of radius $R$
around zero in $H^4(\TT^3;\RR^m)$ for the slow field. We consider graphs of the form
\begin{equation}\label{eq:graph}
 \Gamma(p)=(U(p),p+q(p)),\qquad p\in P B_R,\qquad Pq=0 .
\end{equation}
The coordinate projection $\pi(u,v)=Pv$ satisfies $\pi\Gamma=I$. Over each
base point $p$, the graph specifies \emph{all} Fourier modes of $u$ and all
remaining slow modes $Qv=q(p)$ (Figure~\ref{fig:tracking}).
We call the graph locally invariant if solutions starting on it remain
on it until $p=Pv$ leaves $P B_R$. Our graphs extend to a larger ball.
For a germ through an equilibrium we require this forward property
only locally in space and forward time. Equivalently, for each fixed
finite time we can restrict initial graph points to a sufficiently
small neighborhood of the equilibrium, by iteration and continuous
dependence.

For a $C^1$ graph, we measure normal variations in the Hilbert quotient by the
tangent space. Along a graph trajectory, let $T(t)$ denote the tangent evolution
from time zero and $N(t)$ the induced quotient evolution. Normal domination with
relative exponent $\beta>0$ means that
$\nm{N(t)}\,\nm{T(t)^{-1}}\le C e^{-\beta t}$ for as long as the trajectory
remains in the chart. We estimate the absolute decay of $N(t)$ separately.

Throughout the statements, a constant $C$ may depend on the fixed equations,
$a_0,a,R,R_+$, and the chosen norms, but is independent of $n$, $\ep$, the
margin $\gamma$, the rate parameter $\nu$, and the slope tolerance $\mu$ below.
A constant $\CS$ may depend in addition on $\gamma,\mu,\nu$. Both constants may
increase from line to line, and any further dependence is indicated by
subscripts or in the surrounding text.

\subsection{Existence and dynamics}
Our construction uses a spectral gap of three between the last retained and
first omitted slow energies. This gap need not dominate the Lipschitz constants
of either reaction, and a single sequence of cuts works uniformly across an
entire prescribed interval of ratios $\ep n$.

\begin{main}\label{thm:graphs}
Assume \eqref{eq:branch}, $0<\mu\le1/2$ and $0<2\nu<\gamma<3$.
Let $J$ be a closed interval of positive length in $[0,a_0]$ with
$\sup_J\Omega\le 3-\gamma$. There exist an infinite arithmetic progression
of positive integers and a threshold $n_*$, both allowed to depend
on $\gamma,\mu,\nu$, with the following properties.
For every $n\ge n_*$ in the progression and every $\ep>0$ with
$\ep n\in J$, the last retained and first omitted energies are $n$ and $n+3$.
\begin{enumerate}
\item There is a locally invariant $C^1$ graph \eqref{eq:graph} for
\eqref{eq:pde} through zero. For each such $n$, the graph can be chosen
jointly $C^1$ in $(p,\ep)$ at positive $\ep$, with one-sided derivatives
at the positive endpoints of $n^{-1}J$. In $H^4$,
\begin{equation}\label{eq:slopes}
 \nm{\D U}\le C,\qquad
 \nm{\D q}\le\mu,\qquad \nm q\le\CS/n .
\end{equation}
Here and below, $\D$ on a graph denotes differentiation in $p$.
The exact local flow in these coordinates solves
\begin{equation}\label{eq:ode}
 p_t=\Delta p+P g(U(p),p+q(p)).
\end{equation}
If a solution meets the graph, it lies on the graph throughout the
preceding connected interval on which $Pv$ remains in the chart.
\item As long as the graph orbit stays in the chart,
\begin{equation}\label{eq:normal}
 \nm{N(t)}\le C e^{-(n-C)t},\qquad
 \nm{N(t)}\,\nm{T(t)^{-1}}\le C e^{-2\nu t}.
\end{equation}
The relative exponent $2\nu$ can be any number strictly between
zero and $\gamma$.
\item Fix $0<r<R$ and consider a solution of \eqref{eq:pde}. Set
$E(t)=\nm{(u(t)-U(Pv(t)),Qv(t)-q(Pv(t)))}$.
For some $e_r>0$ independent of $\gamma,\mu,\nu,n,\ep$,
if $E(0)<e_r$ and $\nm{Pv(t)}\le r$ for $0\le t\le T_0$, then
\begin{equation}\label{eq:tracking}
 E(t)+\nm{(u(t),v(t))-\Gamma(p_*(t))}
       \le C_r e^{-(n-C)t} E(0)
\end{equation}
on this interval for some solution $p_*$ of \eqref{eq:ode} in the
chart. The assertion holds also for $T_0=\infty$. The initial low
coordinates of the tracking solution can differ from $Pv(0)$.
\end{enumerate}
\end{main}

Let $\Phi_t$ denote the local semiflow of \eqref{eq:pde} and $S_{\ep,n}(t)$
that of \eqref{eq:ode}. Up to exit from the chart, invariance gives
\[
 \Phi_t\Gamma(p)=\Gamma(S_{\ep,n}(t)p).
\]
Along a general solution $(u(t),v(t))$, set $p(t)=Pv(t)$. The vertical error
$E(t)$ compares the state with the lift $\Gamma(p(t))$ chosen anew at each
time. This lift need not follow a graph orbit. The second term in
\eqref{eq:tracking} compares the same solution with a single trajectory
$\Gamma(p_*(t))$ on the graph (Figure~\ref{fig:tracking}). For finite $T_0$
we impose $p_*(T_0)=p(T_0)$ in Section~\ref{sec:flow}. For
$T_0=\infty$, we extract a subsequential limit of initial projections, which
establishes existence without asserting uniqueness of the tracking orbit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fa picture]
 \foreach \off in {3,81}{
  \begin{scope}[shift={(\off,0)}]
   \draw[fa guide] (59,0)--(59,36);
   \draw[fa axis] (0,0)--(65,0) node[below=1mm] {$Pv$};
   \draw[fa axis] (0,0)--(0,37) node[above=.5mm,anchor=south west] {$(u,Qv)$};
   \node[fa label] at (59,39) {$\partial(PB_R)$};
   \draw[draw=faLow,fa heavy] (0,0)
     .. controls (5,9) and (12,11) .. (19,11)
     .. controls (26,11) and (29,9) .. (34,9)
     .. controls (40,9) and (42,12) .. (46,16)
     .. controls (51,21) and (54,22) .. (58.5,23);
   \node[anchor=west,text=faLow] at (59.8,23) {$\Gamma$};
  \end{scope}}
 \node[fa head] at (34,46) {Initial time $0$};
 \node[fa head] at (115,46) {Terminal time $T_0<\infty$};
 \draw[fa map,draw=faMark] (53,46)--(88,46)
    node[midway,above=.5mm,text=faMark] {$\Phi_{T_0}$};
 \fill[fill=faMark,draw=none] (49,44.9) rectangle (51.2,47.1)
                              (89.5,44.9) rectangle (91.7,47.1);
 \begin{scope}[shift={(3,0)}]
  \draw[fa guide] (19,0)--(19,11) (46,0)--(46,16);
  \node[below=.8mm] at (19,0) {$p(0)$};
  \node[below=.8mm] at (46,0) {$p_*(0)$};
  \draw[line width=.9pt] (19,11)--(19,34) node[midway,left=1mm] {$E(0)$};
  \draw[draw=faMark,fa heavy,fa dash] (19,34)--(46,16);
  \node[fa label,text=faMark] at (44,29.8) {tracking error};
  \fill[fill=faInk,draw=none] (19,34) circle[radius=1.02mm];
  \node[anchor=west] at (21,35) {$(u(0),v(0))$};
  \draw[draw=faLow,line width=.95pt,fill=white] (19,11) circle[radius=1.22mm];
  \fill[draw=none,fill=faMark] (44.8,14.8) rectangle (47.2,17.2);
 \end{scope}
 \begin{scope}[shift={(81,0)}]
  \draw[fa guide] (34,0)--(34,9);
  \node[below=.8mm] at (34,0) {$p(T_0)=p_*(T_0)$};
  \draw[line width=.9pt] (34,9)--(34,24.5) node[midway,left=1mm] {$E(T_0)$};
  \fill[fill=faInk,draw=none] (34,24.5) circle[radius=1.02mm];
  \node[above=1mm] at (34,24.5) {$(u(T_0),v(T_0))$};
  \draw[draw=faLow,line width=.95pt,fill=white] (34,9) circle[radius=1.95mm];
  \fill[draw=none,fill=faMark] (33.12,8.12) rectangle (34.88,9.88);
 \end{scope}
 \draw[draw=faLow,line width=.95pt,fill=white] (12,-11) circle[radius=1.22mm];
 \node[anchor=west,fa label] at (15,-11) {lift of current modes $\Gamma(p(t))$};
 \fill[draw=none,fill=faMark] (84.8,-12.2) rectangle (87.2,-9.8);
 \node[anchor=west,fa label] at (89,-11) {one orbit $\Gamma(p_*(t))$};
\end{tikzpicture}
\caption{Current lift $\Gamma(p(t))$ and finite-time tracking orbit
$\Gamma(p_*(t))$ in \eqref{eq:tracking} (schematic). Vertical segments
indicate equal $Pv$-projections, with no assumption of invariant fibres
or nearest points.}
\label{fig:tracking}
\end{figure}

The real dimension of the graph in Theorem~\ref{thm:graphs} is
\begin{equation}\label{eq:rank}
 m\,\#\{k\in\ZZ^3:|k|^2\le n\}
   =m\big(\tfrac{4\pi}{3}n^{3/2}+O(n)\big),
\end{equation}
because conjugate Fourier pairs contribute two real coordinates each, and the
union of unit lattice cubes centered at the integer points differs from the
ball of radius $\sqrt n$ only in a boundary layer of bounded thickness. For
fixed $\gamma,\mu,\nu$ and $\theta_0\in\op{int}J$, the
arithmetic progression yields a cutoff $n=\theta_0/\ep+O_*(1)$ for every
sufficiently small $\ep$. No assertion is made about continuity in $\ep$
across a change of rank.

\subsection{Physical data and the singular limit}
To compare the exact graph and its flow with the formal limit \eqref{eq:red},
we write $|F|_{1,j}$ for the supremum of $\noo{F}j+\noo{\D F}{H^4\to H^j}$
over the stated domain. On a projected ball $P B_R$, the input norm is the
restriction of the $H^4$ norm. Set $\Gamma_0(v)=(h(v),v)$, and for $p\in P B_R$
define the frequency-corrected fast approximation
\begin{equation}\label{eq:psioriginal}
 \Psi(p)(\xi)=h(\xi,p(\xi))+
 \sum_{|k|^2\le n}\big(K_{\ep |k|^2}-h_v\big)(\xi,p(\xi))
                          \widehat p(k)e^{ik\cdot\xi}.
\end{equation}
For equal diffusivities ($d=1$), we have $K_\rho=h_v$ and hence $\Psi=h$.

\begin{main}\label{thm:limits}
The graphs in Theorem~\ref{thm:graphs} can be chosen to satisfy
\begin{align}
 |U-h(p+q)|_{1,2}&\le C\ep &&\text{on }P B_R, \label{eq:defect}\\
 |\Gamma P-\Gamma_0|_{1,2}&\le C(\ep+n^{-1}) &&\text{on }B_R, \label{eq:weakgraph}\\
 |U-\Psi|_{1,4}&\le C\mu &&\text{on }P B_R,\label{eq:formula}\\
 |\Gamma-\Gamma_0|_{1,4}&\le C(\mu+|d-1|\ep n) &&\text{on }P B_R. \label{eq:stronggraph}
\end{align}
Fix $0<r<r'<R$ and $T_0<\infty$. Suppose that the solutions
$S_0(t)v_0$ of \eqref{eq:red} for $v_0\in B_r$ stay in the closed
$r'$-ball up to time $T_0$ (this holds for some common positive time).
For $n$ sufficiently large, the graph flow $S_{\ep,n}(t)$ of
\eqref{eq:ode} starting from $Pv_0$ exists up to time $T_0$. Put
\[
 F_t=\Gamma S_{\ep,n}(t)P-\Gamma_0 S_0(t),\qquad
 \delta_n=\ep+n^{-1}.
\]
Uniformly for $0\le t\le T_0$, with constants depending also on
$r,r',T_0$,
\begin{align}
 |F_t|_{1,4-\sigma}&\le C\delta_n^{\sigma/2}
     &&(0\le\sigma\le2,\ B_r),\label{eq:flowweak}\\
 |S_{\ep,n}(t)P-P S_0(t)|_{1,4}&\le C\delta_n &&(B_r),\label{eq:plow}\\
 |F_t|_{1,4}&\le C\Big(\delta_n+e^{-(n+1)t}+
                           \frac{\ep}{\ep+t}\Big) &&(B_r),\label{eq:layer}\\
 |F_t|_{1,4}&\le C(\mu+|d-1|\ep n) &&(P B_r).\label{eq:flowmatched}
\end{align}
On $B_r$ we also have
\[
 \big|\Gamma S_{\ep,n}(t)P-(\Psi(P S_0(t)),P S_0(t))\big|_{1,4}\le C\mu .
\]
If $\mu\to0$ as $n\to\infty$, then $F_t(v_0)$
and $\D F_t(v_0)z$ tend to zero in $H^4$, uniformly in $t$ and
on compact subsets of $(v_0,z)\in B_r\times H^4$.

Each flow estimate holds also on any subset of its input ball
on which the hypothesis on $S_0$ holds, with the derivative taken in
the same input space.
\end{main}

In Figure~\ref{fig:flows} write $p(t)=S_{\ep,n}(t)Pv_0$ and
$v^0(t)=S_0(t)v_0$. The critical lift $\Gamma_0(v_0)$ retains
$Qv_0$, although $\pi\Gamma_0(v_0)=Pv_0$. Both comparisons include
derivatives from $H^4$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fa picture,fa map/.append style={shorten <=.8mm,shorten >=.8mm}]
 \node (a) at (16,42) {$\Gamma(p_0)$};
 \node (b) at (80,42) {$\Gamma(p(t))$};
 \node (c) at (16,27) {$p_0=Pv_0$};
 \node (d) at (80,27) {$p(t)$};
 \node (e) at (16,2) {$\Gamma_0(v_0)$};
 \node (f) at (80,2) {$\Gamma_0(v^0(t))$};
 \node (g) at (80,14) {$Pv^0(t)$};
 \draw[fa map] (a.east)--node[above=.9mm] {$\Phi_t$ by \eqref{eq:pde}} (b.west);
 \draw[fa map,draw=faLow] (c.east)--node[above=.9mm,text=faLow]
    {$S_{\ep,n}(t)$ by \eqref{eq:ode}} (d.west);
 \draw[fa map,draw=faHigh] (e.east)--node[above=1mm,text=faHigh]
    {$v^0(t)=S_0(t)v_0$} (f.west);
 \draw[fa map] (a.south)--node[left=1mm] {$\pi$} (c.north);
 \draw[fa map] (b.south)--node[right=1mm] {$\pi$} (d.north);
 \draw[fa map] (e.north)--node[left=1mm] {$\pi$} (c.south);
 \draw[fa map] (f.north)--node[right=1mm] {$\pi$} (g.south);
 \draw[fa mark] (88,27)--(94,27)--(94,14)--(89,14);
 \node[align=center,text=faMark] at (106,20.5) {$O(\delta_n)$\\in $H^4$};
 \draw[fa mark,fa dash] (95,42)--(119,42)--(119,2)--(97,2);
 \node[text=faMark,align=center] at (133,22) {$O(\delta_n)$\\in $H^2$};
\end{tikzpicture}
\caption{Flow comparison on $B_r$ for $0\le t\le T_0$ under
Theorem~\ref{thm:limits} (schematic). The upper square commutes.
The solid and dashed brackets give \eqref{eq:plow} and
\eqref{eq:flowweak} at $\sigma=2$, respectively.}
\label{fig:flows}
\end{figure}

In \eqref{eq:layer} the factor $e^{-(n+1)t}$ bounds the free heat
evolution of the initial slow difference $q(Pv_0)-Qv_0$ and its
derivative (see \eqref{eq:slowfull}). Projection by $P$ removes
this term. The factor $\ep/(\ep+t)$ bounds the fast defect $u-h(v)$
and its first variation. The remaining error is $O(\delta_n)$.
Thus, at a fixed positive limiting ratio $\ep n$, the error on
the full input ball $B_r$ is $O(\ep)$ in $H^2$ throughout
$[0,T_0]$, and in $H^4$ on $[\tau,T_0]$ for every fixed $\tau>0$. Pairing each
input with its projection gives the same bounds on the Hausdorff distance
between the images of the two maps over the stated domain.

At time zero, uniform convergence in $H^4$ on $B_r$ is impossible.
For a unit omitted wave $v$ we have $\Gamma P(rv/2)=0$ whereas
$\nm{\Gamma_0(rv/2)}\ge r/2$. If $\Omega(0)<3$, we can arrange
$\mu\to0$, $n\to\infty$, $\ep n\to0$ for all small $\ep$, so
\eqref{eq:flowmatched} gives uniform $H^4$ convergence on the
matched balls $P B_r$. We spell out the choice of parameters
in Section~\ref{sec:flow}. A derivative estimate from $H^4$ into
$H^2$ does not assert convergence of tangent projections in $H^4$.

\section{Three-square gaps and the classical test}\label{sec:shells}
For existence we need widely separated Fourier vectors in a band about
a cut with a gap of three. For the obstruction we need two energies at
distance three on opposite sides of \emph{every} cut. The arithmetic
of sums of three squares gives both facts and explains how the test
\cite[(Y7), (3.1)]{KS} can fail at every cutoff.

\subsection{A progression and a crossing pair}
By the three-square theorem of Legendre and Gauss
\cite[Theorem~4.9]{Pollack}, the nonnegative integers omitted from
$\mathcal S=\{|k|^2:k\in\ZZ^3\}$ are exactly $4^j(8i+7)$ with
integers $i,j\ge0$. The omitted integers have residues in
$\{0,4,7\}$ modulo eight, so no three consecutive nonnegative
integers are all omitted.

\begin{lem}\label{lem:arith}
The following two assertions hold on $\TT^3$.
\begin{enumerate}
\item For each $B\ge3$ and $b>0$ there is an infinite arithmetic
progression along which the consecutive energies at the cut are
$n$ and $n+3$, and distinct vectors in
$\{k:\big||k|^2-n\big|\le B\}$ have distance greater than $b$.
\item At \emph{every} integer cut $N\ge0$ there is
$N-2\le j\le N$ with $j,j+3\in\mathcal S$.
\end{enumerate}
\end{lem}
\begin{proof}
\partlab{1} We first prescribe $n\equiv110\bmod 128$. Then $n\equiv6\bmod8$ and
$n+3\equiv1\bmod8$ both belong to $\mathcal S$, whereas
$n+1\equiv111\bmod128$ and $n+2\equiv112=16\cdot7\bmod128$ have the form
$4^j(8i+7)$ and are excluded. Thus the consecutive energies at the cut are $n$
and $n+3$. To ensure separation, we refine the lattice congruence argument of
\cite[Proposition~6.1]{KLSZ} while preserving this congruence modulo $128$.

Suppose that $k$ and $k+a'$ lie in the band, with $a'\in\ZZ^3$,
$0<|a'|\le b$, $|k|^2=n+i$, $|k+a'|^2=n+j$, and $|i|,|j|\le B$. Setting
$D=|a'|^2$, we expand $|k+a'|^2=|k|^2+2k\cdot a'+D$ and apply Lagrange's
identity $|a'\times k|^2=D|k|^2-(k\cdot a')^2$ to obtain
\begin{equation}\label{eq:arith}
 k\cdot a'=t=(j-i-D)/2,\qquad |a'\times k|^2=D(n+i)-t^2,
 \qquad D=|a'|^2 .
\end{equation}
Among the finitely many triples $(a',i,j)$, we discard those with
nonintegral $t$. For each remaining triple we need a different odd
prime $p\nmid D$ with $(-D/p)=-1$. By the Chinese remainder theorem
we can choose a positive integer $w\equiv-1\bmod 8D$ such that
$w\equiv1\bmod q$ for every previously selected prime $q$ coprime to
$2D$. The first congruence already excludes every prime dividing $2D$.
Since $w\equiv7\bmod8$, the Jacobi symbols satisfy $(2/w)=1$ and
$(-1/w)=-1$. For every odd prime $p'\mid D$, we have
$w\equiv-1\bmod p'$ and $(w-1)/2$ is odd. Quadratic reciprocity gives
\[
 \left(\frac{p'}{w}\right)=(-1)^{(p'-1)(w-1)/4}\left(\frac{w}{p'}\right)
 =(-1)^{(p'-1)/2}\left(\frac{-1}{p'}\right)
 =\big((-1)^{(p'-1)/2}\big)^2=1.
\]
Thus $(-D/w)=-1$. Some prime factor $p$ of $w$ satisfies $(-D/p)=-1$,
and by construction $p\nmid 2D$ and $p$ is new.

For this triple we impose the congruence $D(n+i)-t^2\equiv p\bmod p^2$, which
is solvable for $n$ because $p\nmid D$. On the two-dimensional subspace
$(a')^\perp\subset\mathbb F_p^3$, the standard dot product defines a binary
quadratic form with determinant $D$ up to a nonzero square. To see
this, adjoin $a'$ to a basis of $(a')^\perp$. The new Gram
determinant is $D$ times the determinant on the plane and is a
nonzero square by change of basis. Thus in diagonal coordinates
$c_1x_1^2+c_2x_2^2$ on the plane, $c_1c_2=Ds^2$ for some
$s\in\mathbb F_p^\times$. Since $-c_2/c_1=-D(s/c_1)^2$ is a
nonsquare, the form is anisotropic. By \eqref{eq:arith}, the vector
$a'\times k$ in this plane has squared length zero modulo $p$,
so $a'\times k\equiv0\bmod p$. Then $|a'\times k|^2\equiv0\bmod p^2$,
contrary to our congruence.
Since $128$ and the selected prime squares $p^2$ are pairwise coprime, the
Chinese remainder theorem combines all conditions into an infinite arithmetic
progression.

\partlab{2} For $N=0$ take $j=0$. For $N\ge2$ with $N\not\equiv1\bmod8$,
one of $N-2,N-1,N$ has residue $2,3$ or $6$ modulo eight. Taking this
integer for $j$, we have $j+3\equiv5,6$ or $1\bmod8$, respectively.

Suppose now $N\equiv1\bmod8$, including $N=1$. If $N-1\in\mathcal S$
we take $j=N-1$, since $N+2\equiv3\bmod8$. Otherwise the omitted
integer $N-1$ is a multiple of eight and hence of sixteen by the
three-square theorem. Thus $N+3\equiv4\bmod16$ belongs to $\mathcal S$
along with $N$, and we take $j=N$.
\end{proof}

Let $I_B$ denote the Fourier projection onto the band
$\{k:\big||k|^2-n\big|\le B\}$ of Lemma~\ref{lem:arith}(1). For any matrix
field $a'$ bounded in $H^4$ and any $n\ge2B$ in the progression, we have
\begin{equation}\label{eq:sap}
 \nm{I_B(a'-\avg{a'})I_B}_{H^4\to H^4}
 \le C\sum_{|k|>b}|\widehat {a'}(k)|
 \le C(1+b)^{-5/2}\nm{a'}\qquad(n\ge2B).
\end{equation}
Indeed, for $n\ge2B$ the Sobolev weights $(1+|k|^2)^2$ are uniformly comparable
across the band. By Lemma~\ref{lem:arith}(1), any two distinct wave vectors in
the band differ by more than $b$, so only Fourier coefficients of $a'$ with
$|k|>b$ contribute to the convolution. Young's inequality gives the first bound
in \eqref{eq:sap}, and Cauchy--Schwarz gives the second since
$\sum_{|k|>b}(1+|k|^2)^{-4}\le C(1+b)^{-5}$.

A spectral gap of three alone need not eliminate even a unit Fourier shift.
To illustrate this for $B=3$, we compare two band centers congruent to $110$
modulo $128$. The seven middle columns count signed integer triples at the
indicated offsets from $n$. The last two count pairs $(k,k+e_1)$
in the band, where $e_1=(1,0,0)$, listing first all such pairs
and then those crossing from energy $n$ to energy $n+3$.
\[
 {\renewcommand{\arraystretch}{1.12}
 \begin{array}{c|rrrr|rrr|rr}
 n&-3&-2&-1&0&1&2&3&\text{all}&0\to3\\ \hline
 110 & 72 & 32 & 72 & 144 & 0 & 0 & 96 & 64 & 8 \\
 622 & 120 & 96 & 384 & 144 & 0 & 0 & 150 & 0 & 0
 \end{array}}
\]
These counts are reproduced by enumerating all triples with
$|k_i|\le\lfloor\sqrt{n+3}\rfloor$ and testing membership of $k$ and $k+e_1$
in the band. At $n=110$, the step $(1,3,10)\mapsto(2,3,10)$ crosses the gap.
At $n=622$, no unit shift survives by symmetry, yet $(-18,17,3)$ and
$(-17,18,3)$ still lie on the same shell and differ by $(1,1,0)$. This table
only illustrates $b=1$, whereas Lemma~\ref{lem:arith}(1) achieves arbitrarily
large $B$ and $b$.

\subsection{An all-cut lower bound in (Y7)}
We compare \eqref{eq:introtest} with \cite[(Y7), (3.1)]{KS}.
In the notation of \cite[p.~18]{KS}, set
$H=-\zeta^{-1}(\ep\omega_A+\lambda_0)$, $\alpha_S=H-N_S^\zeta$ and
$\alpha_F=H-N_F^\zeta$. For $B_{\rm slow}=\Delta$ let $e_-,e_+$ be
the last retained and first omitted energies. For $0<\delta\le1$,
assumption (Y5) of \cite{KS} gives
\begin{equation}\label{eq:y5}
 e_-\le\alpha_S<\alpha_F\le e_+,\qquad
 \noo{e^{t\Delta}y}{Y_1}\le C_B t^{\delta-1}e^{-\alpha_Ft}
                              \noo y{Y_\delta}\quad(Py=0,\ t>0).
\end{equation}
The retained backward group has bound $M_Be^{\alpha_St}$. Testing
both bounds on eigenfunctions as $t\to\infty$ gives the outer
inequalities in \eqref{eq:y5}. More generally, any nontrivial commuting
splitting as in (Y1)--(Y5) must assign entire eigenspaces in this
order. Its projections preserve each eigenspace by commutation, and
splitting one would contradict $\alpha_S<\alpha_F$. The retained energies
are bounded. By density of finite Fourier sums, these assignments
determine both projections.

Let $\alpha=(\alpha_S+\alpha_F)/2$, and let $L_g$ bound
$\D g:X_1\times Y_1\to Y_\delta$ as in \cite[(N1)]{KS}, in particular
on slow directions. For a first omitted wave $y$, multiply
\eqref{eq:y5} by $e^{\alpha t}$ and integrate on $(0,\infty)$. Since
$\alpha_F-\alpha=(N_S^\zeta-N_F^\zeta)/2$ and
$0<e_+-\alpha\le e_+-e_-\le3$, the second summand of \cite[(3.1)]{KS}
satisfies
\begin{equation}\label{eq:y7}
 \frac{2^\delta L_g C_B\Gamma(\delta)}
      {(N_S^\zeta-N_F^\zeta)^\delta}
 \ \ge\ \frac{L_g\noo y{Y_1}}{(e_+-\alpha)\noo y{Y_\delta}}
 \ \ge\ \frac{L_g\noo y{Y_1}}{3\noo y{Y_\delta}} .
\end{equation}
We take the Fourier Sobolev scale $Y_j=H^{2+2j}$, $0\le j\le1$, with equal
weights on the slow components. For the third summand of \cite[(3.1)]{KS}, we
have
\begin{equation}\label{eq:y7third}
 \frac{2L_g M_B\Gamma(\delta)}{N_S^\zeta-N_F^\zeta}\ge 2L_g/3,
\end{equation}
since $M_B\ge1$ (testing at $t=0$), $N_S^\zeta-N_F^\zeta=\alpha_F-\alpha_S\le3$,
and $\Gamma(\delta)=\int_0^\infty t^{\delta-1}e^{-t}\dd t\ge1$ by Jensen's
inequality applied to the convex function $t\mapsto t^{\delta-1}$ under the
probability measure $e^{-t}\dd t$ of mean one. On this scale
$\noo y{Y_1}/\noo y{Y_\delta}=(1+e_+)^{1-\delta}\ge1$.
By \eqref{eq:y7} and \eqref{eq:y7third} the two slow summands
together are at least $L_g$. For $\delta=1$ they are at least
$4L_g/3$ since $C_B\ge1$ by \eqref{eq:y5} as $t\downarrow0$.
These bounds depend on the choice of linear part. Any lower bound
on $L_g$ obtained by testing the derivative locally persists under
extensions of the reaction outside that neighborhood.

As a concrete example, take scalar fields $u,v$, $A=0$, and
\begin{equation}\label{eq:scalar}
 f=-u+c v+\eta_1 v^2,\qquad g=\beta u-\rho v+L v^2,\qquad
 \rho>3,\quad \beta c\eta_1 L\ne0 .
\end{equation}
This nonlinear two-way system has $\Omega=0$. At zero
$\D_vg=-\rho I$, so $L_g\ge\rho\noo y{Y_\delta}/\noo y{Y_1}$
and \eqref{eq:y7} gives at least $\rho/3>1$ at every cut
for every $0<\delta\le1$. Moreover,
testing $\D_v g$ at the constant fields $v=\pm r_0$ inside a fixed ball and
taking half the difference of the two outputs on $y$ gives
\[
 L_g\ge 2 |L| r_0\,\noo y{Y_\delta}/\noo y{Y_1}
\]
even after subtracting any fixed linear operator from $g$. Hence, whenever
$2|L|r_0>3$, the failure of (Y7) persists even if an arbitrary scalar shift is
absorbed into $\Delta$, because both energies in \eqref{eq:y5} shift by the
same amount.

The separation in (Y5)--(Y6) itself is feasible.
We take $\delta=1$, $\lambda_0=-a'$ with $a_0<a'<1$,
$\omega_A=0$, $H=a'/\zeta=e_++1$, $\alpha_S=e_-=n$, and $\alpha_F=e_+$. For
large cutoffs with $\ep n\le a_0$, both semigroup constants may be taken equal
to one and $\ep/\zeta\le c'<1$ uniformly. Even the first summand of
\cite[(3.1)]{KS} with fast exponent one can be arbitrarily small. With
$C_A=1$, it equals $L_{\widetilde f}/(a'-\ep\alpha)$, where
$\widetilde f=cv+\eta_1 v^2$, and its $H^4$ derivative on a prescribed ball is
arbitrarily small for small $c$ and $\eta_1$ (also after multiplying the
quadratic term by a smooth cutoff in $\nm v^2$ outside that ball).

This comparison is with (Y7). We use the stable pointwise branch
\eqref{eq:branch} in place of the implicit-function assumptions
of \cite[\S2.1]{KS}. For example, (IFT) there specifies an
isomorphism $X\to X_\gamma$. On $X=H^2$, $X_\gamma=H^{2+2\gamma}$
with $\gamma>0$, $-I$ is invertible at each fixed order and does
not map the lower space into the higher one.

\section{Resonance across the cut}\label{sec:obstruct}
The test in \eqref{eq:y7} involves the size of the coupling. We now give
systems in which the width \eqref{eq:width} reaches three precisely at a
transition in graph existence. Two linear decay rates coincide, and an
arbitrarily small nonzero coupling between the corresponding waves suffices
for the obstruction.

\subsection{A family with an optimal limiting rank}
Consider one scalar fast field $u$ and a three-component slow field
$v=(x,y,z)$. Fix $R_+>R>1$, $c,L,\kappa>0$ with $3\kappa(c_4R_+)^2\le1/4$,
$\rho=3/2$, $5/3\le D\le5/2$, $0<d\le1$, and $\omega,L_\alpha>0$. Let $\phi$ be
the smooth periodic function with mean zero and Fourier coefficients
$\widehat\phi(k)=8\cdot 2^{-|k|_1}$ for $k\ne0$. Setting
\[
 h=H(y)=c(y-\kappa y^3),\qquad w=u-H(y),\qquad
 \alpha(z)=1+L_\alpha z^2 ,
\]
we take in \eqref{eq:pde}
\begin{equation}\label{eq:family}
 A=3d-\rho,\quad f=-\alpha(z)w,\qquad
 g=\begin{pmatrix}
 -\rho x+\omega\kappa y^3/2+L w^2\\
 (D-\rho)y+\omega u/c+\phi x\\
 w^2
 \end{pmatrix}.
\end{equation}
These analytic reactions mix Fourier modes even on the critical branch $w=0$,
and satisfy \eqref{eq:branch} with $a=1$. In \eqref{eq:y7}, testing $\D_v g$ at
zero on a complex first omitted $x$-wave with wave vector $k$ gives
a $y$-coefficient four times the input at $k+e$, where $e$ is a signed
unit coordinate vector chosen with $k\cdot e\ge0$. Its energy is at least
$|k|^2$. Since complexification preserves the Hilbert operator norm,
the second summand of \cite[(3.1)]{KS} alone is at least $4/3$.
Moreover, on any fixed neighborhood of zero, evaluating $\partial_y g_1$ at
$v=0$ and opposite nonzero constants $u$ shows that its variation becomes
arbitrarily large as $L\to\infty$.

We claim that for every $0\le\theta<1$,
\begin{equation}\label{eq:explicit}
 \Omega(\theta)=D+\frac{\omega}{1+(d-1)\theta}.
\end{equation}
To verify \eqref{eq:explicit}, set $r=\alpha(z)/(\alpha(z)+(d-1)\theta)$.
Because $1\le\alpha(z)$ and $0\le(1-d)\theta<1$, we have
$1\le r\le(1+(d-1)\theta)^{-1}$ pointwise, with equality
$r=(1+(d-1)\theta)^{-1}$ at $z=0$. On the critical branch $w=0$, we obtain
$K_\theta=(0,rH'(y),0)$ in the $(x,y,z)$ coordinates, and the spatial mean
$\avg{M_\theta}$ has diagonal entries
\[
 -\rho,\qquad D-\rho+\omega\avg{r(1-3\kappa y^2)},\qquad 0,
\]
with a single possibly nonzero off-diagonal entry
$\tfrac32\omega\kappa\avg{y^2}$ in row one, column two (because $\avg\phi=0$).
By our assumption $3\kappa(c_4R_+)^2\le1/4$, the middle diagonal entry is
strictly positive. Symmetrizing $\avg{M_\theta}$ halves the off-diagonal entry
to $e:=\tfrac34\omega\kappa\avg{y^2}\ge0$. The third eigenvalue is $0$, while
the upper-left $2\times2$ block has width
\[
 \sqrt{\big(D+\omega\avg{r(1-3\kappa y^2)}\big)^2+4e^2}
 \le D+\omega\avg{r(1-3\kappa y^2)}+2e
 \le D+\omega\avg{r}-\tfrac32\omega\kappa\avg{y^2},
\]
since $r\ge1$ implies $3\omega\kappa\avg{ry^2}\ge3\omega\kappa\avg{y^2}$.
Because $0$ lies strictly between the negative and positive eigenvalues of that
$2\times2$ block, $\wid\avg{M_\theta}$ is bounded above by
$D+\omega(1+(d-1)\theta)^{-1}$, and equality is attained at $v=0$. This proves
\eqref{eq:explicit}.

The constant equilibria $E_s=(0,0,0,s)$, $0\le s\le1$, all have slow
coordinates in $P B_R$ (since $R>1$). In the statement below, an arbitrary
integer cutoff $N$ denotes the projection $P_N$ onto $|k|^2\le N$, whether or
not $N$ itself belongs to $\mathcal S$. Bounds on graph values and Lipschitz
constants are taken in $H^4$.

\begin{main}\label{thm:sharp}
For \eqref{eq:family} the following assertions hold.
\begin{enumerate}
\item Let $d=1$. If $D+\omega<3$, Theorems~\ref{thm:graphs}
and~\ref{thm:limits} apply on any closed interval of positive length
in $[0,1)$. If $D+\omega=3$, then for each $\ep>0$ there is an $s\in[0,1]$,
common to all cuts, such that no locally invariant Lipschitz graph germ
through $E_s$ exists at any cut.
In the equality case one can take $s=0$ at any cut $N$ with
$\ep(N+D)<1$.
\item Let $d<1$ and suppose
\begin{equation}\label{eq:target}
 0<\theta_*:=\frac{3-D-\omega}{(3-D)(1-d)}<1,\qquad
 1+L_\alpha\ge\frac1{(1-d)\theta_*}.
\end{equation}
Then Theorems~\ref{thm:graphs} and~\ref{thm:limits} apply on closed intervals
of positive length in $[0,\theta_*)$. For all sufficiently small $\ep$, one
can choose their graphs with $\ep n\to\theta_*$ from below and
$\nm{\D q}\to0$. Conversely, for \emph{any} sequence $\ep\downarrow0$ and
$N\to\infty$ admitting uniformly bounded, uniformly Lipschitz, locally
invariant graphs on $P_N B_R$, we eventually have
\begin{equation}\label{eq:necessary}
 \ep(N-2)<\theta_* .
\end{equation}
More precisely, if $j\le N<j+3$ with $j,j+3\in\mathcal S$,
\[
 \theta_*\le\ep j\le\frac1{1-d},\qquad
 j>\frac{dD\theta_*}{1-\theta_*},
\]
then for some $s\in[0,1]$ there is no locally invariant Lipschitz
graph germ over $P_N v$ through $E_s$.
\end{enumerate}
\end{main}

Notice that for every fixed $0<d<1$, every threshold $0<\theta_*<1$ is
realized by the $\ep$- and $N$-independent coefficients
\[
 D=5/2,\qquad \omega=\tfrac12(1-(1-d)\theta_*),\qquad
 L_\alpha=\frac1{(1-d)\theta_*}-1 .
\]
In part~(2), the optimal leading coefficient of the dimension \eqref{eq:rank},
expressed in units of $\ep^{-3/2}$, is $4\pi\theta_*^{3/2}$.
The upper bound \eqref{eq:necessary} requires neither domination nor tracking.

When $d=1/2$, $D=5/3$, $\omega=1$, and $L_\alpha=5$, the width
\eqref{eq:explicit} crosses $3$ at $\theta_*=1/2$. Figure~\ref{fig:edge}
relates this crossing to a resonance at $E_0$. Only the nonvanishing
of the connecting Fourier coefficient of $\phi$ will matter.

\subsection{Linear graphs from a Lipschitz germ}
To rule out a Lipschitz graph germ without assuming differentiability at the
equilibrium itself, we extract an invariant linear graph for the linearization
$\mathcal L_s$ at $E_s$. Set $a_s=\alpha(s)/\ep$. Under $\mathcal L_s$, the
$x$- and $z$-equations are autonomous with generators $\Delta-\rho$ and
$\Delta$, respectively, while the $(u,y)$ pair at wave $l$ of energy $i$
evolves according to
\begin{equation}\label{eq:receiver}
 C_i=\begin{pmatrix}-di+3d-\rho-a_s&c a_s\\
                     \omega/c&-i-\rho+D\end{pmatrix},
 \qquad \text{with forcing }\binom{0}{\widehat{\phi x}(l)} .
\end{equation}
Since the off-diagonal entries of $C_i$ have the same positive sign, each $C_i$
is diagonally similar to a real symmetric matrix with nonzero off-diagonal
entries, and therefore has two distinct real eigenvalues.

\begin{lem}\label{lem:liptangent}
Let $\pi(u,v)=P_Nv$. A locally invariant Lipschitz graph through $E_s$
of Lipschitz constant $B_0$ for the pair $(U,q)$ implies the existence
of a linear graph over $\pi$ invariant under $\mathcal L_s$, with
slope at most $B_0$.
\end{lem}
\begin{proof}
We translate $E_s$ to the origin. We first construct a linear graph all of
whose forward images have bounded slope, then pass to a large-time limit
of these images.

\step{1}{Forward images}
By the scalar Rademacher theorem, the countably many real Fourier coordinates
of the graph are simultaneously differentiable on a subset of full measure in
the finite-dimensional base. At each point of this set, the coordinate
derivatives assemble into a bounded linear operator $G$ satisfying $\pi G=I$
and
\begin{equation}\label{eq:slopevertical}
 \nm{(U',q')h}\le B_0\nm h .
\end{equation}
Indeed, \eqref{eq:slopevertical} holds first for every finite partial sum of
squared Fourier coordinates, and the bounded difference quotients together with
density of finite sums yield weak convergence in $H^4$.

For any fixed $t>0$, the local semiflow of \eqref{eq:pde} up to time $t$ is
$C^1$ on a sufficiently small neighborhood of the equilibrium, by heat
variation of constants and smoothness of the reactions on $H^4$ (see
Section~\ref{sec:prepare}). Shrinking the neighborhood by continuous dependence
so that forward invariance holds for graph data up to time $t$, we apply the
Lipschitz inequality for the graph to two evolved points and pass to
directional difference quotients at the chosen differentiability point. The
bounded flow derivative acts on the weak limits, while the projected components
converge strongly because the base is finite-dimensional. Weak lower
semicontinuity of the $H^4$ norm therefore preserves \eqref{eq:slopevertical}
with the projected output in place of $h$.

Now choose a sequence of such differentiability points tending to zero and
extract a subsequence along which $G$ converges weakly on each basis vector to
a linear graph operator $G_0$ with $\pi G_0=I$ and slope at most $B_0$. For
every fixed $t>0$, the flow derivative converges in operator norm to
$e^{t\mathcal L_s}$, so $e^{t\mathcal L_s}G_0$ satisfies the same slope bound
relative to $\pi e^{t\mathcal L_s}G_0$. The semigroup $e^{t\mathcal L_s}$ is
injective by solving first the autonomous $x$- and $z$-equations and then the
linear system \eqref{eq:receiver}. Hence $\pi e^{t\mathcal L_s}G_0$ is an
invertible square matrix for every $t\ge0$.

\step{2}{The limit at large times}
For each $t\ge0$, set
\[
 G_t=e^{t\mathcal L_s}G_0(\pi e^{t\mathcal L_s}G_0)^{-1}.
\]
Every fixed real Fourier row of $e^{t\mathcal L_s}G_0$ is a sum of terms of the
form $(a+bt)e^{\lambda t}$ with absolutely summable coefficients, real
exponents bounded above, and only finitely many distinct exponents above any
given lower bound. To see this for the forced $(u,y)$ rows \eqref{eq:receiver},
we integrate the two real exponentials of $C_i$ against the $x$-waves.
For a fixed eigenvalue of $C_i$ the nonzero differences from $-\rho-|k|^2$
are bounded away from zero. The initial forcing coefficients are absolutely
summable, and equality of rates produces the factor $t$.

This class of exponential-polynomial series is closed under finite sums and
products (with a finite increase in polynomial degree). After grouping equal
exponents, every nonzero expression has a leading exponential multiplied by a
nonzero polynomial, while the remaining sum is exponentially smaller (up to a
polynomial factor) by absolute summability. By Cramer's rule, each Fourier
entry of $G_t$ is a ratio of two such expressions with nonvanishing
denominator. The ratio is bounded by Step~1, so comparison of the leading
exponents and then the polynomial degrees gives a finite limit. By the
uniform bound on $\nm{G_t}$, we have weak convergence to a linear graph
$G_\infty$ with $\pi G_\infty=I$ and slope at most $B_0$. For each fixed
$r>0$, passing to the limit as $t\to\infty$ in
\[
 G_{t+r}\pi e^{r\mathcal L_s}G_t=e^{r\mathcal L_s}G_t
\]
(using finite dimensionality of the range of $\pi$) shows that the range of
$G_\infty$ is invariant under $e^{r\mathcal L_s}$. Because the restricted
semigroup on this finite-dimensional range is a matrix exponential, the range
of $G_\infty$ lies in the domain of $\mathcal L_s$ and is invariant under
$\mathcal L_s$.
\end{proof}

\subsection{The projected eigenvector obstruction}
We determine when the forcing in \eqref{eq:receiver} resonates with an
omitted mode and explain why a second receiver among the retained modes
must be excluded. Choose $j\le N<j+3$ with $j,j+3\in\mathcal S$ as in
Lemma~\ref{lem:arith}(2),
and set $\lambda=-\rho-j$. Computing the characteristic polynomial of $C_i$
gives
\[
 \det(C_i-\lambda I)
 = (j-di+3d-a_s)(j-i+D)-\omega a_s .
\]
Hence $\lambda$ is an eigenvalue of $C_{j+3}$ if and only if
\begin{equation}\label{eq:resonance}
 (3-D)(a_s+(d-1)j)=\omega a_s .
\end{equation}
Under \eqref{eq:resonance}, the sum of the two roots of
$\det(C_i-\lambda I)=0$ in $i$ is $j+3+(j-a_s)/d+D$, so the two roots are
\begin{equation}\label{eq:roots}
 j+3,\qquad (j-a_s)/d+D .
\end{equation}

Assume \eqref{eq:resonance} and suppose that the second root in
\eqref{eq:roots} is not a retained energy. If an $\mathcal L_s$-invariant
linear graph over $\pi(u,v)=P_Nv$ existed, we could complexify its
finite-dimensional range. Projection onto the $x$-shell of energy $j$
is onto and intertwines the restricted generator with $\lambda I$.
It therefore annihilates every generalized eigenspace except the one at
$\lambda$. On the generalized $\lambda$-eigenspace this projection is
still onto.

Choose $b$ in that eigenspace with projection the single wave $k$ of
energy $j$ and amplitude one. The autonomous $x$-equation excludes any
other $x$-modes. The $z$-component vanishes since $\lambda$ is a
half-integer. Thus $b'=(\mathcal L_s-\lambda I)b$ belongs to the graph
and has zero $x$- and $z$-components. Because some power of
$\mathcal L_s-\lambda$ annihilates $b'$ and every $C_i$ is diagonalizable, the
$(u,y)$ component $b'_l$ at each wave $l$ of energy $i$ belongs to
$\ker(C_i-\lambda I)$. In particular, since the second root in \eqref{eq:roots}
is not retained and $j+3>N$, we have $\pi b'=0$. On the other hand, at any wave
$l$ with $|l|^2=j+3$, let $r=(r_1,r_2)$ be a nonzero left $\lambda$-eigenvector
of $C_{j+3}$. By \eqref{eq:receiver},
\[
 r b'_l=r_2\,\widehat\phi(l-k)\ne0,
\]
because $r_2\ne0$ (the upper-right entry $ca_s$ of $C_{j+3}-\lambda I$ is
nonzero) and $\widehat\phi(l-k)\ne0$ (as $l\ne k$). Thus $b'\ne0$ while
$\pi b'=0$, contradicting the fact that $b'$ lies on a graph over $\pi$.

Figure~\ref{fig:edge} illustrates this mechanism at $E_0$ for $d=1/2$, $D=5/3$,
$\omega=1$, and $L_\alpha=5$. Choose $k,l\in\ZZ^3$ with $|k|^2=j\ge1$,
$|l|^2=j+3$, and $j\le N<j+3$. When $\ep j=1/2$, we have $\alpha(0)/\ep=2j$, so \eqref{eq:resonance} holds and the second root in
\eqref{eq:roots} is $5/3-2j<0$. Taking $x_k(0)=1$ as the sole initial $x$-wave,
the left component $R_l(t)=r(u_l(t),y_l(t))^{\mathsf T}$ satisfies
$R_l'-\lambda R_l=r_2\widehat\phi(l-k)e^{\lambda t}$ by \eqref{eq:receiver},
and therefore
\[
 R_l(t)=e^{\lambda t}R_l(0)+r_2\widehat\phi(l-k)\,t e^{\lambda t}.
\]
The complementary eigendirection of $C_{j+3}$ has a different
homogeneous exponent. For $k=(1,3,10)$ and $l=(2,3,10)$ from
Section~\ref{sec:shells} we have $\widehat\phi(l-k)=4$.

\begin{figure}[htbp]
\centering
\def\WidthLess{%
  (0.000000000,0.166666667) -- (0.010000000,0.171691792) -- (0.020000000,0.176767677) --
  (0.030000000,0.181895093) -- (0.040000000,0.187074830) -- (0.050000000,0.192307692) --
  (0.060000000,0.197594502) -- (0.070000000,0.202936097) -- (0.080000000,0.208333333) --
  (0.090000000,0.213787086) -- (0.100000000,0.219298246) -- (0.110000000,0.224867725) --
  (0.120000000,0.230496454) -- (0.130000000,0.236185383) -- (0.140000000,0.241935484) --
  (0.150000000,0.247747748) -- (0.160000000,0.253623188) -- (0.170000000,0.259562842) --
  (0.180000000,0.265567766) -- (0.190000000,0.271639042) -- (0.200000000,0.277777778) --
  (0.210000000,0.283985102) -- (0.220000000,0.290262172) -- (0.230000000,0.296610169) --
  (0.240000000,0.303030303) -- (0.250000000,0.309523810) -- (0.260000000,0.316091954) --
  (0.270000000,0.322736031) -- (0.280000000,0.329457364) -- (0.290000000,0.336257310) --
  (0.300000000,0.343137255) -- (0.310000000,0.350098619) -- (0.320000000,0.357142857) --
  (0.330000000,0.364271457) -- (0.340000000,0.371485944) -- (0.350000000,0.378787879) --
  (0.360000000,0.386178862) -- (0.370000000,0.393660532) -- (0.380000000,0.401234568) --
  (0.390000000,0.408902692) -- (0.400000000,0.416666667) -- (0.410000000,0.424528302) --
  (0.420000000,0.432489451) -- (0.430000000,0.440552017) -- (0.440000000,0.448717949) --
  (0.450000000,0.456989247) -- (0.460000000,0.465367965) -- (0.470000000,0.473856209) --
  (0.480000000,0.482456140) -- (0.490000000,0.491169978) -- (0.500000000,0.500000000)}
\def\WidthMore{%
  (0.500000000,0.500000000) -- (0.510000000,0.508948546) -- (0.520000000,0.518018018) --
  (0.530000000,0.527210884) -- (0.540000000,0.536529680) -- (0.550000000,0.545977011) --
  (0.560000000,0.555555556) -- (0.570000000,0.565268065) -- (0.580000000,0.575117371) --
  (0.590000000,0.585106383) -- (0.600000000,0.595238095) -- (0.610000000,0.605515588) --
  (0.620000000,0.615942029) -- (0.630000000,0.626520681) -- (0.640000000,0.637254902) --
  (0.650000000,0.648148148) -- (0.660000000,0.659203980) -- (0.670000000,0.670426065) --
  (0.680000000,0.681818182) -- (0.690000000,0.693384224) -- (0.700000000,0.705128205) --
  (0.710000000,0.717054264) -- (0.720000000,0.729166667) -- (0.730000000,0.741469816) --
  (0.740000000,0.753968254) -- (0.750000000,0.766666667) -- (0.760000000,0.779569892) --
  (0.770000000,0.792682927) -- (0.780000000,0.806010929) -- (0.790000000,0.819559229) --
  (0.800000000,0.833333333) -- (0.810000000,0.847338936) -- (0.820000000,0.861581921) --
  (0.830000000,0.876068376) -- (0.840000000,0.890804598) -- (0.850000000,0.905797101) --
  (0.860000000,0.921052632) -- (0.870000000,0.936578171) -- (0.880000000,0.952380952) --
  (0.890000000,0.968468468) -- (0.900000000,0.984848485) -- (0.910000000,1.001529052) --
  (0.920000000,1.018518519) -- (0.930000000,1.035825545) -- (0.940000000,1.053459119) --
  (0.950000000,1.071428571) -- (0.960000000,1.089743590) -- (0.970000000,1.108414239) --
  (0.980000000,1.127450980) -- (0.990000000,1.146864686) -- (1.000000000,1.166666667)}
\begin{tikzpicture}[fa picture,fa map/.append style={shorten <=.7mm,shorten >=.7mm}]
 \node[fa head] at (31,57) {Width in \eqref{eq:explicit}};
 \node[fa head] at (109,57) {Resonant forcing at $E_0$, $\ep j=1/2$};
 \draw[fa rule] (66,0)--(66,59);
 \begin{scope}[shift={(10,6)},x=47mm,y=34mm]
  \draw[fa axis] (0,0)--(1.12,0) node[below=.7mm] {$\theta$};
  \draw[fa axis] (0,0)--(0,1.33) node[below right=1mm] {$\Omega(\theta)$};
  \draw[fa guide] (0,.5)--(1,.5) (.5,.5)--(.5,0);
  \draw[draw=faLow,fa heavy] \WidthLess;
  \draw[draw=faHigh,fa heavy,fa dash] \WidthMore;
  \fill[draw=none,fill=faLow] (0,1/6) circle[radius=.74mm];
  \fill[draw=none,fill=faInk] (.5,.5) circle[radius=.86mm];
  \draw[draw=faHigh,line width=.9pt,fill=white] (1,7/6) circle[radius=.94mm];
  \node[anchor=east] at (-.033,0) {$5/2$};
  \node[anchor=east] at (-.033,1/6) {$8/3$};
  \node[anchor=east] at (-.033,.5) {$3$};
  \node[below=1mm] at (0,0) {$0$};
  \node[below=1mm] at (.5,0) {$\theta_*=\frac12$};
  \draw (1,.022)--(1,-.022) node[below=.5mm] {$1$};
  \node[fa label,text=faLow] at (.25,.123) {$\Omega<3$};
  \node[fa label,text=faHigh] at (.64,1.026) {$\Omega>3$};
 \end{scope}
 \draw[fa guide] (108,53)--(108,37.5);
 \node[fa label,fill=white] at (108,50.5) {cut $N$};
 \node[fa label,text=faLow] at (84,50.5) {$|k|^2=j$};
 \node[fa label,text=faHigh] at (133,50.5) {$|l|^2=j+3$};
 \node[text=faLow] (x) at (82,40) {$x_k=e^{\lambda t}$};
 \node[text=faHigh] (y) at (135,40) {$r(u_l,y_l)^{\mathsf T}$};
 \draw[fa map] (x.east)--node[above=.65mm,fill=white] {$r_2\widehat\phi(l-k)$} (y.west);
 \node[fa label] at (108,32.8) {forced term $r_2\widehat\phi(l-k)\,t e^{\lambda t}$, \ $\lambda=-\rho-j$};
 \draw[fa rule] (70,28.2)--(148,28.2);
 \node[fa head] at (109,24.4) {Consequence on a putative linear graph};
 \node (b) at (81,14) {$b$};
 \node[text=faHigh] (c) at (136,14) {$b'\ne0$};
 \draw[fa map] (b.east)--node[above=.4mm] {$\mathcal L_0-\lambda I$} (c.west);
 \node[text=faLow] (pb) at (81,1.5) {$\pi b\ne0$};
 \node[text=faHigh] (pc) at (136,1.5) {$\pi b'=0$};
 \draw[fa map] (b.south)--node[left=.9mm] {$\pi$} (pb.north);
 \draw[fa map] (c.south)--node[right=.9mm] {$\pi$} (pc.north);
 \node[fa label] at (109,7) {$r b'_l=r_2\widehat\phi(l-k)\ne0$};
\end{tikzpicture}
\caption{Width \eqref{eq:explicit} for $d=1/2$, $D=5/3$, $\omega=1$,
$L_\alpha=5$ (left, step $1/100$). The open circle marks the left
limit $11/3$ at $\theta=1$. At right, resonance at $E_0$ for
$\ep j=1/2$ and $1\le j\le N<j+3$ yields $0\ne b'\in\ker\pi$
on a putative invariant linear graph (schematic).}
\label{fig:edge}
\end{figure}

\subsection{Equilibria in a graph on a fixed ball}
A graph on a fixed ball need not be prescribed to pass through $E_s$.
To apply the obstruction at a chosen equilibrium, we show that a
uniformly bounded family with a common Lipschitz bound must eventually
contain all these equilibria.

\begin{lem}\label{lem:forced}
For fixed bounds on graph values and Lipschitz constants in
\eqref{eq:family}, every locally invariant graph on $P_N B_R$
contains all the $E_s$, $0\le s\le1$, once $N$ is large and $\ep$
small, independently of one another.
\end{lem}
\begin{proof}
At the graph point over $p=(0,0,s)$, set $b=\nm u+\nm q$.
By \eqref{eq:family} and the uniform bounds, $\nm{g(u,p+q)}\le Cb$.
As $\Delta p=0$, we have $\nm{p_t}\le Cb$ at time zero.
By local invariance and the Lipschitz estimate, the $H^4$ norms of the
right difference quotients of $(u,q)$ at zero have limit superior at
most $Cb$. The quotients converge to $(u_t,q_t)$ in $H^2$, so weak
lower semicontinuity gives $\nm{u_t}+\nm{q_t}\le Cb$. Since
$q_t=\Delta q+Qg(u,p+q)$ and $q$ has energies above $N$,
$(N+1)\nm q\le\nm{\Delta q}\le Cb$.

Rearranging the fast equation gives the elliptic identity
\[
 (\alpha(z)-\ep d\Delta)u
 =\alpha(z)H(q_y)+\ep\big((3d-\rho)u-u_t\big),
\]
where $q_y$ is the $y$-component of $q$. We claim that
$\nm u\le C(\nm q+\ep b)$ uniformly in $\ep$. At each fixed $\ep>0$, this
identity shows that $\Delta u\in H^4$. We apply $\partial^\beta$ with
$|\beta|=i\le4$ and pair with $\partial^\beta u$ in $L^2$, using
$\alpha(z)\ge1$ and integration by parts for the diffusion term.
For $i\ge1$, the product rule and the uniform $H^4$ bound on $\alpha(z)$
give $\noo{[\partial^\beta,\alpha(z)]u}0\le C\noo u{i-1}$.
Induction on $i=0,\dots,4$ yields $\nm u\le C(\nm q+\ep b)$. Combining this with
$\nm q\le C b/(N+1)$, we obtain $b\le C\big((N+1)^{-1}+\ep\big)b$, so $b=0$
once $N$ is sufficiently large and $\ep$ is sufficiently small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
\partlab{1} When $d=1$ and $D+\omega<3$, formula \eqref{eq:explicit} gives
$\Omega(\theta)=D+\omega<3$ on $[0,1)$, so Theorems~\ref{thm:graphs}
and~\ref{thm:limits} (proved in Sections~\ref{sec:prepare}--\ref{sec:flow})
apply on every closed subinterval of positive length in $[0,1)$. When
$D+\omega=3$, equation \eqref{eq:resonance} holds for every $s\in[0,1]$ and
every $j$. Because $\alpha(s)=1+L_\alpha s^2$ ranges over a nondegenerate
interval, we may choose $s\in[0,1]$ (independent of $N$) such that
$a_s=\alpha(s)/\ep\notin\ZZ\cup(D+\ZZ)$. Then the second root
$j-a_s+D$ in \eqref{eq:roots} is never an integer. At $s=0$ it is
$j-1/\ep+D$, which is strictly
negative whenever $\ep(N+D)<1$ (since $j\le N$). In either case,
Lemma~\ref{lem:liptangent} and the contradiction following \eqref{eq:roots}
exclude a locally invariant Lipschitz graph germ through $E_s$.

\partlab{2} When $d<1$, formula \eqref{eq:explicit} shows that
$\Omega(\theta)<3$ for all $0\le\theta<\theta_*$, so Theorems~\ref{thm:graphs}
and~\ref{thm:limits} apply on every closed subinterval of positive length in
$[0,\theta_*)$. To approach $\theta_*$ from below with $\nm{\D q}\to0$, set
$J_i=[\theta_*-2/i,\theta_*-1/i]$ for all sufficiently large integers $i$, with
corresponding positive margins $\gamma_i$, rate parameters $\nu_i=\gamma_i/4$,
and slope tolerances $\mu_i=1/i$, and fix a single $a_0\in(\theta_*,1)$. For
each $i$, comparing the interval length $|J_i|/\ep$ with the step of the
progression from Theorem~\ref{thm:graphs} supplies $\ep_i>0$ such that every
$0<\ep\le\ep_i$ admits a cut $n$ above the threshold $n_*$ with $\ep n\in J_i$.
We decrease the $\ep_i$ inductively so that $\ep_{i+1}<\ep_i/2$.
Using stage $i$ for $\ep\in(\ep_{i+1},\ep_i]$, we obtain graphs with
$\ep n\to\theta_*$ from below and $\nm{\D q}\to0$. The constants $C$
of Section~\ref{sec:statements} are uniform in $i$.

Next, suppose $j\le N<j+3$ with $j,j+3\in\mathcal S$,
$\theta_*\le\ep j\le1/(1-d)$, and $j>dD\theta_*/(1-\theta_*)$. By
\eqref{eq:target}, we have $\ep j/\theta_*\in[1,1+L_\alpha]$, so we can choose
$s\in[0,1]$ such that $\alpha(s)=\ep j/\theta_*$. Then $a_s=j/\theta_*$, and
equation \eqref{eq:resonance} holds because $(3-D)(1-(1-d)\theta_*)=\omega$.
The second root in \eqref{eq:roots} equals $D-j(\theta_*^{-1}-1)/d$, which is
strictly negative by the assumed lower bound on $j$. Thus
Lemma~\ref{lem:liptangent} and the contradiction following \eqref{eq:roots}
rule out any locally invariant Lipschitz graph germ over $P_N v$ through $E_s$.
Along a sequence as in part~(2), suppose $\ep N\le1/(1-d)$ and
$\ep(N-2)\ge\theta_*$. For large $N$ the pair from Lemma~\ref{lem:arith}(2)
satisfies both bounds since $j\ge N-2$. By Lemma~\ref{lem:forced} the
graph contains the very $E_s$ at which we have excluded a germ.

Finally, suppose $\ep N\ge1/(1-d)$ along a sequence with $\ep\downarrow0$,
$N\to\infty$, and uniformly bounded, uniformly Lipschitz locally invariant
graphs on $P_N B_R$. By Lemmas~\ref{lem:forced} and~\ref{lem:liptangent} at
$E_0$, we obtain an invariant linear graph
$(u,v)=(U_0p,p+Q_0p)$ with $P_N Q_0=0$ and slope at most $B_0$.
The projected dynamics is $p_t=\Delta p+Ep$, with $\nm E\le C(1+B_0)$
by the slow equations. At $E_0$ the $y$-entry of the leading response
$K_\theta$ is $c/(1-(1-d)\theta)$. We use a retained mode near its pole
at $1/(1-d)$, which is $2$ for $d=1/2$.

Since consecutive represented energies differ by at most three there
is an $i\in\mathcal S$ with $0\le((1-d)\ep)^{-1}-i\le3$ and $i\le N$.
Let $p$ be a unit pure $y$-wave of energy $i$ and $\Pi_i$ the projection
onto that energy. As $\Pi_i Q_0p=0$, projecting the fast equation and
using $u_t=U_0(\Delta p+Ep)$ gives
\[
 (1-\ep(1-d)i)\Pi_i U_0 p
       =c p_y+\ep(3d-\rho)\Pi_i U_0 p-\ep\Pi_i U_0 E p .
\]
Since $0\le1-\ep(1-d)i\le3\ep(1-d)$ and $\nm{p_y}=1$, estimating both sides in
$H^4$ gives $c\le C\ep B_0(1+B_0)$, which fails for sufficiently small $\ep$
along any sequence with bounded $B_0$. This proves \eqref{eq:necessary}.
\end{proof}

\subsection{Spatially homogeneous reactions}
The coupling between resonant waves can also be generated without explicit
spatial dependence, at a nonconstant equilibrium of a translation-invariant
system. We introduce a second fast component to relay the coupling formerly
supplied by $\phi$, while preserving the width formula \eqref{eq:explicit}.

In \eqref{eq:family} we impose
$3\kappa(c_4 R_+)^2\le1/12$ and $D+11\omega/12\ge5/2$.
Both the choice realizing arbitrary $\theta_*$ and the parameters in
Figure~\ref{fig:edge} allow these bounds. We remove $\phi x$ from the
$y$-equation, add the lower order term $\tau b$ to the $u$-equation
for any fixed $\tau\ne0$, and adjoin a fast field $b$ and a slow
field $W$ governed by
\begin{equation}\label{eq:relay}
 b_t=d\Delta b-\rho b+\ep^{-1}\alpha(z)(e^W x-b),\qquad
 W_t=\Delta W+W+w^2 .
\end{equation}
Fix $0<\lambda_0'<\sqrt{(R^2-1)/24}$ and set
\[
 W_*=\lambda_0'\sum_{i=1}^3\cos\xi_i .
\]
Since $\Delta W_*=-W_*$, we obtain equilibria $E_s^*$ by adjoining
$b=0$ and $W=W_*$ to $E_s$. We have $\nm{W_*}^2=24(\lambda_0')^2$,
so the slow fields lie in $B_R$ and their projections lie in $P_N B_R$
at every cut.

\begin{cor}\label{cor:hom}
Theorem~\ref{thm:sharp} holds for this spatially homogeneous system
with $E_s^*$ in place of $E_s$. In part (1) with $D+\omega=3$,
one can use $E_0^*$ whenever $\ep(N+D)<1$.
The dimension formula \eqref{eq:rank} now has $m=4$.
\end{cor}
\begin{proof}
We check the width and then trace the resonant forcing through the new
fast equation.

\head{Width and gap test}
On the critical branch, the added fast component satisfies $b=e^W x$, the fast
Jacobian is $-\alpha(z)I$, and the slow reactions do not depend on $b$. Hence
the averaged response matrix gains a diagonal entry $1$ with no off-diagonal
couplings to it. In the first three rows the deleted derivative
$\partial_x(\phi x)=\phi$ has mean zero. With the strengthened bounds, the
$y$-diagonal entry satisfies
\[
 D-\rho+\omega\avg{r(1-3\kappa y^2)}\ge D-\rho+11\omega/12\ge1,
\]
so the extreme eigenvalues of $\Sym\avg{M_\theta}$ are unchanged from
\eqref{eq:family}, establishing \eqref{eq:explicit}. Moreover, testing $\D_v g$
at zero on a constant $x$-input gives $L_g\ge\rho=3/2$ from the first slow
component alone, so \eqref{eq:y7third} is at least $1$ independently of the
norm chosen on the fast components.

\head{Linearization and Lemma~\ref{lem:liptangent}}
Write $\mathcal L_s$ now for the linearization at $E_s^*$.
The $W$-equation has eigenvalue $1-i$ at energy $i$,
while the $b$-equation has rate $-di-\rho-a_s$ and forcing $a_s e^{W_*}x$.
The $(u,y)$ block \eqref{eq:receiver} now receives the forcing
$(\tau\widehat b(l),0)^{\mathsf T}$ at wave $l$. The proof of
Lemma~\ref{lem:liptangent} applies. The system is block triangular in
$(x,z,W)$, $b$, $(u,y)$, so injectivity follows by solving the
rows successively. Integrating the forced $b$-row increases the
polynomial degree by at most one. For each fixed $l$, the two successive
integrations involve only three fixed receiving rates and the input rates
$-\rho-|k|^2$, so all nonzero rate differences are bounded away from zero, and
the forcing coefficients are absolutely summable.

\head{Resonant forcing}
In every appeal to \eqref{eq:resonance} in the proof of
Theorem~\ref{thm:sharp}, the $b$-rate $-di-\rho-a_s$ cannot equal $-\rho-j$,
because equality would require $i=(j-a_s)/d$, which is either negative or
nonintegral in each case. Likewise, the $W$-rates $1-i$ are integers, whereas
$-\rho-j$ is a half-integer. On the putative invariant linear graph,
choose a generalized $\lambda$-eigenvector $b_0$, $\lambda=-\rho-j$,
with $x$-component the single wave $k$ of energy $j$ and amplitude one,
as in the argument after \eqref{eq:roots}. Its $z$- and $W$-components
vanish. The vector $b'=(\mathcal L_s-\lambda I)b_0$ has zero $x$-, $z$-
and $W$-rows. Since a power of $\mathcal L_s-\lambda I$ annihilates
$b'$ and its $b$-row now receives no forcing, that row also vanishes
by nonresonance. Writing $\widehat b(l)$ for the coefficient of the
fast field $b$ in $b_0$, we thus obtain
\[
 \widehat b(l)=
 \frac{a_s\,\widehat{\exp(W_*)}(l-k)}{d|l|^2+a_s-j} .
\]
Expanding $\exp\big(\tfrac12\lambda_0'(e^{i\xi_h}+e^{-i\xi_h})\big)$
in each coordinate $h=1,2,3$ shows that every Fourier coefficient
of $\exp(W_*)$ is strictly positive. As before, the $(u,y)$ rows
$b'_l$ lie in $\ker(C_{|l|^2}-\lambda I)$, so $\pi b'=0$. At
$|l|^2=j+3$ a nonzero left $\lambda$-eigenvector $r=(r_1,r_2)$ of
$C_{j+3}$ has $r_1\ne0$ since $\omega/c\ne0$. Hence
$r b'_l=r_1\tau\widehat b(l)\ne0$, the required contradiction.

\head{Graphs on a fixed ball}
For $N\ge1$ we have $P_N W_*=W_*$. In Lemma~\ref{lem:forced} we
include $\nm b$ in the displacement from $E_s^*$. Since $x=q_x$,
the new fast target $e^W x$ has $H^4$ norm at most $C\nm q$, and the
term $\tau b$ contributes at most $C\ep\nm b$ to the elliptic estimate
for $u$. The same absorption therefore applies.
In the high-ratio regime $\ep N\ge1/(1-d)$, applying Lemmas~\ref{lem:forced}
and~\ref{lem:liptangent} at $E_0^*$ introduces the projected term
$\ep\tau\Pi_i b$ into the $u$-row of linear invariance. This term is
bounded by $C\ep B_0$ for the unit input $p$, so the same contradiction
follows. All choices of cuts and parameters are unchanged.
\end{proof}

\section{Extension of the reactions and fast estimates}\label{sec:prepare}
We turn to the construction in Theorem~\ref{thm:graphs}. Backward
continuation in the low coordinates can leave any fixed ball. We
therefore extend the slow argument of both reactions by a smooth
Fourier cutoff while keeping the fast variable close to the branch.
The extension must preserve the estimate on the averaged matrix
in a band and admit bounds two derivatives below the graph norm.

\subsection{Choice of scales}
We fix intermediate radii and exponential rates satisfying
\begin{equation}\label{eq:choices}
 R<R_1<R_2<R_3<R_+,\qquad
 0<\sigma_0<1,\qquad
 (1+\sigma_0)a_0<b<b_1<b_2<a .
\end{equation}
We raise $n_*$ finitely many times, always with $\ep\le a_0/n$.
Thus we can make an error $\CS/\sqrt n$ smaller than any prescribed
positive number depending on $\gamma,\mu,\nu$. In the auxiliary
system we seek bounds by $C$ in $H^3$ and by $\CS$ in $H^4$ on the
arguments of the reactions. Section~\ref{sec:uniform} will give
$H^4$ bounds by $C$ on physical graph data.

\subsection{Cutoffs of Fourier coefficients}
Fix a low energy cutoff $L_0$ and a band half-width $B\ge3$, assuming
$n\ge 2(B+L_0+1)$. We split the Fourier coefficients of $v$ into two
lists according as the energy is $\le L_0$ or $>L_0$. Within each list,
we group the modes into blocks in increasing order of energy, each block
consisting of a single complete energy shell except that the band
$[n-B,n+B]$ forms one combined block in the second list. Write $v_j$ for the
$j$-th block in a list and set $r_j^2=\sum_{i\le j}\nm{v_i}^2$ for the
cumulative squared $H^4$ norm within that list. Given a smooth nonincreasing
cutoff function $\chi:[0,\infty)\to[0,1]$ equal to $1$ on $[0,R_2]$ and $0$ on
$[S,\infty)$, we act on each block by
\[
 v_j\longmapsto \chi_j v_j,\qquad \chi_j=\chi(r_j).
\]
In the first list, we set $S=R_3$ and call the resulting low-frequency field
$\ell$. In the second list, we take $S=R_2 e^{1/\eta}$ with $0<\eta<1$, and
define $\chi(r)$ as a fixed smooth cutoff of $\eta\log(r/R_2)$ transitioning
from $1$ to $0$ on $[0,1]$. Then $|r^i\chi^{(i)}(r)|\le C_i\eta$ for every
$i\ge1$ in the second list. Let $\bar v=\scrC(v)$ denote the sum of the two
outputs, and write $\chi_b$ for the scalar factor applied to the band block.
This modification of the cutoff in \cite[\S5.1]{Lu} allows the band factor to
vary slowly without enlarging the range of $\ell$.

The derivative bounds below are independent of $S$. The value bounds
in \eqref{eq:cutval} and \eqref{eq:Ecut} retain $S$. For $i=2,3,4$,
derivatives acting on an $H^i$ argument are understood by continuous
extension from trigonometric polynomials.

\begin{lem}
The map\label{lem:cut} $\scrC$ is smooth on $H^4$, restricts to the identity on $B_{R_2}$,
and satisfies
\begin{align}
 \nm\ell&\le R_3,\qquad
 \nm{\bar v-\ell}\le S,\qquad \nm{\bar v}\le\nm v, \label{eq:cutval}\\
 \noo{\D\scrC(v)Y}i&\le C\noo Yi,\qquad
 \noo{\D^2\scrC(v)[X,Y]}i\le C\nm X\noo Yi, \label{eq:cutder}\\
 \nm{(\D\scrC(v)-\chi_b I) I_B}&\le C\eta
       \quad\text{in }\mathcal L(H^4). \label{eq:cutband}
\end{align}
The error in \eqref{eq:cutband} is supported at energies $\ge n-B$.
Moreover, the map $\E(v)=\D\scrC(v)\Delta v$ is $C^1:H^4\to H^2$ and obeys
\begin{equation}\label{eq:Ecut}
 \noo{\E(v)}2\le C\min(\nm v, R_3+S),\qquad
 \noo{\D\E(v)X}2\le C\nm X .
\end{equation}
\end{lem}
\begin{proof}
In the estimates for each list, $S$ denotes its own cutoff radius.

\head{Values in \eqref{eq:cutval}}
Every nonzero output block lies in a prefix of norm at most $S$.
Since $0\le\chi_j\le1$, this gives \eqref{eq:cutval}.
For $\nm v<R_2$ all factors equal one.

\head{Derivatives in \eqref{eq:cutder}}
Set $\beta=\eta$ on the second list and $\beta=1$ on the first. On transition
blocks (those satisfying $R_2\le r_j\le S$), the chain rule and our derivative
bound on $\chi$ yield, for each $k\ge1$,
\[
 |\D^k\chi_j[X_1,\ldots,X_k]|
 \le C_k\beta\,r_j^{-k}\prod_{h=1}^k\nm{(X_h)_{\le j}},
 \qquad
 \sum_{j\ {\rm in\ transition}}\frac{\nm{v_j}^2}{r_j^2}
       \le 1+2\log(S/R_2).
\]
The first transition block contributes at most one to the sum. For
subsequent blocks, the summands are bounded by
$\int_{r_{j-1}^2}^{r_j^2}x^{-1}\dd x$, whose sum is at most
$2\log(S/R_2)$. Thus $\beta^2(1+2\log(S/R_2))\le C$ in both lists.
If all derivatives fall on $\chi_j$ in $\chi_j v_j$, we use this bound
after squaring. Otherwise one input replaces $v_j$ and we sum the
squared norms of the blocks of that input.

Let $\omega_j$ be one plus the largest energy of block $j$.
For a weak input $Y\in H^i$ in a prefix we use
$\nm{Y_{\le j}}\le C\omega_j^{(4-i)/2}\noo Yi$. The output weight in
$H^i$ cancels the power of $\omega_j$ since the weights are comparable
within a block, even on the band. When $Y_j$ itself replaces $v_j$,
we sum its $H^i$ norms squared directly. This proves \eqref{eq:cutder}
and its higher order versions. The estimates at the next two orders,
first for finitely many output blocks and then by passage to the limit,
justify Taylor expansion in these operator norms and smoothness on $H^4$.

\head{Band estimate \eqref{eq:cutband}}
Let $j_b$ be the band index in the second list, and take $Y=I_B Y$,
$\nm Y=1$. The error $(\D\scrC(v)-\chi_b I)Y$ vanishes on the first
list and on blocks $j<j_b$ of the second. For $j\ge j_b$ in the second
list its $j$-th block is $(\D\chi_j(v)Y)v_j$, since the direct term
$\chi_b Y$ cancels. In particular the error has energies $\ge n-B$.
For these indices
\[
 \D(r_j^2)Y=2(v_{j_b},Y_{j_b})_{H^4}.
\]
If $r_{j_b}=0$ the error vanishes, using also that $\chi$ is constant
near zero. Otherwise $|r_j\chi'(r_j)|\le C\eta$ and
$\nm{v_{j_b}}\le r_{j_b}$ imply
\[
 \nm{(\D\chi_j(v)Y)v_j}\le C\eta\,r_{j_b}\frac{\nm{v_j}}{r_j^2},
 \qquad
 \sum_{j\ge j_b}\frac{\nm{v_j}^2}{r_j^4}
 \le \frac{1}{r_{j_b}^2}+\int_{r_{j_b}^2}^\infty x^{-2}\dd x
 =\frac{2}{r_{j_b}^2}.
\]
Summing the squared errors gives \eqref{eq:cutband}.

\head{The map $\E$ in \eqref{eq:Ecut}}
The derivative estimates give $C^1$ regularity of $\E:H^4\to H^2$.
Only prefixes of norm at most $S$ in each list contribute to its
value. Applying \eqref{eq:cutder} at $i=2$ to $\Delta v$ on these
prefixes gives the first bound. In
$\D\E(v)X=\D^2\scrC(v)[X,\Delta v]+\D\scrC(v)\Delta X$
the second term is bounded by $C\nm X$. For the first we use
$\nm{(\Delta v)_{\le j}}\le\omega_j r_j$ and
$\nm{\Delta v_j}\le\omega_j\nm{v_j}$. The $H^2$ output weight cancels
$\omega_j$. The remaining sums are those for \eqref{eq:cutder}, since
the extra $r_j$ in the prefix estimate cancels one inverse power
from the cutoff derivative.
\end{proof}

\subsection{Dissipation in a varying inner product}
Set $F(\xi,v)=f_u(\xi,h(\xi,v),v)$, and define the symmetric matrix field
\[
 H(\xi,v)=\int_0^\infty e^{(F+b_2 I)^{\mathsf T}t}
                              e^{(F+b_2 I)t}\dd t
\]
on the pointwise branch range. Here $H$ denotes a metric, distinct from
the cubic function in Section~\ref{sec:obstruct}. By \eqref{eq:branch}
and $b_2<a$, triangularization bounds the exponentials by a fixed
polynomial in $t$ times $e^{-(a-b_2)t}$. Differentiation by variation of
constants gives bounds of the same form with higher polynomial degrees.
Thus $H$ is smooth and uniformly positive definite. Integrating the
time derivative of the integrand gives the Lyapunov identity
\begin{equation}\label{eq:lyap}
 F^{\mathsf T}H+HF=-2b_2 H-I.
\end{equation}
Given a reference field $z$ taking values in the branch range, an integer
$0\le i\le4$, and a shift parameter $\Lambda\ge1$, we define the weighted norm
$|X|_{i,\Lambda,z}$ by
\begin{equation}\label{eq:weight}
 |X|_{i,\Lambda,z}^2=
 \sum_{r=0}^i\binom ir\Lambda^{i-r}
 \sum_{|\alpha|=r}\frac{r!}{\alpha!}
 \int_{\TT^3}(\partial^\alpha X)^{\mathsf T}H(\xi,z)
                                    \partial^\alpha X\dd\xi .
\end{equation}
When $H$ is replaced by $I$, we write $|X|_{i,\Lambda}$.
Its squared Fourier weight is $(\Lambda+|k|^2)^i$. Since $H$ is uniformly
positive definite and bounded on the branch range, $|X|_{i,\Lambda,z}$ and
$|X|_{i,\Lambda}$ are equivalent with constants independent of $\Lambda$ and
$z$.

We write $\noo{\cdot}\infty$ for the pointwise supremum norm. Fix
$i\in\{2,3,4\}$, and assume that $z$ takes values in the branch range with
$\noo z3+\noo{z_t}2\le C$. Let $B_0$ be a matrix field uniformly close in $C^0$
to $F(\xi,z)$ with $\noo{B_0}{\max(3,i)}\le M$. For any solution of
\begin{equation}\label{eq:fastlinear}
 X_t=d\Delta X+A X+\ep^{-1} B_0 X+J_0,
\end{equation}
writing $|\cdot|=|\cdot|_{i,\Lambda,z}$, we obtain the dissipation inequality
\begin{equation}\label{eq:energy}
 \frac{d}{dt}|X|\le -\frac{b_1}{\ep}|X|+|J_0|,
\end{equation}
provided that $\noo{B_0-F(\xi,z)}\infty$ is sufficiently small in terms of the
fixed data, $\Lambda$ is sufficiently large in terms of $M$, and $\ep$ is
sufficiently small. We differentiate $|X|^2$ in time. Since
$\noo{H_t}\infty\le C$, the time derivative of the metric contributes at most
$C|X|^2$. Integrating the diffusion term by parts and using the uniform bound
on $\nabla H$ to absorb the cross term into half of the gradient dissipation
likewise leaves an error of at most $C|X|^2$. For any matrix multiplier $B_0$
and $1\le|\alpha|=r\le4$, the product rule together with the embeddings
$H^2\subset L^\infty$ and $H^1\subset L^4$ yields the commutator bound
\begin{equation}\label{eq:comm}
 \noo{[\partial^\alpha,B_0]X}0\le
 C\noo{B_0}{\max(3,r)}\noo X{r-1},\qquad 1\le|\alpha|=r\le4 .
\end{equation}
Because $|X|_{i-1,\Lambda}\le\Lambda^{-1/2}|X|_{i,\Lambda}$, the commutators
contribute at most $CM|X|^2/(\ep\sqrt\Lambda)$ to $\frac{\dd}{\dd t}|X|^2$.
Finally, the term $AX$ contributes at most $C|X|^2$, while \eqref{eq:lyap} and
$b_1<b_2$ supply the leading dissipation $-2b_2|X|^2/\ep$. Choosing the
pointwise error small, $\Lambda$ large relative to $M$, and $\ep$ small yields
\eqref{eq:energy}. We use differential norm inequalities in integrated
form or with upper right derivatives where the norm vanishes.
Note also that \eqref{eq:comm} gives, for any matrix multiplier $G\in H^4$,
\begin{equation}\label{eq:weightedprod}
 \nm{GX}\le C\big(\noo G\infty
          +\nm G/\sqrt\Lambda\big)|X|_{4,\Lambda},
\end{equation}
and the same inequality holds with $\nm{GX}$ replaced by $|GX|_{4,\Lambda}$.

We also record the top-order chain rule and fractional-order substitution
bounds. For a smooth function $D_0(\xi,w)$ on a fixed compact range
and a field $w$ in that range with $\noo w3\le C$, we have
\begin{equation}\label{eq:tame}
 \noo{\partial^\alpha D_0(\xi,w)-(D_0)_w\partial^\alpha w}0\le C
 \qquad (|\alpha|=4),
\end{equation}
because in every remainder term at most two factors carry derivatives of order
two or higher (two second derivatives lie in $L^4$, a third derivative lies in
$L^2$, and first derivatives are uniformly bounded in $L^\infty$). The same
product estimates, combined with Taylor's formula with integral remainder,
give smooth substitution on $H^i$ for $i=2,3,4$. In particular,
$H^2$, $H^3$ and $H^4$ are Banach algebras.

For real exponents $2\le s\le4$ (used in Section~\ref{sec:sharpnorm}), the
$H^s$ algebra bound follows by Fourier convolution since Fourier coefficients
of $H^s$ fields are absolutely summable. For substitution, we first
extend the function smoothly from the compact pointwise range, with
compact support. Writing $w_j$ for the truncation of $w$ to frequencies
$|k|\le 2^j$, we telescope the output as the value at $w_0$ plus the
successive differences. Each difference equals $w_{j+1}-w_j$ times an integral
of a derivative whose spatial derivatives of orders $i\le5$ are bounded in
supremum norm by $C2^{ij}$ (by the chain rule and absolute Fourier
summability of $w$). By the product rule, the $L^2$ norm of this difference
on output frequencies $|k|\asymp 2^l$ is bounded by
$C\min(1,2^{5(j-l)})\noo{w_{j+1}-w_j}0$. Multiplying by $2^{sl}$ and applying
Young's inequality with the summable kernel $2^{s(l-j)}\min(1,2^{5(j-l)})$
establishes boundedness of substitution on bounded subsets of $H^s$ (the
lowest block $w_0$ is bounded directly). Applying the same argument to the
derivatives and integrating along line segments gives the local Lipschitz
estimate on bounded subsets of $H^s$.

\subsection{A forward invariant tube}
In the auxiliary parabolic system we evaluate both reactions at
$\bar v=\scrC(v)$, so the equations are
\begin{equation}\label{eq:prep}
 u_t=d\Delta u+A u+\ep^{-1}f(u,\bar v),\qquad
 v_t=\Delta v+g(u,\bar v).
\end{equation}
Abbreviating $|X|_* = |X|_{4,\Lambda,\ell}$, we choose the parameters so that
the closed tube
\begin{equation}\label{eq:tube}
 |u-h(\ell)|_*\le Y
\end{equation}
is forward invariant for every $v$. Note that at fixed $Pv$, the section of
\eqref{eq:tube} is convex because $\ell$ depends only on $Pv$.

First, for both \eqref{eq:pde} and \eqref{eq:prep}, the heat variation-of-constants
formula defines a unique local $H^4$ semiflow that is $C^1$ in both the
initial data and positive $\ep$. Indeed, on a small closed ball inside the
open pointwise domain, the integral operator on continuous paths has Lipschitz
constant bounded by $t$ times a bound for the reaction derivative (including
$A$ and $\ep^{-1}$). For small $t$, this yields a contraction around the free
heat solution with the same bound for the derivative along paths.
A convergent Neumann series gives differentiability and the linearized
equation. Iteration extends both properties to any compact interval of existence.
Solutions are $C^1$ in time with values in $H^2$ by the equation or the
integral formula. For positive time, iterating the smoothing bound
$\noo{e^{d t\Delta}}{H^i\to H^{i+1}}\le C_d(1+t^{-1/2})$ on nested time
intervals yields spatial regularity to any order. The scalar block factors of
$\scrC$ preserve higher-norm bounds, and the derivatives of $\scrC$ satisfy
higher-norm estimates on bounded sets by applying the product rule block by
block. The same argument proves smoothing of variations and justifies our
differential energy estimates by evaluating at positive time and passing to the
limit as $t\downarrow0$.

To choose the parameters, first fix $\eta\in(0,1)$ and hence
$S=R_2 e^{1/\eta}$. We require $L_0\ge\Lambda$. Then
$|\bar v-\ell|_{4,\Lambda}\le C S$ and
$\noo{\bar v-\ell}3\le S/\sqrt{1+L_0}$. Since $\nm\ell\le R_3<R_+$, taking
$L_0$ sufficiently large ensures that $\ell+t(\bar v-\ell)$ has pointwise
size strictly less than $c_4R_+$ for all $t\in[0,1]$. By compactness of the
branch range, we may also ensure that $(h(\ell),\ell+t(\bar v-\ell))$ remains
inside a fixed compact subset of the smooth domain. Since $f(h(\ell),\ell)=0$,
applying \eqref{eq:weightedprod} to the integral of $f_v$ along this segment
gives $|f(h(\ell),\bar v)|_*\le C(S)$, independently of $\Lambda$ and $L_0$.
We choose $Y$ so large that $C(S)\le b_1Y/8$. Inside \eqref{eq:tube}
we have $\noo{u-h(\ell)}3\le CY/\sqrt\Lambda$. For any sufficiently
small prescribed $\delta_0>0$, choosing first $\Lambda$ and then
$L_0$ sufficiently large gives throughout the tube
\begin{equation}\label{eq:preparebounds}
 \noo u3+\noo{\bar v}3\le C,\qquad
 \nm u+\nm{\bar v}\le C(1+Y+S),\qquad
 \noo{u-h(\ell)}3+\noo{\bar v-\ell}3\le \delta_0,
\end{equation}
so in particular all
arguments $(u,\bar v)$ remain in a fixed compact pointwise subset of the
smooth domain. Applying \eqref{eq:cutder}--\eqref{eq:Ecut} to the first list
gives $\noo{\ell_t}2\le C$ (since $\noo{g(u,\bar v)}2\le C$) as well as
$\nm{\ell_t}+\noo\ell 6\le C(L_0)$.

We now apply \eqref{eq:energy} to $u-h(\ell)$, taking $B_0$ to be the integral
average of $f_u$ along the segment from $h(\ell)$ to $u$ at fixed $\bar v$.
The upper bound for $\nm{B_0}$ depends only on $S$, $Y$ and the fixed
data, so we can impose the required lower bound on $\Lambda$ before
choosing $L_0$. The non-reaction
forcing obeys $|d\Delta h(\ell)+A h(\ell)-h_v(\ell)\ell_t|_*\le\CS$, so for
sufficiently small $\ep$ the total forcing norm is at most $b_1Y/(4\ep)$.
Consequently, at positive times, the derivative of $|u-h(\ell)|_*$ is strictly
negative whenever $|u-h(\ell)|_*$ equals $Y$ or $Y/2$. This rules out first
contact from the interior of either closed tube. For initial data on the
boundary, multiplying the initial value of $u-h(\ell)$ by $1-\delta$ (at fixed
$v$) and letting $\delta\downarrow0$ by continuous dependence on compact
existence intervals shows that both closed tubes ($Y$ and $Y/2$) are forward
invariant.

The same dissipation estimate holds for $B_0=f_u(u,\bar v)$ and for
averaged fast derivatives along segments satisfying the same bounds
and closeness to the branch. At orders $i=2,3$ in \eqref{eq:weight}
we can use a \emph{fixed} large shift independent of $\eta$, since the
uniform $H^3$ bounds in \eqref{eq:preparebounds} suffice.

Forward solutions in \eqref{eq:tube} exist globally. The slow forcing
is bounded by $\CS$ in $H^4$, so $\nm{v(t)}$ remains bounded on finite
intervals. At a finite endpoint the integral formula has a limit by
boundedness of the sources and strong continuity, and the pointwise
arguments stay in a compact subset of the smooth domain. All choices
in this section are independent of the band half-width $B$ and of the
progression.

\section{The cone inequality at the last retained energy}\label{sec:cone}
We derive a quadratic cone inequality for the linearization of
\eqref{eq:prep} along a single trajectory in \eqref{eq:tube}. This lets
us center the decay rate at a number $\lambda(t)$ near $n$ that depends
on the trajectory. To compare trajectories we shall differentiate
families with a common terminal projection.

\subsection{The fast variation on the band}
For a solution $(X,V)$ of the linearized auxiliary equation, decompose the slow
variation as $V=V_b+V_o$, where $V_b=I_B V$ is supported on the band
$[n-B,n+B]$ and $V_o=V-V_b$ is the off-band part. Throughout this section,
unmarked derivatives of $f$ and $g$ are evaluated at $(u,\bar v)$. Writing
$K=K_\theta(\xi,\ell)$ from \eqref{eq:transfer} with $\theta=\ep n$,
we subtract the leading fast response on the band and set
\begin{equation}\label{eq:shear}
 Z=X-\chi_b K V_b,\qquad
 G=g_u X+g_v\D\scrC(v)V=g_u Z+\mathcal D V,
\end{equation}
so that $V_t=\Delta V+G$ and $\mathcal D=g_u\chi_b K I_B+g_v\D\scrC(v)$. Set
$M=\avg{M_\theta(\xi,\ell)}$.

We state the approximation bounds for any prescribed small $\delta>0$. The
constants multiplying the off-band terms may depend on $\delta$, and will be
fixed \emph{before} choosing the band half-width $B$.

\begin{lem}\label{lem:band}
There are choices of small $\eta,\delta_0$ and large $\Lambda,L_0$
as in Section~\ref{sec:prepare}, independent of $B$, with the
following property. For each fixed $B$, along a progression from
Lemma~\ref{lem:arith}(1) with sufficiently large separation $b_{\rm sep}$ and for
all sufficiently large $n$ in it, we have
\begin{align}
 \nm{g_u Z}&\le C|Z|_*,\qquad \nm{\mathcal D V}\le\CS\nm V,\qquad
 \nm{I_B(\mathcal D-\chi_b M)V_b}\le\delta\nm{V_b},\label{eq:G}\\
 \ep Z_t&=\ep d\Delta Z+\ep A Z+f_u Z+\mathcal R,\qquad
 |\mathcal R|_*\le\delta\nm{V_b}+\CS\nm{V_o}+\ep\CS |Z|_* .
 \label{eq:R}
\end{align}
Here the first constant $C$ is independent of $\delta$ as well.
\end{lem}
\begin{proof}
The bound on $g_u Z$ follows from \eqref{eq:weightedprod} upon taking $\Lambda$
sufficiently large after $S$ and $Y$ are fixed (note that $\noo{g_u}\infty\le C$
by \eqref{eq:preparebounds}). The full bound on $\mathcal D V$ follows from
the $H^4$ algebra estimate and \eqref{eq:cutder}.

For any field $W$ supported at energies at least $n-B$ and any matrix
multiplier $D_0\in H^4$, we have the high-frequency product estimate
\begin{equation}\label{eq:highproduct}
 |D_0 W|_{4,\Lambda}\le
 C\big(\noo{D_0}\infty+\nm{D_0}/\sqrt n\big)\nm W,
 \qquad n\ge2(B+\Lambda),
\end{equation}
because the weighted commutators from \eqref{eq:comm} involve only
$|W|_{3,\Lambda}\le C\nm W/\sqrt n$. On the band, we replace $\D\scrC(v)V_b$
by $\chi_b V_b$ and replace the evaluation point $(u,\bar v)$ of the reaction
derivatives by $(h(\ell),\ell)$. Combining \eqref{eq:cutband},
\eqref{eq:preparebounds}, and \eqref{eq:highproduct} yields
\[
 \nm{\mathcal D V_b-\chi_b M_\theta(\xi,\ell)V_b}
 \le \big(C(\eta+\delta_0)+\CS/\sqrt n\big)\nm{V_b}.
\]
Because $\nm{M_\theta(\xi,\ell)}\le C$, applying the spatial-averaging bound
\eqref{eq:sap} yields the third estimate in \eqref{eq:G} once $\eta,\delta_0$
are small, $b_{\rm sep}$ is large, and $n$ is large.

For the fast remainder $\mathcal R$, differentiating $Z=X-\chi_b K V_b$
directly and using $V_t=\Delta V+G$ gives
\begin{align*}
 \mathcal R={}&\chi_b\big(f_u K-(d-1)\theta K\big)V_b
                         +f_v\D\scrC(v)V\\
 &+\ep\chi_b\big((d-1)K(\Delta+n)V_b
               +d[\Delta,K]V_b+A K V_b-K I_B G\big)
               -\ep(\chi_b K)_t V_b .
\end{align*}
In the first line, replacing $\D\scrC(v)V_b$ by $\chi_b V_b$ and evaluating the
derivatives at $(h(\ell),\ell)$ produces an exact cancellation of the $V_b$
terms by the defining identity \eqref{eq:transfer}. By \eqref{eq:highproduct},
the error from this replacement is bounded by
$\big(C(\eta+\delta_0)+\CS/\sqrt n\big)\nm{V_b}$, just as for \eqref{eq:G},
while the off-band contribution satisfies $|f_v\D\scrC(v)V_o|_*\le\CS\nm{V_o}$.

In the second line, the bounds on $\noo K6$ and $\nm{K_t}$ depend only on the
fixed data and $L_0$. On the band $[n-B,n+B]$, we have
$\nm{(\Delta+n)V_b}\le B\nm{V_b}$ and $\nm{\nabla V_b}\le C\sqrt n\,\nm{V_b}$.
When differentiating the scalar band factor $\chi_b$ along a transition row,
the cumulative $H^4$ norm of the prefix of $\Delta v$ is at most
$(n+B)r_{j_b}$, so the derivative bound on $\chi$ yields
\[
 \ep|\dot\chi_b|\le C\eta\ep(n+B)+\ep\CS .
\]
Moreover, $|K V_b|_*\le C\nm{V_b}$ by \eqref{eq:highproduct}. The
commutator $[\Delta,K]V_b=(\Delta K)V_b+2\nabla K\cdot\nabla V_b$
has norm at most $\CS(1+\sqrt n)\nm{V_b}$ in $|\cdot|_*$. The term
involving $G$ is bounded by $\ep\CS(\nm V+|Z|_*)$. Since
$\ep n\le a_0$ and $\ep(B+\sqrt n+1)\to0$ for each fixed $B$, we
obtain \eqref{eq:R} in the stated order of choices.
\end{proof}

\subsection{Centering the decay rate}
Let $m_-\le m_+$ be the smallest and largest eigenvalues of $\chi_b\Sym M$.
Because $0\le\chi_b\le1$ and $\nm\ell\le R_3<R_+$, the hypothesis of
Theorem~\ref{thm:graphs} implies $m_+-m_-\le 3-\gamma$. We center the decay
rate at the midpoint of the facing spectral endpoints by defining
\begin{equation}\label{eq:lambda}
 \lambda(t)=n+\tfrac32-(m_-+m_+)/2,
\end{equation}
which satisfies $|\lambda(t)-n|\le C$. As illustrated schematically in
Figure~\ref{fig:center}, the Rayleigh ranges of $jI-\chi_b\Sym M$ for $j=n$
and $j=n+3$ have facing endpoints $n-m_-$ and $n+3-m_+$, whose midpoint is
$\lambda(t)$ and whose separation is $3-(m_+-m_-)\ge\gamma$. Each
range reduces to a point when $m_-=m_+$. Since $0<2\nu<\gamma$,
the two shifts $\lambda(t)\pm\nu$ lie at distance at least
$\gamma/2-\nu>0$ from both ranges.

We use three quadratic forms. The narrowest cone, defined by
$\V_\mu\le0$, controls the slopes. The other two forms, $\V_1$ and
$\V_2$, will compare forward and backward variations.

\begin{prop}\label{prop:cone}
There are choices as in Lemma~\ref{lem:band}, a weight $W\ge1$, and a constant
$c_*>0$ such that for $k=\mu,1,2$ the quadratic forms
\begin{equation}\label{eq:form}
 \V_k=\nm{QV}^2-k^2\nm{PV}^2+W\ep |Z|_*^2
\end{equation}
satisfy both inequalities
\begin{equation}\label{eq:cone}
 \tfrac12\dot\V_k+(\lambda(t)\pm\nu)\V_k
 \le -c_*\big(\nm V^2+W|Z|_*^2\big)
\end{equation}
along every trajectory in \eqref{eq:tube}, for all $n,\ep$ as in
Theorem~\ref{thm:graphs}.
\end{prop}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fa picture]
 \fill[draw=none,fill=faInk!7] (31,96) rectangle (119,110);
 \draw[fa rule] (0,96)--(150,96);
 \draw[fa guide] (75,96)--(75,110);
 \foreach \x/\v/\a/\f in {15/{PV_o}/{j<n-B}/faLow,
  53/{PV_b}/{n-B\le j\le n}/faLow,
  97/{QV_b}/{n+3\le j\le n+B}/faHigh,
  135/{QV_o}/{j>n+B}/faHigh}{
  \node[text=\f] at (\x,106) {$\v$};
  \node[fa label] at (\x,100) {$\a$};}
 \node[fa head] at (75,91) {Leading terms on the band at $(h(\ell),\ell)$};
 \node (b) at (8,75) {$V_b$};
 \node (d) at (45,82) {$\chi_b g_v V_b$};
 \node (f) at (45,69) {$\chi_b g_u K V_b$};
 \node (m) at (93,75) {$\chi_b M_\theta V_b$};
 \node (c) at (138,75) {$\chi_b M V_b$};
 \draw[fa map,draw=faLow] (b.east)--node[above=1.8mm,fa label] {direct} (d.west);
 \draw[fa map,draw=faHigh] (b.east)--node[below=1.8mm,fa label] {via $K$} (f.west);
 \draw[fa map,draw=faLow] (d.east)--(m.west);
 \draw[fa map,draw=faHigh] (f.east)--(m.west);
 \node at (67.5,75) {$+$};
 \draw[fa map,fa dash,draw=faMark] (m.east)--(c.west)
    node[midway,above=1mm,fa label] {$I_B$}
    node[midway,below=1mm,fa label] {\eqref{eq:sap}};
 \node at (75,61.8) {$\nm{I_B(\mathcal D-\chi_b M)V_b}\le\delta\nm{V_b}$};
 \draw[fa rule] (0,57)--(150,57) (75,44)--(75,57);
 \node[fa label] at (37,53) {Fast remainder $Z=X-\chi_b K V_b$};
 \node[fa label] at (37,46.6) {weight $W\ep$ in \eqref{eq:form},\quad $g_u Z$ in \eqref{eq:shear}};
 \node[fa label] at (113,53) {Off the band, shifted heat term};
 \node[fa label] at (113,46.6) {$\displaystyle\le-\mu^2(B-C)\nm{V_o}^2$};
 \draw[fa rule] (0,42) -- (150,42);
 \node[fa head] at (75,36) {Rayleigh ranges at time $t$ (schematic widths)};
 \draw[fa axis] (3,17) -- (147,17);
 \draw[fa guide] (46,18.8) -- (46,28) (104,18.8) -- (104,28);
 \draw[<->,draw=faMark,line width=.77pt] (46,25) -- (104,25)
   node[midway,above=1mm,text=faMark] {$3-(m_+-m_-)\ge\gamma$};
 \node[text=faLow] at (30,25) {$j=n$};
 \node[text=faHigh] at (120,25) {$j=n+3$};
 \draw[line width=2.5pt,line cap=butt,draw=faLow] (14,17)--(46,17);
 \draw[draw=faHigh,line width=.84pt,fill=white] (104,16.25) rectangle (136,17.75);
 \foreach \u/\v in {14/{n-m_+},46/{n-m_-},104/{n+3-m_+},136/{n+3-m_-}}{
   \draw (\u,15.4) -- (\u,18.6);
   \node at (\u,11.5) {$\v$};}
 \draw[draw=faMark,line width=.76pt] (62,15) -- (62,19) (88,15) -- (88,19);
 \draw[fa guide] (75,14.5) -- (75,23.5);
 \fill[fill=faMark,draw=none] (75,17) circle[radius=.81mm];
 \node[text=faMark] at (75,11.5) {$\lambda(t)$};
 \draw[fa thin,draw=faMark] (62,14) -- (62,7) (88,14) -- (88,7);
 \node[text=faMark] at (62,4) {$\lambda-\nu$};
 \node[text=faMark] at (88,4) {$\lambda+\nu$};
\end{tikzpicture}
\caption{Band decomposition in Lemma~\ref{lem:arith}(1), leading terms
of \eqref{eq:shear} on the branch and shifts in \eqref{eq:cone}
(schematic). The dashed arrow uses \eqref{eq:sap} after projection
onto the band as part of the estimate \eqref{eq:G}.}
\label{fig:center}
\end{figure}

\begin{proof}
Fix either sign and let $\gamma'=\gamma-2\nu>0$. We have
$n-m_-\le\lambda-\gamma/2$ and $n+3-m_+\ge\lambda+\gamma/2$.
The spatially constant matrix $\chi_b M$ commutes with $P$ and $Q$,
and its skew part contributes zero to the inner product. On the band
the contribution of slow diffusion, the shift $\lambda\pm\nu$ and
$\chi_b M$ to the left side of \eqref{eq:cone} is thus at most
\[
 -(\gamma'/2)\big(\nm{QV_b}^2+k^2\nm{PV_b}^2\big)
 \le -(\gamma'\mu^2/2)\nm{V_b}^2.
\]
Off the band, the diffusion term together with the shift $\lambda\pm\nu$ is
bounded above by $-\mu^2(B-C)\nm{V_o}^2$ (since $k\ge\mu$ and $|\lambda-n|\le C$).
The remaining slow terms involve $I_B(\mathcal D-\chi_b M)V_b$, $g_u Z$
or a factor $V_o$. By \eqref{eq:G} and $k^2\le4$ they are bounded above by
\[
 4\delta\nm{V_b}^2+C|Z|_*\nm V+\CS\nm{V_o}\nm V .
\]
For the fast term, set $c_0=(b_1-a_0)/2>0$. Since
$\ep(\lambda\pm\nu)\le a_0+C\ep$, \eqref{eq:energy} and
\eqref{eq:R} bound its contribution for sufficiently large $n$ by
\[
 -c_0 W |Z|_*^2+
 W |Z|_*\big(\delta\nm{V_b}+\CS\nm{V_o}\big).
\]

The independence of $C$ from $\delta$ in \eqref{eq:G} allows the
following order of choices.
\begin{enumerate}
\item First choose $W\ge1$ so large that Young's inequality gives
\[
 C|Z|_*\nm{V_b}\le(c_0 W/4)|Z|_*^2+(\gamma'\mu^2/8)\nm{V_b}^2.
\]
\item Next choose $\delta>0$ so small that
$4\delta+W\delta^2/c_0\le\gamma'\mu^2/8$, which absorbs the $\delta$-terms
via Young's inequality against $(c_0W/4)|Z|_*^2$.
\item Lemma~\ref{lem:band} then fixes the auxiliary constants
$\eta,\delta_0,\Lambda,L_0$ (and hence the constant $\CS$ multiplying the
off-band terms), independently of $B$.
\item Using Young's inequality to bound the terms containing $V_o$ by
\[
 (c_0W/4)|Z|_*^2+(\gamma'\mu^2/8)\nm{V_b}^2+\CS\nm{V_o}^2,
\]
we now choose the band half-width $B$ large enough that
$\mu^2(B-C)-\CS\ge\gamma'\mu^2/8$.
\item Finally we fix the separation $b_{\rm sep}$ and the progression
in Lemma~\ref{lem:band}, then increase $n_*$ as required.
\end{enumerate}
With both signs accounted for, we obtain \eqref{eq:cone} with a common
$c_*>0$ (namely $c_*=\min(\gamma'\mu^2/8,c_0/4)$).
\end{proof}

Because every variation estimate is computed along a fixed trajectory, the
same function $\lambda(t)$ applies to all linearized solutions along it. For
$s\le t$, define the integrated rates
\begin{equation}\label{eq:rates}
 L_\pm(s,t)=\int_s^t(\lambda(\tau)\pm\nu)\dd\tau .
\end{equation}
In Section~\ref{sec:graph}, the backward tangent estimate \eqref{eq:back}
uses the lower shift $L_-$, whereas the estimate \eqref{eq:pos} for variations
with zero terminal projection uses the upper shift $L_+$. Over a common
interval $[s,t]$, their exponentials multiply to
\[
 e^{L_-(s,t)} e^{-L_+(s,t)}=e^{-2\nu(t-s)},
\]
giving the relative exponent in \eqref{eq:normal}. The absolute
decay estimate also uses $\lambda(t)=n+O(1)$.

\section{An invariant graph and its derivative}\label{sec:graph}
For the auxiliary system \eqref{eq:prep} we propagate a graph for
arbitrarily long times $T$ and parametrize each image by the low modes
at time $T$. We begin with the two estimates from \eqref{eq:cone} that
give convergence.

\subsection{Tangent and terminal conditions}
By \eqref{eq:cone}, the closed cones $\{\V_k\le0\}$ ($k=\mu,1,2$) are forward
invariant. If a linearized solution satisfies $\V_\mu(0)\le0$, then on any
interval $0\le s\le t$ we have
\begin{equation}\label{eq:back}
 \nm{QV(s)}\le\mu\nm{PV(s)},\qquad
 \nm{V(s)}\le C e^{L_-(s,t)}\nm{PV(t)}.
\end{equation}
In fact $\V_\mu\le0$ gives
$\nm{QV}^2+W\ep |Z|_*^2\le\mu^2\nm{PV}^2$. Hence
$(1-\mu^2)\nm{PV}^2\le-\V_1\le\nm{PV}^2$.
Integrating \eqref{eq:cone} with the minus sign gives
$-\V_1(s)\le -e^{2L_-(s,t)}\V_1(t)$, proving \eqref{eq:back}
since $\mu\le1/2$.
For the unsheared fast variation $X$, applying \eqref{eq:energy} with forcing
$f_v\D\scrC(v)V/\ep$ yields
\begin{equation}\label{eq:conv}
 |X(t)|_*\le e^{-b_1(t-s)/\ep}|X(s)|_*
 +\frac{\CS}{\ep}\int_s^t e^{-b_1(t-r)/\ep}\nm{V(r)}\dd r .
\end{equation}
Since $\ep(n+C)<b<b_1$ by \eqref{eq:choices}, combining \eqref{eq:back} and
\eqref{eq:conv} preserves a bound of the form $\nm{X(t)}\le\CS\nm{PV(t)}$
whenever this bound holds at the initial time with a fixed constant.

For the complementary estimate, consider a variation with zero terminal
projection, $PV(T)=0$. Because a strictly negative value of $\V_2$ would
remain strictly negative forward in time, we must have $\V_2(s)\ge0$ for all
$s\in[0,T]$. Writing $y^2=\nm{QV}^2+W\ep|Z|_*^2$, this gives $y^2\ge4\nm{PV}^2$
and hence $\V_1=y^2-\nm{PV}^2\ge\tfrac34 y^2\ge\tfrac35(y^2+\nm{PV}^2)$.
Integrating \eqref{eq:cone} for $\V_1$ with the plus sign therefore yields
\begin{equation}\label{eq:pos}
 \tfrac35(\nm V^2+W\ep |Z|_*^2)
 \le \V_1,\qquad \V_1(t)\le e^{-2L_+(0,t)}\V_1(0)
 \qquad(0\le t\le T).
\end{equation}
In particular, suppose that at $t=0$ the variation decomposes as the sum of a
tangent vector to a graph satisfying $\nm{\D q}\le1/2$, $\nm{\D U}\le\CS$ and a
vertical displacement $e=(e_u,e_q)$ with $Pe_q=0$. Then
\[
 \V_1(0)\le C\nm e^2-\tfrac14\nm{PV(0)}^2,
\]
since Young's inequality gives
$\nm{QV(0)}^2\le\tfrac12\nm{PV(0)}^2+2\nm{e_q}^2$, and we also have
$W\ep|Z(0)|_*^2\le\ep\CS(\nm{PV(0)}^2+\nm e^2)$. Increasing
$n_*$ so that $\ep\CS\le1/4$, we obtain from \eqref{eq:pos} the
slow estimate below. It bounds $PV(0)$ as well, so substituting in
\eqref{eq:conv} gives the fast estimate, using $\ep(n+C)<b_1$. Thus
\begin{equation}\label{eq:terminal}
 \nm{V(t)}\le C e^{-L_+(0,t)}\nm e,\qquad
 \nm{X(t)}\le\CS e^{-L_+(0,t)}\nm e\qquad(0\le t\le T).
\end{equation}
Notice that the constant $C$ in the slow bound is independent of $\gamma$,
$\mu$, and $\nu$.

\subsection{Forward images and convergence}
Let $\Gamma^T$ denote the time-$T$ image under \eqref{eq:prep} of the initial
graph $\Gamma^0(p)=(h(\ell(p)),p)$, $p\in P H^4$. Since $\Gamma^0$ lies inside
the half tube $|u-h(\ell)|_*\le Y/2$, so does $\Gamma^T$ for every $T\ge0$.
On $\Gamma^0$ we have $QV=0$ and $|Z|_*\le\CS\nm{PV}$
for tangent variations. Thus $\V_\mu<0$ for nonzero increments and
sufficiently small $\ep$. By \eqref{eq:back} the map from $p$ to
$Pv(T)$ is a local diffeomorphism. By the slow integral formula it
is $e^{T\Delta}p$ plus a bounded function of $p$ for each fixed $T$.
It is proper since $e^{T\Delta}$ is invertible on $P H^4$. Its image
is open and closed. Compactness of the finite fibers and the local
inverses give a covering. The base is simply connected and the source
connected, so the map is a global diffeomorphism.

Consequently, each $\Gamma^T=(U^T,p+q^T)$ is a global graph over $P H^4$, and
uniformly in $T\ge0$ we have
\begin{equation}\label{eq:stage}
 \nm{U^T}\le\CS,\quad \nm{q^T}\le\CS/n,\quad
 \nm{\D q^T}\le\mu,\quad \nm{\D U^T}\le\CS .
\end{equation}
Here the bound on $\nm{U^T}$ follows from the tube \eqref{eq:tube}, the bound
on $\nm{q^T}$ from integrating the $Q$-equation against $e^{-(n+3)t}$, and the
derivative bounds from \eqref{eq:back}--\eqref{eq:conv}.

To prove that $\Gamma^T$ converges as $T\to\infty$, fix $S'>0$ and linearly
interpolate between $\Gamma^0$ and $\Gamma^{S'}$ by setting
$H_\tau=(1-\tau)\Gamma^0+\tau\Gamma^{S'}$ for $0\le\tau\le1$. We compare
$\Gamma^T(p)$ and $\Gamma^{T+S'}(p)$ at the same terminal base point $p$ by
adjusting the initial projection $p_\tau^{\rm in}$ along the homotopy
(Figure~\ref{fig:variations}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fa picture]
 \node at (75,65) {$x=\nm{PV},\qquad
      y=\big(\nm{QV}^2+W\ep |Z|_*^2\big)^{1/2},\qquad
      \mathcal V_k=y^2-k^2x^2$};
 \draw[fa rule] (0,59.5) -- (150,59.5);
 \begin{scope}[shift={(3,3)}]
  \fill[fill=faHigh!13,draw=none] (0,0) -- (25,50) -- (0,50) -- cycle;
  \fill[fill=faLow!11,draw=none] (0,0) -- (50,0) -- (50,25) -- cycle;
  \draw[fa axis] (0,0) -- (55,0) node[right] {$x$};
  \draw[fa axis] (0,0) -- (0,52.7) node[left=.78mm] {$y$};
  \draw[draw=faInk,fa dash] (0,0) -- (50,50);
  \draw[draw=faHigh,fa heavy] (0,0)--(25,50);
  \draw[draw=faLow,fa heavy] (0,0)--(50,25);
  \node[fill=white,rotate=45,fa label] at (35,35) {$\mathcal V_1=0$};
  \node[text=faHigh] at (10,44) {$y\ge2x$};
  \node[text=faLow] at (39,7) {$y\le\mu x$};
  \node[fa label] at (21,30) {$+$};
  \node[fa label] at (30,21) {$-$};
 \end{scope}
 \node[fa head,text=faHigh] at (107,53) {Terminal condition};
 \node at (82,45) {$y(s)\ge 2x(s)$};
 \node at (133,45) {$PV(T)=0$};
 \draw[fa map,draw=faHigh] (119,45) -- (97,45)
   node[midway,above=.35mm,fa label] {$0\le s\le T$};
 \node at (107,36.5) {$\mathcal V_1(t)\le e^{-2L_+(0,t)}\,\mathcal V_1(0)$};
 \draw[fa rule] (65,29.5) -- (149,29.5);
 \node[fa head,text=faLow] at (107,24) {Initial condition};
 \node at (82,16) {$\mathcal V_\mu(0)\le0$};
 \node at (133,16) {$y(t)\le\mu x(t)$};
 \draw[fa map,draw=faLow] (97,16) -- (118,16)
   node[midway,above=.35mm,fa label] {$0\le t\le T$};
 \node at (107,7) {$-\mathcal V_1(s)\le e^{2L_-(s,t)}\,(-\mathcal V_1(t))$};
 \draw[fa rule] (0,-3) -- (150,-3);
 \node[fa head] at (75,-8) {Vary the initial projection and fix $p$ at time $T$};
 \node[fa label] at (20,-15) {Initial data};
 \node[fa label] at (58,-15) {Flow for time $T$};
 \node[fa label] at (97,-15) {Final data};
 \node[fa label] at (135,-15) {Low modes};
 \node (a) at (20,-22) {$H_0(p_0^{\rm in})$};
 \node (b) at (20,-34) {$H_1(p_1^{\rm in})$};
 \node (A) at (97,-22) {$\Gamma^T(p)$};
 \node (B) at (97,-34) {$\Gamma^{T+S'}(p)$};
 \node[text=faHigh] (p) at (135,-28) {$p$};
 \draw[fa map,draw=faLow,shorten <=.6mm,shorten >=.6mm] (a.east) -- (A.west);
 \draw[fa map,draw=faLow,shorten <=.6mm,shorten >=.6mm] (b.east) -- (B.west);
 \draw[fa map,draw=faHigh,shorten <=.6mm,shorten >=.6mm] (A.east) -- node[above=1mm] {$\pi$} (p.north west);
 \draw[fa map,draw=faHigh,shorten <=.6mm,shorten >=.6mm] (B.east) -- node[below=1mm] {$\pi$} (p.south west);
 \node[fa label,text=faMark] at (58,-28) {under \eqref{eq:prep}};
\end{tikzpicture}
\caption{Initial and terminal conditions for distinct variations
in \eqref{eq:back}--\eqref{eq:pos}. The boundary slopes are literal
for $\mu=1/2$, and the signs are those of $\V_1$. Below, two forward
images have the same terminal projection $p$ (schematic).}
\label{fig:variations}
\end{figure}

Each $H_\tau$ lies in the half tube by convexity at fixed base point.
By \eqref{eq:stage} its nonzero tangent increments satisfy $\V_1<0$
for small $\ep$. Strict negativity persists by \eqref{eq:cone}, so the
terminal projection has injective derivative on $H_\tau$. The same
properness and covering argument now gives a global diffeomorphism.
Thus $p_\tau^{\rm in}$ is uniquely determined by the terminal condition
$Pv(T)=p$ and depends differentiably on $\tau$ by the implicit function
theorem. Differentiating in $\tau$ gives a variation with $PV(T)=0$
and initial value
\[
 \frac{\dd}{\dd\tau}H_\tau(p_\tau^{\rm in})
 =\D H_\tau(p_\tau^{\rm in})\frac{\dd p_\tau^{\rm in}}{\dd\tau}
   +(\Gamma^{S'}-\Gamma^0)(p_\tau^{\rm in}).
\]
Because $\pi H_\tau=\id$, the second term is purely vertical and supplies the
displacement $e$ in \eqref{eq:terminal} (with $\nm e\le\CS$ by
\eqref{eq:stage}). Integrating the resulting bound at time $T$ over
$\tau\in[0,1]$ yields
\[
 \sup_p\nm{\Gamma^{T+S'}(p)-\Gamma^T(p)}
               \le\CS e^{-(n-C)T}.
\]
Thus $\Gamma^T$ converges uniformly on $P H^4$ as $T\to\infty$ to a globally
Lipschitz graph $\Gamma$ lying in the half tube and passing through zero (as
$(0,0)$ is an equilibrium). Forward invariance of $\Gamma$ under
\eqref{eq:prep} follows by applying the semiflow for any fixed time and
passing to the limit by continuous dependence. At each fixed $n$ and $\ep$,
the projected vector field on $\Gamma$ is globally Lipschitz with bounded
nonlinear part, so the projected flow exists for all $t\in\RR$, and $\Gamma$
is mapped onto itself.

\subsection{Joint differentiability for fixed rank}
We now show that for each fixed $n$, the limit graph $\Gamma(p,\ep)$ is
jointly $C^1$ in $(p,\ep)$ on any compact subinterval of the allowed positive
values of $\ep$ (with one-sided derivatives at the endpoints). Throughout
this subsection, compactness bounds may depend on all fixed parameters except
time. We proceed in three steps.

\step{1}{Augmented cone for parameter variations}
By the implicit function theorem each finite-time graph $\Gamma^T$ is
jointly $C^1$ in $(p,\ep)$. The convergence $\Gamma^T\to\Gamma$ is
uniform on $P H^4$ times the compact interval
$[\ep_{\min},\ep_{\max}]$. To control the $\ep$-derivative we adjoin
a constant parameter variation
$\xi_0\in\RR$, which adds the inhomogeneous term $-\ep^{-2}f(u,\bar v)\xi_0$
to the fast variation equation. In the quadratic forms \eqref{eq:form}, we
replace $\nm{PV}^2$ by $\nm{PV}^2+D_1^2|\xi_0|^2$, leaving the shear
definition \eqref{eq:shear} unchanged (with $K$ evaluated at the fixed
parameter of the reference trajectory, so no $\ep$-derivative of $K$ enters
$Z_t$). On the tube, the new cross term in the energy estimate is bounded by
$C_{n,\ep_{\min}}|Z|_*|\xi_0|$, while the modified form contributes the
additional negative term $-(\lambda\pm\nu)k^2D_1^2|\xi_0|^2$. Choosing $D_1$
sufficiently large on $[\ep_{\min},\ep_{\max}]$ preserves both inequalities in
\eqref{eq:cone} with a nonpositive right-hand side. Since the initial graph
$\Gamma^0$ is independent of $\ep$, its extended tangents lie in the narrow
cone $\V_\mu\le0$, and the backward bound \eqref{eq:back} holds in the
enlarged low norm $(\nm{PV}^2+D_1^2|\xi_0|^2)^{1/2}$.

\step{2}{Compactness on past intervals}
Shift time so that the terminal point lies at $t=0$. Consider a sequence
$T_i\to\infty$, terminal data $(p_i,\ep_i)\to(p,\ep)$, and a fixed terminal
increment $(h_0,\xi_0)$ in the projected variables and parameter. For each
$s\le0$, the point along the $i$-th trajectory at time $s$ lies on
$\Gamma^{T_i+s}$ (for $T_i+s\ge0$). By the uniform convergence
$\Gamma^T\to\Gamma$, the uniform Lipschitz bounds \eqref{eq:stage}, and
continuous dependence in the backward projected equation, these trajectories
converge on every compact past interval to the complete graph trajectory
through $\Gamma(p,\ep)$ at parameter $\ep$.

By the extended backward bound from Step~1 and the narrow cone (which bounds
$\sqrt\ep|Z|_*$ by the enlarged low norm), the corresponding variational
solutions $(X_i,V_i)$ with terminal data $(PV_i(0),\xi_0)=(h_0,\xi_0)$ are
uniformly bounded on every compact past interval. Moreover, applying the
integrable heat smoothing estimate of Section~\ref{sec:prepare} starting one
time unit earlier yields a uniform $H^5$ bound on every compact past interval
(since the linear sources are bounded in $H^4$). The time derivatives are
uniformly bounded in $H^2$, providing equicontinuity by interpolation. By
compact Sobolev embedding and diagonal extraction, every subsequence has a
further subsequence converging in $C([-K,0],H^4)$ (for every $K>0$) to a
variational solution $(X,V)$ along the limiting history with terminal data
$(PV(0),\xi_0)=(h_0,\xi_0)$. For every $s\le0$, any such limit satisfies
\[
 \nm{X(s)}+\nm{V(s)}
 \le C_{n,\ep_{\min}}e^{L_-(s,0)}
                       (\nm{h_0}+|\xi_0|).
\]

\step{3}{Uniqueness and continuity of the terminal derivative}
Two subsequential limits differ by a homogeneous variation with
$PV(0)=0$ and zero parameter increment. For fixed $n$ and positive
$\ep$, $\nm V^2+W\ep|Z|_*^2$ is equivalent to the full squared norm
by \eqref{eq:shear}. Applying \eqref{eq:pos} on $[s,0]$ and the bound
in Step~2, we obtain for the difference at zero a squared norm bounded
by a constant times $e^{2L_-(s,0)-2L_+(s,0)}=e^{4\nu s}$ for fixed
$(h_0,\xi_0)$. Letting $s\to-\infty$ proves uniqueness at time zero.

Applying this argument to a basis gives convergence of the terminal
derivatives along every sequence $(p_i,\ep_i)\to(p,\ep)$,
$T_i\to\infty$, to a limit depending only on $(p,\ep)$. To see that
the limit is continuous, choose $T_i\ge i$ to approximate the pointwise
limit at $(p_i,\ep_i)$ within $1/i$ and use this same convergence.
Failure of uniform convergence on a compact set would now yield a
contradiction along a convergent subsequence of terminal points.
Integration along segments proves joint $C^1$ regularity of $\Gamma$,
with one-sided parameter derivatives at the positive endpoints of
$n^{-1}J$.

In particular, the $p$-tangents of $\Gamma$ inherit $\V_\mu\le0$ as well as
\eqref{eq:back} and \eqref{eq:stage} everywhere. The complete flow on $\Gamma$
is differentiable in time and low coordinates. By smoothing from
the past, every graph point lies in $H^6$ for fixed parameters.
The vector field there equals $\D\Gamma$ applied to the projected
vector field.

\section{Uniform estimates on the graph}\label{sec:uniform}
The auxiliary constants $S$ and $\Lambda$ can be large when the width
approaches three or $\mu$ is small. To remove them from the physical
estimates we must control a product whose two factors can each grow
like $e^{nt}$ backwards. Estimating both at top order could impose an
extra restriction on $\ep n$. We use the uniform $H^3$ bounds in
\eqref{eq:preparebounds} and split the modes at energy $\sigma_0 n$.

\subsection{Growth in the past}
Consider a complete trajectory on the auxiliary graph $\Gamma$ of
\eqref{eq:prep} together with a tangent variation satisfying $\nm{PV(0)}=1$.
By time translation, we may take any point on the trajectory as $t=0$. For
$r\ge0$, abbreviate
\[
 P_0=1+\nm{p(0)},\qquad
 E_r=e^{(n+C)r},\qquad H_r=e^{\sigma_0 n r},\qquad
 B(r)=1+\nm{u(-r)}+\nm{\bar v(-r)},
\]
where the fixed constant $C$ in $E_r$ is chosen large enough for
\eqref{eq:back}. We claim that
\begin{align}
 1+\nm{p(-r)}+\nm{v(-r)}&\le C P_0 E_r,&
 B(r)&\le\min(\CS,C P_0 E_r),\label{eq:growth}\\
 \nm{V(-r)}&\le C E_r,&
 \noo{V(-r)}3+\noo{X(-r)}3&\le C H_r+\frac{\CS}{\sqrt n}E_r .
 \label{eq:slowgrowth}
\end{align}

To prove \eqref{eq:growth}, note that backward variation of constants for the
projected equation gives $\nm{p(-r)}\le e^{nr}(\nm{p(0)}+\CS/n)$, with
$\CS/n\le1$ for large $n$. By \eqref{eq:stage} and \eqref{eq:cutval}, this
bounds $\nm{v(-r)}$ and $\nm{\bar v(-r)}$ by $CP_0E_r$ (while $\nm{\bar v}\le\CS$
globally). For $u$, we differentiate its equation with $|\alpha|=4$.
The principal reaction term is $f_u\partial^\alpha u/\ep$.
By \eqref{eq:tame} and \eqref{eq:preparebounds} the rest of the
reaction has $L^2$ norm at most $C(1+\nm{\bar v})/\ep$, while the
commutator with $A$ is bounded. The proof of \eqref{eq:energy} applies
at order zero with metric $H(\xi,\ell)$, since then there are no commutators
with $f_u$. We integrate from
$-\infty$ to $-r$ using $\ep(n+C)<b<b_1$. The initial term vanishes
by the global bound $\nm u\le\CS$. This proves \eqref{eq:growth}.

The first estimate in \eqref{eq:slowgrowth} follows from \eqref{eq:back}.
For the part of $V(-r)$ above energy $\sigma_0 n$ this $H^4$ bound gives
an $H^3$ bound $CE_r/\sqrt n$. For the other modes we integrate the
slow variation equation backwards. Since $\nm{G(-r)}\le\CS E_r$ by
\eqref{eq:stage} and \eqref{eq:G}, their $H^3$ norm is bounded by
\[
 C H_r+\CS\int_0^r e^{\sigma_0 n(r-s)} E_s\dd s
 \le C H_r+(\CS/n) E_r .
\]
At order three, the shift $\Lambda$ in \eqref{eq:energy} is fixed
independently of $\eta$ (Section~\ref{sec:prepare}), and by \eqref{eq:cutder}
the forcing for $X$ has $H^3$ norm at most $C\noo V3/\ep$. Using the
provisional global bound $\nm{X(-r)}\le\CS E_r$ to eliminate the boundary term
at $-\infty$ and integrating \eqref{eq:energy} yields \eqref{eq:slowgrowth}.

Combining \eqref{eq:growth} and \eqref{eq:slowgrowth}, we obtain
the product bound needed for the top-order commutators,
\begin{equation}\label{eq:product}
 B(r)\big(\noo{V(-r)}3+\noo{X(-r)}3\big)
       \le C P_0 E_r H_r .
\end{equation}
Indeed, we apply $B(r)\le CP_0E_r$ to the $H_r$ term and $B(r)\le\CS$ to the
$\CS E_r/\sqrt n$ term, then increase $n_*$ so that $\CS^2/\sqrt n\le1$.
Moreover, because $(1+\sigma_0)a_0<b<b_1$ by \eqref{eq:choices}, we have for
all sufficiently large $n$
\begin{equation}\label{eq:integrate}
 \int_0^\infty e^{-b_1r/\ep} E_r H_r \dd r\le C\ep .
\end{equation}

We now differentiate the fast variation equation four times in space. After
retaining $f_u\partial^\alpha X/\ep$ along with the principal diffusion and $A$
terms, the commutator bound \eqref{eq:comm}, the $H^4$ bound
$\nm{f_u}+\nm{f_v}\le CB(r)$ from \eqref{eq:tame}, and
\eqref{eq:cutder} at both $i=3$ and $i=4$ bound the $L^2$ norm of
the source at time $-r$ by
\[
 \frac C\ep\left(\nm V+B(r)(\noo X3+\noo V3)\right).
\]
Applying the order-zero energy estimate with metric $H(\xi,\ell)$, integrating
from $-\infty$ to $0$ using \eqref{eq:product}--\eqref{eq:integrate} (and the
provisional bound $\nm{X(-r)}\le\CS E_r$ at $-\infty$), we obtain
\begin{equation}\label{eq:uniformslope}
 \nm{\D U(p)}\le C(1+\nm p)\qquad (p\in P H^4).
\end{equation}

\subsection{Two derivatives below the graph norm}
To obtain \eqref{eq:defect}, set $w=u-h(\bar v)$ along the complete auxiliary
graph. Then $w$ solves
\begin{equation}\label{eq:w}
 w_t=d\Delta w+\ep^{-1} f(u,\bar v)+J,\qquad
 J=d\Delta h(\bar v)+A u-h_v(\bar v)\bar v_t .
\end{equation}
Since $\bar v_t=\E(v)+\D\scrC(v)g(u,\bar v)$, combining \eqref{eq:cutder},
\eqref{eq:Ecut}, \eqref{eq:tame}, and \eqref{eq:growth} gives
\[
 \noo{\bar v_t(-r)}2+\noo{J(-r)}2\le\min(\CS,C P_0 E_r).
\]
Expressing $f(u,\bar v)$ as the integral average of $f_u$ from $h(\bar v)$ to
$u$ multiplied by $w$, we note that this multiplier satisfies the hypotheses of
\eqref{eq:energy} at order $i=2$ with a fixed shift (by
\eqref{eq:preparebounds}). Integrating from $-\infty$ with metric $H(\xi,\ell)$
yields
\begin{equation}\label{eq:wval}
 \noo{w(-r)}2\le\ep\min(\CS,C P_0 E_r).
\end{equation}

For a tangent variation $(X,V)$ with $\nm{PV(0)}=1$, write $\bar V=\D\scrC(v)V$
and denote the variation by $\delta$. Then $\delta w=X-h_v(\bar v)\bar V$
satisfies
\[
 (\delta w)_t=d\Delta\delta w+\ep^{-1}f_u\,\delta w+
 \ep^{-1}(f_u h_v(\bar v)+f_v)\bar V+\delta J .
\]
Because the matrix $f_u h_v(\bar v)+f_v$ vanishes identically on the critical
branch $u=h(\bar v)$, its $H^2$ norm is bounded by $C\noo w2$. By
\eqref{eq:wval} and the bounds on $V$ in \eqref{eq:slowgrowth} (pairing the
$H_r$ term with $CP_0E_r$ and the $\CS E_r/\sqrt n$ term with $\CS$), the
third term on the right-hand side has $H^2$ norm at most $CP_0E_rH_r$ at time
$-r$. To estimate $\delta J$, we differentiate $\bar v_t$ and $J$.
By \eqref{eq:cutder}, \eqref{eq:Ecut}, \eqref{eq:comm} and the
$H^2$ algebra estimate, at time $-r$ we have
\begin{align*}
 \noo{\delta\bar v_t}2
 &\le C(\nm V+\noo X3),\\
 \nm{h_v(\bar v)\bar V}
 &\le C\big(\nm V+B(r)\noo V3\big),\\
 \noo{h_{vv}(\bar v)[\bar V,\bar v_t]}2
 &\le \min(\CS,C P_0 E_r)\noo V3 .
\end{align*}
In the last line we pair the two bounds in the minimum with the
respective terms of \eqref{eq:slowgrowth} as for the reaction.
Using \eqref{eq:product} in the other terms and adding the bound for
$AX$ gives $\noo{\delta J}2\le CP_0E_rH_r$. Integrating
\eqref{eq:energy} at order two with \eqref{eq:integrate}, we obtain
\begin{equation}\label{eq:wder}
 \noo{\delta w(0)}2\le C\ep P_0 .
\end{equation}

\subsection{Restriction to the original equation}
Increase $n_*$ so that $\CS/n<(R_2-R_1)/2$ in \eqref{eq:stage}. Then, for
every $p$ with $\nm p\le R_1$, the slow graph value $v=p+q(p)$ lies strictly
inside $B_{R_2}$, where $\bar v=v$ and $\D\scrC(v)=I$.
The auxiliary and original equations \eqref{eq:prep} and \eqref{eq:pde}
therefore agree, including their linearizations, on an open neighborhood
of each such graph point. Thus $\Gamma|_{P B_R}$ is locally invariant
for \eqref{eq:pde}, and \eqref{eq:ode} gives its exact reduced flow.
Equations \eqref{eq:stage} and \eqref{eq:uniformslope} yield
\eqref{eq:slopes}, with $\nm{\D U}\le C$ on $P B_{R_1}$.
Moreover, \eqref{eq:wval} and \eqref{eq:wder} give \eqref{eq:defect}
on $P B_{R_1}$. Interpolation with
the uniform $H^4$ bounds implies that $\noo{U-h(p+q)}3\le C\sqrt\ep$ and
$\noo{\D(U-h(p+q))}{H^4\to H^3}\le C\sqrt\ep$. Since
$\noo{Qv}2\le(1+n)^{-1}\nm v$, we have $|q|_{1,2}\le C/n$ on $P B_{R_1}$, and
likewise $|v-Pv|_{1,2}\le C/n$ on $B_{R_1}$. The chain rule in $H^2$ therefore
establishes \eqref{eq:weakgraph}.

It remains to verify the backward uniqueness assertion of
Theorem~\ref{thm:graphs}(1). Suppose two solutions of \eqref{eq:pde} in the
chart coincide at some positive time. On a short preceding interval, their
difference $z$ satisfies $z_t=-D_2 z+b'$ in $H^4$ at positive times, where
$D_2=-\op{diag}(d\Delta,\Delta)$ is self-adjoint and nonnegative, and
$\nm{b'}\le C_\ep\nm z$ by local smoothness of the reactions. Whenever
$z\ne0$, let $\chi=(D_2 z,z)/\nm z^2$ denote the Rayleigh quotient in $H^4$
(unrelated to the cutoff function of Section~\ref{sec:prepare}). Using
$\frac12\frac{\dd}{\dd t}\nm z^2=-(D_2 z,z)+(z,b')$ and symmetry of $D_2$, we
compute
\[
 \dot\chi=\frac{-2\nm{(D_2-\chi)z}^2+2((D_2-\chi)z,b')}{\nm z^2}
       \le C_{\ep}^2,\qquad
 (\log\nm z)'\ge-\chi-C_{\ep},
\]
where the first inequality completes the square via
$2((D_2-\chi)z,b')\le 2\nm{(D_2-\chi)z}^2+\tfrac12\nm{b'}^2$.
If $z(t_0)\ne0$ at a positive time before coincidence, let $t_1>t_0$
be its first subsequent zero. On $[t_0,t_1)$ the upper bound on
$\dot\chi$ keeps $\chi$ bounded above. Integration of the logarithmic
inequality then bounds $\nm z$ away from zero, a contradiction.
Thus the two solutions agree on the preceding short interval,
including its left endpoint by continuity. Apply this argument to a
solution meeting $\Gamma$ and the backward graph orbit through the
meeting point. By continuation they agree throughout the preceding
connected interval in the chart. This completes the proof of
Theorem~\ref{thm:graphs}(1).

\section{A uniform formula in the graph norm}\label{sec:response}
The weak estimate \eqref{eq:defect} suppresses the contribution of the
highest retained waves. To approximate the graph in $H^4$ as in
\eqref{eq:formula}--\eqref{eq:stronggraph}, we evaluate the leading
response $K_{\ep|k|^2}$ at every retained energy. Its spatial dependence
also accounts for mixing of Fourier modes.

\subsection{A multiplier depending on the slow field}
Given any smooth matrix family $D_\rho(\xi,z)$ defined for $0\le\rho\le a_0$ on
the branch range and any retained field $l$ (supported on $|k|^2\le n$), we
define
\begin{equation}\label{eq:symbol}
 \mathcal D_z l
   =\sum_{|k|^2\le n}D_{\ep |k|^2}(\xi,z(\xi))
                                \widehat l(k)e^{ik\cdot\xi}
   =D_0(\xi,z)l+\int_0^{a_0}\partial_\rho D_\rho(\xi,z)
                  P_{\ep |k|^2\ge\rho}l\dd\rho .
\end{equation}
Here $P_{\ep|k|^2\ge\rho}$ projects onto the waves of $l$ satisfying
$\ep|k|^2\ge\rho$. The identity follows by integrating the derivative
of the symbol for each Fourier coefficient. Since the projections are
contractions in every Sobolev norm, the bounds are uniform in $n$.
For $\noo z3\le C$, \eqref{eq:comm} and \eqref{eq:tame} give
\begin{equation}\label{eq:symbolbound}
 \nm{\mathcal D_z l}\le C\nm l+C(1+\nm z)\noo l3,\qquad
 \noo{\mathcal D_z l}3\le C\noo l3 .
\end{equation}
Moreover, differentiating \eqref{eq:symbol} with respect to $z$ simply
differentiates the matrix coefficients.

Let $\mathcal T_z$ denote the operator \eqref{eq:symbol} with symbol
$T_\rho=K_\rho-h_v$, and extend \eqref{eq:psioriginal} to the entire base
$P H^4$ by setting
\begin{equation}\label{eq:psi}
 \Psi(p)=h(z)+\mathcal T_z z,\qquad z=\scrC(p).
\end{equation}
Because the cutoff $\scrC$ only rescales Fourier blocks, $z$ remains supported
on $|k|^2\le n$, and on the physical ball $P B_{R_1}$ we have $z=p$. From
$F h_v+f_v=0$ (differentiating $f(h(v),v)=0$) and the definition
\eqref{eq:transfer}, we obtain the algebraic identities
\begin{equation}\label{eq:T}
 T_\rho=-(d-1)\rho\big((d-1)\rho I-F\big)^{-1}h_v,\qquad
 F T_\rho=(d-1)\rho K_\rho .
\end{equation}
In fact
$((d-1)\rho I-F)(K_\rho-h_v)=f_v-(d-1)\rho h_v+Fh_v=-(d-1)\rho h_v$,
and $((d-1)\rho I-F)K_\rho=-Fh_v$. Thus $\mathcal T_z l$ has the
representation \eqref{eq:symbol} with symbol $T_\rho/\rho$, extended
smoothly at zero, acting on $\ep(-\Delta)l$. On $P B_{R_1}$ the $H^4$
algebra bound controls $\Psi-h$ and its first two Fr\'echet derivatives
by $C|d-1|\ep n$.

In the remainder of this section, we prove that
\begin{equation}\label{eq:fullgraph}
 |U-\Psi|_{1,4}\le C\mu\qquad\text{on }P B_{R_1}.
\end{equation}
We can require $\eta\le\mu^2$ in Lemma~\ref{lem:band} and increase
$n_*$ so that every error $\CS/\sqrt n$ below is at most $\mu$.
Once proved, \eqref{eq:fullgraph} together with $\nm{\D q}\le\mu$,
$q(0)=0$ and \eqref{eq:T} gives \eqref{eq:formula} and \eqref{eq:stronggraph}.

\subsection{The residual along the exact graph}
We work globally on the auxiliary graph $\Gamma$ of \eqref{eq:prep}. Let
$l=PV$ denote a tangent increment, let $\delta$ denote the directional
variation along $(X,V)$, and set $B_p=\min(1+\nm p,1+R_3+S)$. Define the fast
residual of $\Psi$ along the auxiliary graph by
\begin{equation}\label{eq:residual}
 \mathcal J=\ep(d\Delta\Psi+A\Psi-\Psi_t)+f(\Psi,\bar v),
\end{equation}
where $\Psi_t=\D\Psi(p)p_t$ is computed using the projected velocity of
\eqref{eq:prep}. We claim that
\begin{equation}\label{eq:Jbounds}
 \nm{\mathcal J}\le C\mu B_p,\qquad
 \nm{\delta\mathcal J}\le C\mu\big(\nm l+B_p\noo l3\big).
\end{equation}
Note that only the first derivative of $\Gamma$ enters because $\Psi$ depends
directly on $p$.

\head{Velocity of the clipped input}
Writing
\[
 z_t=\Delta z+R_z,\qquad
 R_z=\D\scrC(p)\Delta p-\Delta\scrC(p)
                          +\D\scrC(p)P g(u,\bar v),
\]
we verify the commutator bounds
\begin{align}
 \nm{R_z}&\le\CS+C\eta n B_p,&
 \nm{\delta R_z}&\le(\CS+C\sqrt\eta\, n)\nm l,\label{eq:commcut}\\
 \noo{R_z}3&\le\CS\sqrt n,&
 \noo{\delta R_z}3&\le\CS\sqrt n\,\nm l .\label{eq:commcutlow}
\end{align}
By \eqref{eq:stage} and Lemma~\ref{lem:cut},
$\D\scrC(p)Pg(u,\bar v)$ and its variation for $\nm l=1$ have $H^4$
norm at most $\CS$. The $j$-th block of the commutator is
$(\D\chi_j(p)[\Delta p])p_j$. The first list contributes at most
$\CS$ to both the value and this variation. On transition blocks of
the second list, the proof of Lemma~\ref{lem:cut} gives
$|\D\chi_j(p)[\Delta p]|\le C\eta\omega_j$ and
$|\delta(\D\chi_j(p)[\Delta p])|\le C\eta\omega_j\nm l/r_j$, where
$\omega_j\le Cn$ on blocks meeting the retained space. The active
blocks $p_j$ have combined norm at most $B_p$, and
$\sum \nm{p_j}^2/r_j^2\le1+2/\eta$ on the transition. Summing squares,
the differentiated coefficient times $p_j$ therefore costs at most
$C\eta n\sqrt{1+2/\eta}\nm l\le C\sqrt\eta\, n\nm l$. Varying $p_j$
itself costs at most $C\eta n\nm l$. This gives \eqref{eq:commcut}.
For \eqref{eq:commcutlow} the $H^3$ output supplies an additional
factor $C\omega_j^{-1/2}$.

\head{Cancellation at all retained frequencies}
In the estimates that follow, any stated bound for a function of $p$ includes
its first variation at $\nm l=1$ unless noted otherwise. Combining
\eqref{eq:cutder}, \eqref{eq:commcut}--\eqref{eq:commcutlow}, and the fact
that $z$ has energies at most $n$, we obtain the following bounds.
\[
{\renewcommand{\arraystretch}{1.15}
\begin{array}{c|ccccc}
 &z&\nabla z&\Delta z&z_t&\ep(-\Delta)z\\ \hline
 H^4 &\CS&\CS\sqrt n&\CS n&\CS n&\CS\\
 H^3 &C&\CS&\CS\sqrt n&\CS\sqrt n&\CS/\sqrt n .
\end{array}}
\]
In particular, $\mathcal T_z z$ is bounded by $\CS$ in $H^4$ and by
$\CS/\sqrt n$ in $H^3$. The latter bound keeps all arguments of $f$ evaluated
at $\Psi$ inside the smooth pointwise domain for large $n$. Applying the tame
product estimate
\begin{equation}\label{eq:tameprod}
 \nm{D_1D_2}\le C\big(\nm{D_1}\noo{D_2}3+
                               \noo{D_1}3\nm{D_2}\big)
\end{equation}
(a consequence of \eqref{eq:comm}) to the Taylor expansion of $f(\Psi,z)$
around $(h(z),z)$ yields
\[
 f(\Psi,z)=F(\xi,z)\mathcal T_z z+O_*(n^{-1/2})
 \quad\text{in }H^4,
\]
because the remainder is quadratic in $\mathcal T_z z$ multiplied by a smooth
coefficient bounded in $H^4$ together with its derivative.

In $d\Delta\Psi-\Psi_t$, the terms in which $\Delta$ acts solely on the input
$z$ equal $(d-1)(h_v\Delta z+\mathcal T_z\Delta z)$ (with $h_v$ evaluated at
$z$). After multiplication by $\ep$, these terms cancel $F(\xi,z)\mathcal T_z z$
identically by the second identity in \eqref{eq:T}. The terms containing $R_z$
as input equal $-(h_v R_z+\mathcal T_z R_z)$. We bound all remaining terms in
$d\Delta\Psi-\Psi_t$ (and their variations) by $\CS\sqrt n$ in $H^4$ as
follows. For $\Delta h(z)-h_v\Delta z$, the chain rule produces products of at
most two first derivatives of $z$ with smooth coefficients, which are bounded
by $\CS\sqrt n$ via \eqref{eq:tameprod}. For $\mathcal T_z z$, write it using
the symbol $T_\rho/\rho$ acting on $\ep(-\Delta)z$ in \eqref{eq:symbol}.
When one spatial derivative falls on each factor, each differentiated
factor is bounded by $\CS\sqrt n$ in $H^4$ and $\CS$ in $H^3$.
When $\Delta$ or $\partial_t$ falls on the coefficient, the differentiated
coefficient has bounds $\CS n$ and $\CS\sqrt n$, while the input has
bounds $\CS$ and $\CS/\sqrt n$, respectively. At fixed $\ep,n$ the
projections commute with space, time and field differentiation.
Thus \eqref{eq:tameprod} gives the bound $\CS\sqrt n$ in both cases,
also for one variation. Finally, $\ep\nm{A\Psi}\le\CS\ep$ with the
same bound for its first variation.

For the remaining input terms $-\ep(h_v R_z+\mathcal T_z R_z)$, estimate
\eqref{eq:symbolbound} gives the bound $C\ep\nm{R_z}+\CS\ep\noo{R_z}3$. For
the variation, the coefficient variations are bounded by $C\noo l3$
in $L^\infty$ and by $\CS\nm l$ in $H^4$. Hence the bound is
\[
 C\ep\big(\nm{\delta R_z}+\nm{R_z}\noo l3\big)
 +\CS\ep\big(\noo{\delta R_z}3+\noo{R_z}3\nm l\big).
\]
Applying \eqref{eq:commcut}--\eqref{eq:commcutlow} together with
$\sqrt\eta\le\mu$ bounds both expressions by the right-hand side of
\eqref{eq:Jbounds}.

Finally, to replace $f(\Psi,z)$ by $f(\Psi,\bar v)$, note that
$\nm{\bar v-z}\le\CS/n$ by \eqref{eq:stage} and \eqref{eq:cutder}. Its
variation decomposes as
\[
 \delta(\bar v-z)=\D\scrC(v)QV+\big(\D\scrC(v)-\D\scrC(p)\big)l.
\]
The second term has norm at most $(\CS/n)\nm l$ by \eqref{eq:cutder}.
By the block order the first has energies $\ge n-B$, with norm at
most $C\mu\nm l$ by \eqref{eq:cutder} and \eqref{eq:stage}.
This bound persists after multiplication by the integral average
of $f_v$ by \eqref{eq:highproduct}. Varying that average costs at
most $\CS\nm l$ in $H^4$, multiplied by $\nm{\bar v-z}\le\CS/n$.
Together these estimates prove \eqref{eq:Jbounds}.

\subsection{Recovery of the top derivatives}
Set $w_1=u-\Psi$ globally on the auxiliary graph. We first claim that
\begin{equation}\label{eq:w1low}
 \noo{w_1}3+\sup_{\nm l=1}\noo{\delta w_1}3\le\CS/\sqrt n .
\end{equation}
Indeed, for $u-h(\bar v)$, the value and first variation are bounded in $H^2$
by $\CS\ep$ on the entire auxiliary graph (for the variation, repeat the proof
of \eqref{eq:wder} using the global bounds $\CS$ and $\CS E_r$
on the reaction arguments and their variations). Interpolating
with the $H^4$ bounds from \eqref{eq:stage} and \eqref{eq:cutder} gives
an $H^3$ bound of $\CS\sqrt\ep\le\CS/\sqrt n$. Combining this with the $H^3$
bounds on $\bar v-z$ and $\mathcal T_z z$ (using the high-frequency support of
$\D\scrC(v)QV$ for $\delta(\bar v-z)$) establishes \eqref{eq:w1low}.

By \eqref{eq:prep} and \eqref{eq:residual}, the difference $w_1$ satisfies
\[
 \ep (w_1)_t=\ep(d\Delta+A) w_1+
              f(u,\bar v)-f(\Psi,\bar v)+\mathcal J .
\]
Write $f(u,\bar v)-f(\Psi,\bar v)$ as the integral average of $f_u$ along the
segment from $\Psi$ to $u$ (at fixed $\bar v$) multiplied by $w_1$. By
\eqref{eq:preparebounds} and \eqref{eq:w1low}, this multiplier is uniformly
close in $C^0$ to $F(\xi,\ell)$. Differentiating the equation four times in
space, the commutator terms from \eqref{eq:comm} are bounded in $L^2$ by
$\CS/\sqrt n$ via \eqref{eq:w1low}. Applying the order-zero energy estimate
with metric $H(\xi,\ell)$ and integrating from $-\infty$ using
\eqref{eq:Jbounds} and $B_{p(-r)}\le CP_0E_r$ gives
\begin{equation}\label{eq:w1val}
 \nm{w_1(p)}\le \min\big(\CS,C\mu(1+\nm p)\big).
\end{equation}

In the variation of $f(u,\bar v)-f(\Psi,\bar v)$, we retain
$f_u(u,\bar v)\delta w_1$ as the principal term. The remaining terms
are differences of first derivatives of $f$ between $(u,\bar v)$ and
$(\Psi,\bar v)$, multiplying $\delta\Psi$ or $\bar V$. Their $H^4$
norm is bounded by
\begin{equation}\label{eq:w1products}
 C\nm{w_1}\noo l3+(\CS/\sqrt n)\nm l .
\end{equation}
To verify this, note that $\noo{\delta\Psi}3+\noo{\bar V}3\le C\noo l3$ by
\eqref{eq:symbol}, \eqref{eq:cutder}, and
$\noo{QV}3\le\mu\nm l/\sqrt{1+n}\le\mu\noo l3$, while the corresponding $H^4$
norm is bounded by $\CS\nm l$. Rewriting each derivative difference as the
integral of a second derivative of $f$ times $w_1$, the term in which all four
spatial derivatives fall on $w_1$ has $L^2$ norm at most $C\nm{w_1}\noo l3$,
and all remaining terms are bounded by $(\CS/\sqrt n)\nm l$ via
\eqref{eq:comm} and \eqref{eq:w1low}.

Finally, for a unit terminal increment $\nm l(0)=1$ as in
Section~\ref{sec:uniform}, combining \eqref{eq:Jbounds}, \eqref{eq:w1products},
and the commutator estimate for $\delta w_1$, we bound the source
after four spatial derivatives of the equation for $\ep(\delta w_1)_t$
at $-r$ by $C\mu P_0 E_r H_r$ in $L^2$. In detail, we pair
$C\mu(1+\nm{p(-r)})$ in \eqref{eq:w1val} and $C\mu B_{p(-r)}$ in
\eqref{eq:Jbounds} with the $H_r$ term of \eqref{eq:slowgrowth}.
For the term $\CS E_r/\sqrt n$ we use the global bounds by $\CS$
and $\CS^2/\sqrt n\le\mu$. Integration using \eqref{eq:integrate}
bounds the fourth derivatives of $\delta w_1$ at zero by $C\mu P_0$.
Together with \eqref{eq:w1low} and \eqref{eq:w1val}, this proves
\eqref{eq:fullgraph}.

\section{Normal attraction, tracking and convergence of flows}\label{sec:flow}
On $P B_{R_1}$ the graph now has the uniform bounds needed for
\eqref{eq:pde}. We use the two rates in \eqref{eq:rates} for normal
domination. For nonlinear tracking we also need a neighborhood of fixed
size, since the auxiliary tube can be very small in $H^4$. We then
compare the exact graph flow with \eqref{eq:red}.

\subsection{Tangent and quotient evolutions}
Along any graph trajectory remaining in the chart $P B_R$, estimates
\eqref{eq:back} and \eqref{eq:slopes} yield $\nm{T(t)^{-1}}\le C e^{L_-(0,t)}$.
To bound the quotient evolution $N(t)$ on a quotient vector at $t=0$, choose
its unique vertical representative $e=(e_u,e_q)$ with $Pe_q=0$. Since
subtracting the tangent vector with the same low projection has operator norm
bounded by $C$ (by \eqref{eq:slopes}), we have $\nm e$ bounded by $C$ times
the quotient norm. Now add to $e$ the unique initial tangent vector making
$PV(t)=0$, which exists because the projected tangent flow is invertible. By
\eqref{eq:terminal}, we obtain $\nm{V(s)}\le C e^{-L_+(0,s)}\nm e$ for all
$0\le s\le t$, while $\nm{X(0)}\le C\nm e$ by the uniform initial slope bound
\eqref{eq:slopes}.

On the physical graph the reaction arguments have $H^4$ norm bounded
by $C$, $v_t$ has $H^2$ norm bounded by $C$, and \eqref{eq:defect}
gives pointwise proximity to the critical branch. Thus we can use
\eqref{eq:energy} at order four with reference $v$ and a fixed shift.
In this norm \eqref{eq:conv} holds with $C$ in place of $\CS$.
Consequently $\nm{X(t)}\le C e^{-L_+(0,t)}\nm e$ and
$\nm{N(t)}\le C e^{-L_+(0,t)}$. Since $\lambda=n+O(1)$, combining
these bounds with the tangent estimate and \eqref{eq:rates} gives
both inequalities in Theorem~\ref{thm:graphs}(2).

\subsection{Tracking an orbit in an interior chart}
Fix $0<r<R$ and consider a solution $(u,v)$ of \eqref{eq:pde} with
$\nm{p(t)}\le r$ for $0\le t\le T_0$, where $p(t)=Pv(t)$. Set $w=u-U(p)$,
$z=Qv-q(p)$, $\delta g=g(u,v)-g(\Gamma(p))$, and $\delta f=f(u,v)-f(\Gamma(p))$.
By local invariance of $\Gamma$, as long as $E(t)=\nm{(w(t),z(t))}$ remains
sufficiently small, $(w,z)$ satisfies
\begin{align*}
 w_t&=d\Delta w+A w+\ep^{-1}\delta f-\D U(p)P\delta g,\\
 z_t&=\Delta z+Q\delta g-\D q(p)P\delta g .
\end{align*}
We verify that the required smallness of $E$ is independent of
$\gamma,\mu,\nu$. Writing $v_g=p+q(p)$, all points $(U(p)+sw,v_g+tz)$ with
$s,t\in[0,1]$ are uniformly bounded in $H^4$ by \eqref{eq:slopes} and
$\Gamma(0)=0$. By \eqref{eq:stage} we have $\nm{v_g}\le r+\CS/n<R_1$
for large $n$. For small $E$ we thus have $\nm{v_g+tz}<R_2$, and
\eqref{eq:defect} gives
\[
 \noo{U(p)+sw-h(v_g+tz)}{C^0}\le C(\ep+E).
\]
Hence all pointwise values stay in a fixed compact subset of the smooth domain,
$v_t$ is uniformly bounded in $H^2$, and the integral average of $f_u$ between
$U(p)$ and $u$ at fixed $v$ is close to $F(\xi,v)$ in $C^0$.
Set $W_0=|w|_{4,\Lambda_0,v}$ with a fixed shift $\Lambda_0$ and
$Z_0=\nm z$. In \eqref{eq:energy} we bound the change in $f$ due to
$z$ by $CZ_0$ before scaling by $\ep^{-1}$. Since $\nm{\delta g}\le CE$,
\eqref{eq:slopes} and $b<b_1$ give, for small $\ep$,
\begin{equation}\label{eq:vertical}
 W_0'\le-(b/\ep)W_0+(C/\ep)Z_0,\qquad
 Z_0'\le-(n-C) Z_0+C W_0 .
\end{equation}
For $\alpha=n-C_0$ with $C_0>C$, let $\widehat W$ and $\widehat Z$
denote the suprema of
$e^{\alpha t}W_0$ and $e^{\alpha t}Z_0$ up to any time while $E$ remains small.
Since $\ep\alpha<\ep n\le a_0<b$, integrating \eqref{eq:vertical} gives
\[
 \widehat W\le W_0(0)+\frac{C}{b-a_0}\widehat Z,\qquad
 \widehat Z\le Z_0(0)+\frac{C}{C_0-C}\widehat W .
\]
We fix $C_0$ large enough that the product of the two coefficients
on the right is at most $1/2$, independently of $\gamma,\mu,\nu,n,\ep$.
Then $\widehat W+\widehat Z\le CE(0)$. By continuity, for sufficiently
small $E(0)$ this gives $E(t)\le Ce^{-\alpha t}E(0)$ throughout
$[0,T_0]$.

We construct the orbit of Figure~\ref{fig:tracking} first for finite
$T_0$. A separate estimate on the first unit of time will allow us
to use the auxiliary tube for the rest of the interval.

\head{Matching the terminal projection when $1<T_0<\infty$}
At $t=1$, the vertical displacement $e=(w(1),z(1))$ satisfies
$\nm e\le Ce^{-\alpha}E(0)$. Because $\Gamma$ lies in the half tube of
Section~\ref{sec:prepare}, $\ell$ is unchanged by adding $e$, and
$\CS e^{-\alpha}$ can be made arbitrarily small by increasing $n_*$, the
interpolated graphs $\Gamma(p)+\tau e$ ($0\le\tau\le1$) all lie inside the
tube \eqref{eq:tube} for \emph{every} $p\in P H^4$. We propagate this family
forward under \eqref{eq:prep} from $t=1$ to $t=T_0$, imposing the common
terminal projection $p(T_0)$. As in Section~\ref{sec:graph}, the initial
tangents satisfy $\V_1<0$ for nonzero increments and the terminal projection
map is a global diffeomorphism. At $\tau=1$, we recover the given solution
$(u,v)$ (since $\bar v=v$ along it by our vertical bound). At $\tau=0$, we
obtain a graph trajectory $\Gamma(p_*(t))$. Integrating the first bound in
\eqref{eq:terminal} over $\tau\in[0,1]$ gives
\[
 \nm{p_*(t)-p(t)}\le C e^{-(n-C)(t-1)}\nm e
              \le C e^{-(n-C)t} E(0)\qquad(1\le t\le T_0),
\]
which keeps the graph trajectory in the physical chart for small $E(0)$.
We used only the slow bound in \eqref{eq:terminal} along the
interpolating paths.

\head{The initial interval for all finite $T_0$}
If $T_0\le1$, prescribe $p_*(T_0)=p(T_0)$. In both cases we continue
$p_*$ backwards from $s=\min(1,T_0)$ by \eqref{eq:ode}.
Because $p$ solves \eqref{eq:ode} with the additional forcing $P\delta g$
(bounded by $CE$), backward Gronwall's inequality gives, up to any possible
exit of $p_*$ from the chart,
\[
 \nm{p_*(t)-p(t)}\le
 e^{(n+C)(s-t)}\nm{p_*(s)-p(s)}
       +C\int_t^s e^{(n+C)(r'-t)} E(r')\dd r'
 \le C e^{-(n-C)t}E(0),
\]
using $e^{(n+C)r'}e^{-(n-C)r'}\le e^{2C}$ for $r'\le s\le1$. Decreasing $e_r$
in terms of $R-r$ prevents exit with a fixed interior margin. Combining this
projected bound with $E(t)\le Ce^{-\alpha t}E(0)$ and \eqref{eq:slopes} yields
\eqref{eq:tracking}.

\head{Infinite time}
We apply the finite-time construction to an increasing sequence of terminal
times $T_k\to\infty$ and extract a convergent subsequence of the initial
projections $p_{*,k}(0)$ inside the bounded finite-dimensional ball. The
uniform interior margin and continuous dependence of \eqref{eq:ode} produce a
tracking orbit $\Gamma(p_*(t))$ satisfying \eqref{eq:tracking} for all
$t\ge0$. This completes the proof of Theorem~\ref{thm:graphs}.

\subsection{The two semiflows on the same input ball}
We turn to Theorem~\ref{thm:limits}. The graph estimates
\eqref{eq:defect}--\eqref{eq:stronggraph} were proved in
Sections~\ref{sec:uniform} and~\ref{sec:response}. Let $v^0(t)=S_0(t)v_0$ and
$(u(t),v(t))=\Gamma S_{\ep,n}(t)Pv_0$. Local existence of \eqref{eq:red} on
$B_r$ within the closed $r'$-ball up to a common positive time follows from
the contraction argument of Section~\ref{sec:prepare}. Assume
$v^0(t)\in\overline{B_{r'}}$ on $[0,T_0]$. We work from time zero
up to possible exit of $p(t)=Pv(t)$ from $P B_R$. In this subsection
bounds on functions of $v_0$ include their first Fr\'echet derivatives
from $H^4$. Constants may depend on $r,r',T_0$.

The estimates use the hypothesis on $S_0$ only at the given input.
The derivatives are defined in the ambient input space by local
continuous dependence on each compact interval of existence. By
\eqref{eq:slopes}, the derivative of the projected reaction in
\eqref{eq:ode} is bounded by $C$, as is that of the reaction in
\eqref{eq:red}. Gronwall's inequality in the two heat integral equations
therefore gives uniform $H^4$ bounds for both solutions and their
derivatives.

Set $g_0(v)=g(h(v),v)$. By \eqref{eq:defect}, $g(u,v)-g_0(v)$ is $O(\ep)$ in
$H^2$ with its derivative. The difference $v(0)-v_0=q(Pv_0)-Qv_0$
has size $O(n^{-1})$ in the same norm by its high-frequency support
and \eqref{eq:slopes}. Smooth substitution and Gronwall's inequality
in the two slow integral equations yield
\begin{equation}\label{eq:flowH2}
 |v-v^0|_{1,2}+|u-h(v^0)|_{1,2}\le C\delta_n ,
\end{equation}
where for the Fr\'echet derivatives we decompose the reduced difference as
$\D g_0(v)(\D v-\D v^0)+(\D g_0(v)-\D g_0(v^0))\D v^0$. Interpolating
\eqref{eq:flowH2} with the uniform $H^4$ bounds establishes
\eqref{eq:flowweak}.

\head{Two derivatives in the slow equation}
To establish the $H^4$ projected estimate \eqref{eq:plow}, we gain one spatial
derivative by time integration and the second by a parabolic energy estimate.
Write $L^qH^i$ for the corresponding space-time norm over the current time
interval. In time-integrated estimates we fix a unit input increment
throughout and take the supremum only at the final pointwise bound. For any
solution of $y_t=\Delta y+J'$, we have
\begin{equation}\label{eq:heatenergy}
 \noo y{L^\infty H^i}+\noo y{L^2 H^{i+1}}
  \le C\big(\noo{y(0)}i+\noo{J'}{L^2 H^{i-1}}\big),
\end{equation}
obtained by taking the $H^i$ inner product with $y$ to get
$\tfrac12(\noo yi^2)'+\noo y{i+1}^2\le\noo yi^2+\noo{J'}{i-1}\noo y{i+1}$,
applying Young's inequality and Gronwall (first on finite Fourier truncations,
then in the limit).

Applying \eqref{eq:heatenergy} at order $i=4$ shows that $v$ and its variation
$V$ are bounded in $L^2H^5$. Consequently, in \eqref{eq:w} with $\bar v=v$,
both $J$ and its variation $\delta J$ are bounded in $L^2H^3$ (since $v_t$ and
$V_t$ lie in $L^2H^3$ by the equations, and differentiating $h(v)$ and $h_v(v)V$
once in space yields bounded $L^2H^4$ norms). Interpolating \eqref{eq:defect}
with the uniform $H^4$ bounds shows that $w(0)=u(0)-h(v(0))$ and its variation
have $H^3$ norm $O(\sqrt\ep)$. Applying \eqref{eq:energy} at order $i=3$ with
reference $v$ and a fixed shift (noting that the decaying kernel
$e^{-b_1t/\ep}$ has $L^2$ norm $O(\sqrt\ep)$ and $L^1$ norm $O(\ep)$), we find
\[
 \noo w{L^2 H^3}\le C\sqrt\ep\,\noo{w(0)}3+
                        C\ep\noo J{L^2 H^3}\le C\ep .
\]
In the equation for $\delta w$, the additional forcing
$\ep^{-1}(f_uh_v+f_v)V$ has $L^2H^3$ norm bounded by
$C\ep^{-1}\noo w{L^2H^3}\le C$, so the same estimate gives
$\noo{\delta w}{L^2H^3}\le C\ep$.

Applying \eqref{eq:heatenergy} at order $i=2$ together with \eqref{eq:flowH2}
now gives $\noo{v-v^0}{L^2H^3}\le C\delta_n$, and likewise for first
variations. Combining this with the $L^2H^3$ bounds on $w$ and $\delta w$
yields $\noo{g(u,v)-g_0(v^0)}{L^2H^3}\le C\delta_n$ (and similarly for
variations). Finally, applying \eqref{eq:heatenergy} at order $i=4$ to the
difference $v-v^0-e^{t\Delta}(v(0)-v_0)$ (which vanishes at $t=0$) proves
\begin{equation}\label{eq:slowfull}
 |v-v^0-e^{t\Delta}(v(0)-v_0)|_{1,4}\le C\delta_n .
\end{equation}
The initial difference and its derivative have range in $Q$. Thus
projection by $P$ in \eqref{eq:slowfull} gives \eqref{eq:plow}.
Since $\nm{p(t)}\le r'+C\delta_n<R$ for large $n$, exit is excluded
and the graph flow exists through $T_0$. This also justifies the
estimates on any subset in Theorem~\ref{thm:limits}. The free heat
term satisfies $|e^{t\Delta}(v(0)-v_0)|_{1,4}\le Ce^{-(n+1)t}$,
since all energies in $Q$ are at least $n+1$.

\head{Comparison with the explicit response}
Combining \eqref{eq:plow}, \eqref{eq:fullgraph}, \eqref{eq:slopes}, and the
uniform bounds on the first two derivatives of $\Psi$ on $PB_{R_1}$ yields,
for all $0\le t\le T_0$ (including $t=0$),
\begin{equation}\label{eq:correctflow}
 \big|\Gamma S_{\ep,n}(t)P-(\Psi(P S_0(t)),P S_0(t))\big|_{1,4}
 \le C\big(\mu+\delta_n\big) \qquad\text{on }B_r .
\end{equation}
On the matched ball $PB_r$, the initial data satisfy $Qv^0(0)=0$, so
integrating the $Q$-component of \eqref{eq:red} gives $|Qv^0|_{1,4}\le C/n$
with derivatives restricted to retained directions. Increasing $n_*$
so that $\delta_n\le\mu$ gives the corrected comparison in
Theorem~\ref{thm:limits} by \eqref{eq:correctflow}. The tail bound
on $PB_r$ and \eqref{eq:T} then yield \eqref{eq:flowmatched}.

Suppose $\mu\to0$ as $n\to\infty$ and let $(v_0,z)$ range over a
compact subset of $B_r\times H^4$. The heat integral equations give
joint continuity of $S_0(t)v_0$ and $\D S_0(t)(v_0)z$ in $t,v_0,z$,
including at $t=0$. Both sets of values are therefore compact in $H^4$
as $t$ ranges over $[0,T_0]$. The operators $Q$ and $\ep(-\Delta)P$ are uniformly
bounded on $H^4$ and tend to zero on every trigonometric polynomial, hence
they converge to zero uniformly on compact subsets of $H^4$. Rewriting
$\mathcal T_{Pv^0}Pv^0$ via \eqref{eq:symbol} with symbol $T_\rho/\rho$ acting
on $\ep(-\Delta)Pv^0$ and differentiating once, we see that $\Psi(Pv^0)$
converges to $h(v^0)$ in $H^4$ together with its directional derivative along
$z$, uniformly in $t$ and on compact subsets of $(v_0,z)$. Together with
\eqref{eq:correctflow}, this proves the compact-set assertion even when $\ep n$
approaches a positive limit.

\subsection{The fast error for positive times}
To complete the proof of \eqref{eq:layer}, we estimate the fast defect
$w=u-h(v)$ and its variation $\delta w$ on the fast time scale. For
$0<t\le T_0$, standard parabolic smoothing from the bounded $H^4$ initial data
gives
\[
 \noo{v(t)}5+\noo{V(t)}5\le C t^{-1/2},\qquad
 \noo{u(t)}5+\noo{X(t)}5\le C(t^{-1/2}+t^{1/2}/\ep),
\]
where $X$ is the fast variation for a unit input increment. Each spatial
derivative $\partial_i u$ solves an equation of the form \eqref{eq:fastlinear}
with $B_0=f_u$ and forcing
\[
 J_0=(\partial_i A)u+\ep^{-1}
                     (\partial_{\xi_i} f+f_v\partial_i v),
\]
where $\partial_{\xi_i}f$ is taken at fixed $(u,v)$. On $[t/2,t]$, we have
$\nm{J_0}\le Ct^{-1/2}/\ep$. Applying \eqref{eq:energy} at order four with
reference field $v$ and a fixed shift, and noting that
$(1+t/\ep)e^{-b_1t/(2\ep)}\le C$, we obtain $\noo{u(t)}5\le Ct^{-1/2}$.
The forcing for $\partial_i X$ is
\[
 (\partial_i A)X+\ep^{-1}\big((\partial_i f_u)X+
                  (\partial_i f_v)V+f_v\partial_i V\big),
\]
where the derivatives on $f_u,f_v$ are now total spatial derivatives.
The improved bound on $u$ gives the same source estimate, hence
$\noo{X(t)}5\le Ct^{-1/2}$.

Consequently, the slow reaction and its variation have $H^5$ norms bounded by $Ct^{-1/2}$
on $[t/2,t]$. Applying one more derivative of heat smoothing from $t/2$ yields
$\noo{v(t)}6+\noo{V(t)}6\le C/t$ for $0<t\le T_0$. The equations
give $H^4$ bounds $C/t$ for $v_t,V_t$ on $[t/2,t]$. Taking two
spatial derivatives of $h(v)$ and $h_v(v)V$, we obtain the same
bounds in $H^4$ by the product rule. Thus \eqref{eq:w} gives
$\nm{J(s)}+\nm{\delta J(s)}\le C/t$ for $t/2\le s\le t$.
For $t\ge\ep$, \eqref{eq:energy} at order four on $[t/2,t]$ yields
$\nm{w(t)}\le C(e^{-b_1t/(2\ep)}+\ep/t)$. Including the bound
$\nm{w(t)}\le C$ for $t\le\ep$ gives $\nm{w(t)}\le C\ep/(\ep+t)$. In the
equation for $\delta w$, the extra forcing has $H^4$ norm at most
$C\nm w/\ep\le C/t$ on $[t/2,t]$, so the same argument yields
$|u-h(v)|_{1,4}\le C\ep/(\ep+t)$. Combining this fast defect bound with
\eqref{eq:slowfull} (including its free heat term) establishes \eqref{eq:layer}.

\subsection{Choosing the rank}
Finally, suppose $\Omega(0)<3$ and fix an admissible interval $[0,\theta_1]$.
For $0<\mu_i\le1/2$ decreasing to zero and $i\ge2$, we use
the progression at stage $i$ of Theorem~\ref{thm:graphs}. For every
sufficiently small $\ep$ it contains an $n$ above the corresponding
threshold with $|n\sqrt\ep-1|\le1/i$. Indeed, for fixed $i$ the
allowed interval has length $2/(i\sqrt\ep)\to\infty$ and lower
endpoint tending to infinity. We also have $\ep n\in[0,\theta_1]$
for small $\ep$. Using successive parameter intervals as in the
proof of Theorem~\ref{thm:sharp}(2) gives $\mu\to0$, $n\to\infty$,
$\ep n\to0$ and uniform $H^4$ convergence on $PB_r$ by
\eqref{eq:flowmatched}. Similarly, any $0<\theta_0<a$ with
$\Omega(\theta_0)<3$ can be approached with $\mu\to0$ using shrinking
closed intervals inside the strict region. This completes the proof
of Theorem~\ref{thm:limits}.

\section{Sharp errors and a necessary condition for graph existence}\label{sec:sharpnorm}
Unequal diffusivities can change the leading response at high energies
even without a resonance across the cut. We first compare two graph
solutions for a time of order $1/n$ to separate the short wave from
the motion of a smooth background. A second test gives a necessary
condition even for graphs over the entire slow field. It also identifies
the least limiting derivative error at zero and at general slow fields.

\subsection{Loss of derivatives on a fixed ball}
Fix $0<r\le R$ and assume
\begin{equation}\label{eq:active}
 d\ne1,\qquad h_v(\xi,v_*(\xi))\not\equiv0
                           \quad\text{for some }v_*\in B_r .
\end{equation}
This condition holds for the nonlinear systems of Section~\ref{sec:shells}
whenever $d\ne1$. The lower bound below applies to every continuous locally
forward invariant graph, with no assumption on derivatives or attraction.
Here we assume that $n\in\mathcal S$ is a represented energy.

\begin{prop}\label{prop:loss}
Assume \eqref{eq:branch}, \eqref{eq:active}, and fix $\beta>0$ and
$0\le\sigma\le2$. There is a constant $c_\beta>0$ such that for all
sufficiently large $n\in\mathcal S$ and all $\ep>0$ with $\ep n\ge\beta$,
every continuous locally forward invariant graph of \eqref{eq:pde} on $P_n B_r$
satisfies
\begin{equation}\label{eq:loss}
 \sup_{p\in P_n B_r}\noo{\Gamma(p)-\Gamma_0(p)}{4-\sigma}
                       \ge c_\beta n^{-\sigma/2}.
\end{equation}
For $C^1$ graphs through zero, the same lower bound (up to a factor $1/r$)
holds for the supremum of the operator norm $H^4\to H^{4-\sigma}$ of
$\D(\Gamma-\Gamma_0)$.
\end{prop}
\begin{proof}
Set $s=4-\sigma$ and $b_n=n^{-\sigma/2}$. Suppose for contradiction that along
a sequence of pairs $(n,\ep)$ with $n\to\infty$ and $\ep n\ge\beta$, the
supremum in \eqref{eq:loss} is $o(b_n)$. By density, we may assume that $v_*$
in \eqref{eq:active} is a trigonometric polynomial (so $v_*\in P_n B_r$ for all
large $n$). Choose a real unit vector $a'\in\RR^m$ such that the smooth field
$B(\xi)=h_v(\xi,v_*(\xi))a'$ is not identically zero, and pick a wave vector
$k\in\ZZ^3$ with $|k|^2=n$. We compare the two solutions starting on the graph
from the projected initial data
\[
 p_0(0)=v_*,\qquad p_1(0)=v_*+c_1 a' e_k,\qquad
 e_k=\sqrt2(1+n)^{-2}\cos(k\cdot\xi),
\]
where $c_1>0$ is fixed small enough that both initial projections retain a
common interior margin inside $P_n B_r$.

We track both solutions on the short time interval $0\le t\le c_2/n$ for a
small fixed $c_2>0$. By the assumed $o(b_n)$ closeness to $\Gamma_0$ in $H^s$
(which embeds in $C^0$ since $s\ge2$), the arguments remain in a fixed compact
subset of the smooth domain while the projections remain in the ball. Thus the
slow forcing has $H^s$ norm at most $C$, and after projection onto $|k|^2\le n$
its $H^4$ norm is at most $C(1+n)^{\sigma/2}$. Because $\sigma\le2$, its
contribution to the $H^4$ norm of $p_i$ over $[0,c_2/n]$ is at most $C'c_2$.
Choosing $c_2$ sufficiently small preserves the interior margin, and at each
fixed $n$ compactness of the continuous graph over a closed interior ball
ensures continuation up to time $c_2/n$.

Denote the difference of the two solutions by $\delta$. Uniformly on
$[0,c_2/n]$, we have $u_i=h(p_i)+o(b_n)$ and $v_i=p_i+o(b_n)$ in $H^s$. Using
the fractional-order substitution estimates of Section~\ref{sec:prepare} on
bounded subsets of $H^s$, the difference of the slow reactions is bounded by
$C\noo{\delta p}s+o(b_n)$ in $H^s$, while each fast reaction $f(u_i,v_i)$ is
$o(b_n)$ in $H^s$. Gronwall's inequality gives
$\noo{\delta p}s+\noo{\delta u}s=O(b_n)$ on $[0,c_2/n]$. Substituting this
into the two Duhamel formulas and using $t/\ep\le c_2/\beta$ (along with
$\noo{A\delta u}s=O(b_n)$, contributing $O(tb_n)$) yields
\begin{equation}\label{eq:short}
 \delta p(t)=c_1 e^{-nt}a'e_k+o(b_n),\qquad
 \delta u(t)=e^{dt\Delta}\delta u(0)+o(b_n)
 \quad\text{in }H^s .
\end{equation}
Moreover, since $v_*$ is fixed and smooth, we have $p_0(t)-v_*=O(t)$ in $H^s$.

In $\delta u(t)=h(p_1(t))-h(p_0(t))+o(b_n)$ we may replace
$\delta p(t)$ by $c_1e^{-nt}a'e_k$ at cost $o(b_n)$ in $H^s$ by
\eqref{eq:short} and local Lipschitz substitution. Taylor expansion
then gives a quadratic remainder equal to $e_k^2$ times a coefficient
bounded in $H^s$. In fact
\[
 e_k^2=(1+n)^{-4}\big(1+\cos(2k\cdot\xi)\big),\qquad
 \noo{e_k^2}s\le C(1+n)^{-4}(1+4n)^{s/2}=O(n^{-2}b_n).
\]
Replacing $h_v(p_0(t))$ by $h_v(v_*)$ in the linear term costs
$O(tb_n)$. Thus $\delta u(t)=c_1e^{-nt}Be_k+o(b_n)$, including at
$t=0$. Evaluating \eqref{eq:short} at $t=c_2/n$ now gives
\[
 \noo{(e^{-c_2}-e^{dc_2\Delta/n})(B e_k)}s=o(b_n).
\]
Choose $l\in\ZZ^3$ with $\widehat B(l)\ne0$. At $k+l$ the coefficient
of $Be_k$ is $(\widehat B(l)+\widehat B(2k+l))/(\sqrt2(1+n)^2)$.
Here $\widehat B(2k+l)\to0$, the Sobolev weight is asymptotic to
$n^{s/2}$, and the multiplier tends to $e^{-c_2}-e^{-dc_2}\ne0$.
The contribution of this wave alone contradicts the estimate since
\[
 n^{s/2}(1+n)^{-2}=\left(\frac{n}{1+n}\right)^2 b_n\sim b_n.
\]
For $C^1$ graphs through zero, integration of $\D(\Gamma-\Gamma_0)$
from $0$ to $p$ gives the derivative lower bound.
\end{proof}

At a positive limiting ratio $\ep n$, Proposition~\ref{prop:loss}
shows that under \eqref{eq:active} the rates in \eqref{eq:flowweak}
are sharp on matched balls including time zero. For the graphs in
Theorems~\ref{thm:graphs} and~\ref{thm:limits} with $\mu\to0$ at such
a ratio, uniform $H^4$ convergence to $\Gamma_0$ on $P_n B_r$ holds
exactly when \eqref{eq:active} fails, also for derivatives. In that
case $T_\rho$ vanishes on the ball by \eqref{eq:T}, so
\eqref{eq:fullgraph} applies. For $d=1$ the bound in
\eqref{eq:flowmatched} is $C\mu$ throughout $[0,T_0]$.

For the constructed graphs the same loss persists if we vary the
pairing between the two sets. Increase $n_*$ so that $\nm q\le n^{-1/2}$
in \eqref{eq:slopes}. For $p\in P B_R$, $v'\in B_R$ and $s=4-\sigma$,
Lipschitz substitution gives
\[
 \noo{\Gamma(p)-\Gamma_0(p)}s
 \le C\big(\noo{\Gamma(p)-\Gamma_0(v')}s+\noo{q(p)}s\big).
\]
Here we used $\noo{p-v'}s\le\noo{p+q(p)-v'}s+\noo{q(p)}s$.
Since $\noo{q(p)}s\le(1+n)^{-\sigma/2}\nm q\le n^{-(1+\sigma)/2}$,
taking the infimum over $v'\in B_R$ and supremum over $p\in PB_R$
gives a directed Hausdorff distance of order at least $n^{-\sigma/2}$
under \eqref{eq:active} and $\ep n\ge\beta$. The matching upper
bound follows from \eqref{eq:weakgraph}, the uniform $H^4$ bounds
on $B_R$ and interpolation, since $\ep n\le a_0$.

\subsection{A necessary condition including the full slow field}
Testing short waves near the zero equilibrium also detects a singular fast
response, and covers graphs defined over the entire slow field ($P_\infty=I$,
with $q=0$ in \eqref{eq:graph}). We need only a linear bound at zero.
For a map $b$ vanishing there, define
\[
 \ell_0(b)=\limsup_{p\to0,\,p\ne0}\frac{\nm{b(p)}}{\nm p}
\]
in $H^4$ (which equals $\nm{\D b(0)}$ when $b$ is Fr\'echet differentiable at
zero). Set
\[
 F=f_u(\xi,0,0),\qquad B=f_v(\xi,0,0),\qquad
 R(\tau)=(d-1)\tau I-F .
\]

\begin{prop}\label{prop:point}
Let $\ep_i\downarrow0$, $N_i\to\infty$, and $\ep_i N_i\to\Theta\in[0,\infty]$,
allowing $N_i=\infty$. Assume \eqref{eq:branch} and let $\Gamma_i$ be
continuous locally forward invariant graph germs through zero over $P_{N_i}v$
with $\sup_i\ell_0(\Gamma_i)<\infty$. For every smooth $l\times m$ matrix
field $C_0$, set $L=\liminf_i\ell_0(U_i-C_0)$, viewing $C_0$ as a
multiplication operator. Then, at every point $\xi\in\TT^3$, for every finite
$0\le\tau\le\Theta$ and every $z\in\RR^l$,
\begin{equation}\label{eq:point}
 |(B-R(\tau)C_0)^{\mathsf T}z|\le L |R(\tau)^{\mathsf T}z|.
\end{equation}
\end{prop}
\begin{proof}
Pass to a subsequence attaining the limit inferior and suppress $i$.
We test first at $\tau=0$ or $0<\tau<\Theta$. We need $j=|k|^2\to\infty$,
$\ep j\to\tau$ and $\sqrt N-|k|\to\infty$. For $0<\tau<\Theta$ take
$k=(\lfloor\sqrt{\tau/\ep}\rfloor,0,0)$. For $\tau=0$ take
$k=(\lfloor\min(N^{1/4},\ep^{-1/4})\rfloor,0,0)$, which works also
when $\Theta=0$. A finite positive endpoint $\tau=\Theta$ follows
by continuity in $\tau$.

Define the real test waves
$e_k=\sqrt2(1+j)^{-2}\cos(k\cdot\xi)$ and
$e'_k=\sqrt2(1+j)^2\cos(k\cdot\xi)$, and pair $H^{-4}$ with $H^4$ via the
$L^2$ inner product $(\cdot,\cdot)_0$. For any fixed smooth amplitudes $a',b'$,
we claim that
\[
 \nm{e_k a'}\to\noo{a'}0,\qquad
 \noo{e'_k b'}{-4}\to\noo{b'}0,\qquad
 \noo{Q(e'_k b')}{-4}\to0 .
\]
For trigonometric polynomials the two Fourier supports shifted by
$\pm k$ are disjoint and contained in the retained ball for all
large $j$. The normalized Sobolev weights on each fixed shift tend
to one. For general smooth amplitudes use density and the bound
\begin{equation}\label{eq:modulate}
 \noo{(1+j)^{-2}e^{ik\cdot\xi}b'}4+
 \noo{(1+j)^2 e^{-ik\cdot\xi}b'}{-4}\le C\noo{b'}4 ,
\end{equation}
which follows from the elementary inequalities
$1+|k+l|^2\le2(1+j)(1+|l|^2)$ and $1+j\le2(1+|l-k|^2)(1+|l|^2)$. Moreover, the
product $e_k e'_k=1+\cos(2k\cdot\xi)$ converges weakly to $1$ against every
smooth function.

Fix trigonometric polynomials $a'$ and $b'$ taking values in $\RR^m$ and
$\RR^l$, respectively, and fix $T>0$. For large $i$ the initial
projection $p=\delta_i e_k a'$ lies in the retained space. Starting
on the graph, we rescale the solution in fast time $r=t/\ep$ by
\[
 (X,V)(r)=\delta_i^{-1}e^{\ep j r}(u,v)(\ep r),
                \qquad 0\le r\le T .
\]
On the fast time scale the sources $\ep Au+f$ and $\ep g$ vanish
at zero and are uniformly Lipschitz near zero. The heat integral
formula and Gronwall's inequality give
$\nm{(u,v)(\ep r)}\le C_T\delta_i$ while the solution stays small. We may therefore
choose $\delta_i\downarrow0$ so rapidly that the orbit remains inside the
neighborhoods of local invariance and of the bounds defining $\ell_0$, giving
$\nm{(X,V)(r)}\le C_T$ and
\begin{equation}\label{eq:radial}
 \nm{(X,V)}\le C\nm{PV},\qquad
 \nm{X-C_0 PV}\le(L+o(1))\nm{PV}
\end{equation}
uniformly on $[0,T]$ (with $C$ independent of $T$). Since the integrated
forcing in the rescaled slow equation is $O_T(\ep)$ and
$\ep(|k+l|^2-j)\to0$ on each wave $l\in\op{supp}\widehat{a'}$, the slow heat
formula gives $PV(r)=e_k a'+o(1)$ in $H^4$ uniformly on $[0,T]$.

In the rescaled fast equation the diffusion and exponential
rescaling give $\ep d(\Delta+j)X-(d-1)\ep j X$. The reaction is
$FX+BV+O_T(\delta_i)$ and $\ep AX=O_T(\ep)$. We pair with $e'_k b'$.
By \eqref{eq:modulate},
$\noo{\ep(\Delta+j)(e'_k b')}{-4}\le C\ep\sqrt j\to0$.
Also $QV$ pairs with $Q(e'_k B^{\mathsf T}b')=o(1)$ in $H^{-4}$.
Using $PV=e_k a'+o(1)$, $e_k e'_k\rightharpoonup1$ and
$\ep j\to\tau$ gives, uniformly on $[0,T]$,
\begin{equation}\label{eq:pointtest}
 \begin{aligned}
 \frac{\dd}{\dd r}(e'_k b',X)_0
 &= (b',(B-R(\tau)C_0)a')_0\\
 &\quad -(e'_k R(\tau)^{\mathsf T}b',X-C_0 PV)_0+o(1).
 \end{aligned}
\end{equation}

Averaging \eqref{eq:pointtest} over $r\in[0,T]$, letting $i\to\infty$ first,
and bounding the endpoint terms using \eqref{eq:radial} yields a boundary
contribution whose limit superior is at most $C\noo{a'}0\noo{b'}0/T$ (with $C$
independent of $T$). Letting $T\to\infty$ then gives
\[
 |(b',(B-R(\tau)C_0)a')_0|
 \le L\noo{R(\tau)^{\mathsf T}b'}0\noo{a'}0 .
\]
By density, this inequality extends to all $a'\in L^2(\TT^3;\RR^m)$ and
$b'\in L^2(\TT^3;\RR^l)$. Taking the supremum over unit $a'$ and choosing
$b'$ to be $z$ times the indicator of a shrinking ball around $\xi$ yields
\eqref{eq:point} by continuity.
\end{proof}

As an immediate consequence of \eqref{eq:point} with $C_0=0$, if $d<1$ and at
some point $\xi\in\TT^3$ there exist $\lambda>0$ and $z\in\RR^l$ with
$F^{\mathsf T}z=-\lambda z$ and $B^{\mathsf T}z\ne0$, then we must have
$\Theta<\lambda/(1-d)$ (otherwise $\tau=\lambda/(1-d)$ would yield
$R(\tau)^{\mathsf T}z=0$ while $B^{\mathsf T}z\ne0$). For both nonlinear
systems of Section~\ref{sec:obstruct} with $d<1$, take the first fast
coordinate and $\lambda=1$. For $\Theta\ge1/(1-d)$ this excludes
families of such graph germs through zero with
$\sup_i\ell_0(\Gamma_i)<\infty$, including the case $P_{N_i}=I$.

\subsection{The least possible error at zero}
When $R(\tau)$ is invertible, inequality \eqref{eq:point} bounds the derivative
error at zero from below. We show that the graphs constructed in
Theorems~\ref{thm:graphs} and~\ref{thm:limits} attain this lower bound in the
limit. For $0\le\Theta\le a_0$, define
\[
 D_\Theta=\max_{\xi\in\TT^3,\,0\le\tau\le\Theta}
                  \nm{K_\tau(\xi,0)-h_v(\xi,0)},
\]
measured in the Euclidean operator norm.

\begin{cor}\label{cor:min}
In the setting of Proposition~\ref{prop:point} with $\Theta\le a_0$,
even without assuming $\sup_i\ell_0(\Gamma_i)<\infty$, we have
\begin{equation}\label{eq:min}
 \liminf_i\ell_0(\Gamma_i-\Gamma_0)\ge D_\Theta .
\end{equation}
For the graphs of Theorems~\ref{thm:graphs} and~\ref{thm:limits}
with $\mu_i\to0$, the left-hand side is a limit and equals $D_\Theta$.
\end{cor}
\begin{proof}
If the limit inferior in \eqref{eq:min} is finite, restrict to a
subsequence on which it is attained in the limit. After discarding
finitely many indices, $\ell_0(\Gamma_i)$ is bounded on this subsequence
since $\Gamma_0$ is $C^1$ through zero. For $C_0=h_v(\xi,0)$,
\[
 \ell_0(U_i-C_0)=\ell_0(U_i-h)\le\ell_0(\Gamma_i-\Gamma_0).
\]
In \eqref{eq:point}, $R(\tau)^{\mathsf T}z$ ranges over $\RR^l$ since
$R(\tau)$ is invertible for $0\le\tau\le a_0$. As
$R(\tau)^{-1}B=K_\tau(\xi,0)$, we obtain \eqref{eq:min} by taking
the maximum in space and in $0\le\tau\le\Theta$.

For the upper bound on our constructed graphs, estimates \eqref{eq:slopes} and
\eqref{eq:formula} reduce the limit superior of
$\nm{\D(\Gamma_i-\Gamma_0)(0)}$ to the limit superior of
$\nm{\mathcal T_0}_{H^4\to H^4}$ on retained inputs, where $\mathcal T_0$ is
the operator \eqref{eq:symbol} with symbol $T_\rho(\xi,0)=K_\rho(\xi,0)-h_v(\xi,0)$
(the Fr\'echet derivative of $\Psi-h$ at zero). First, we conjugate
$\mathcal T_0$ by the Fourier weight $(1+|k|^2)^2$ to pass to $L^2$,
retaining the restriction on inputs only. For each frequency shift
$k\mapsto k+l$ with coefficient $\widehat{T_{\ep|k|^2}}(l)$ at zero,
the weight ratio $((1+|k+l|^2)/(1+|k|^2))^2$ converges to $1$ as
$|k|\to\infty$ for each fixed $l$, while for bounded $k$ the coefficient
$\widehat{T_{\ep|k|^2}}(l)$ tends to zero because $T_0=0$. Since the weight
ratios are bounded by $4(1+|l|^2)^2$ and the Fourier coefficients decay rapidly
in $l$ uniformly in $\rho\in[0,a_0]$, summing over $l$ shows that the
conjugation changes the operator norm by $o(1)$.

Next, fix $\delta>0$ and choose a finite smooth partition of unity
$\sum_h\chi_h^2=1$ on $[0,\infty)$ with bounded derivatives such that each
$\op{supp}\chi_h\cap[0,a_0]$ has diameter at most $\delta$. Write $P_h'$ for
the Fourier multiplier $\chi_h(\ep|k|^2)$. By the same shift-sum argument,
since $\ep(|k+l|^2-|k|^2)\to0$ uniformly on $|k|^2\le n$ for each fixed $l$,
the commutator $[P_h',\mathcal T_0]$ on retained inputs has $L^2$
operator norm $o(1)$ for each $h$. On each nonempty retained support
we freeze the symbol at one occupied value
$\rho_h\in\op{supp}\chi_h\cap[0,\ep n]$. By summability of the
uniform Fourier bounds on $\partial_\rho T_\rho$, the operator norm
changes by at most $C\delta$ there. The resulting pointwise
multiplication operator has norm at most $D_\Theta+o(1)$ since
$\ep n\to\Theta$. Therefore, for any retained input $b$ with $\noo b0=1$,
\[
 \noo{\mathcal T_0 b}0^2
 =\sum_h\noo{\mathcal T_0 P_h' b}0^2+o(1)
 \le (D_\Theta+C\delta+o(1))^2+o(1).
\]
Taking the limit superior as $i\to\infty$ and then letting $\delta\downarrow0$
proves $\limsup_i\ell_0(\Gamma_i-\Gamma_0)\le D_\Theta$, completing the proof.
\end{proof}

\subsection{Local errors at arbitrary slow fields}
We now extend the pointwise necessary condition and sharp error
characterization from zero to any background slow field $v\in B_R$. First, we
show that for graphs through zero on a fixed ball, local invariance and a
common Lipschitz bound already imply strong convergence to $\Gamma_0$ on
smooth inputs.

Let $(\ep_i,N_i)$ be as in Proposition~\ref{prop:point} (allowing $P_{N_i}=I$),
and write $P_i=P_{N_i}$ and $\delta_i'=\ep_i+(1+N_i)^{-1}$. For each $v\in B_R$,
define the local Lipschitz constant of $\Gamma_i-\Gamma_0$ near $v$ by
\begin{equation}\label{eq:localLip}
 L_i(v,r)=\op{Lip}\big(\Gamma_i-\Gamma_0\,;\,
               \{p\in P_i B_R:\nm{p-v}<r\}\big),\qquad
 L^-(v)=\lim_{r\downarrow0}\liminf_i L_i(v,r),
\end{equation}
using $H^4$ norms on both sides, and define $L^+(v)$ with $\limsup_i$ in place
of $\liminf_i$. For each $r>0$, the sets in \eqref{eq:localLip} are nonempty
for all sufficiently large $i$. Write $F[v]$ and $B[v]$ for the matrices $f_u$
and $f_v$ evaluated at $(\xi,h(\xi,v(\xi)),v(\xi))$, and set
$R[v](\tau)=(d-1)\tau I-F[v]$.

\begin{prop}\label{prop:general}
Assume \eqref{eq:branch}. Suppose the locally invariant graphs
$\Gamma_i$ through zero are defined on $P_i B_R$ with a common
Lipschitz bound in $H^4$. For every $v\in B_R$ the following hold.
\begin{enumerate}
\item For $0\le\sigma\le2$ and $v\in H^{4+\sigma}$,
\begin{equation}\label{eq:universal}
 \nm{\Gamma_i(P_i v)-\Gamma_0(v)}
       \le C(\delta_i')^{\sigma/2}\noo v{4+\sigma}
\end{equation}
for all sufficiently large $i$, with $C$ depending also on the common
Lipschitz bound. Convergence in $H^4$ is uniform on compact subsets of $B_R$.
\item At every $\xi\in\TT^3$, for all $z\in\RR^l$ and all finite
$0\le\tau\le\Theta$,
\begin{equation}\label{eq:localtest}
 |(B[v]-R[v](\tau)h_v(\xi,v(\xi)))^{\mathsf T}z|
       \le L^-(v)|R[v](\tau)^{\mathsf T}z|.
\end{equation}
In particular, for $\Theta\le a_0$,
\[
 L^-(v)\ge D_\Theta(v):=
   \max_{\xi\in\TT^3,\,0\le\tau\le\Theta}
      \nm{K_\tau(\xi,v(\xi))-h_v(\xi,v(\xi))}.
\]
\item For the graphs chosen in Theorems~\ref{thm:graphs}
and~\ref{thm:limits} with $\mu_i\to0$,
\[
 L^-(v)=L^+(v)=
 \lim_i\nm{\D(\Gamma_i-\Gamma_0)(P_i v)}=D_\Theta(v).
\]
\end{enumerate}
\end{prop}
\begin{proof}
\partlab{1} We suppress the index $i$. First take $p=Pp\in B_R\cap H^6$. By the
common Lipschitz bound and $\Gamma(0)=0$, $\nm{\Gamma(p)}\le C\nm p$.
The graph tail $q=q(p)$ has energies $>N$, so
$\noo q{C^0}\le C\noo q2\le C/(1+N)$, with $q=0$ for $P=I$.
For large $i$ this is small. Assume temporarily
$\noo{U(p)-h(p)}{C^0}\le\delta$ for small fixed $\delta>0$.
The reaction arguments then stay in a compact part of the smooth
pointwise domain. By the heat integral formula, even for $P=I$, the projected velocity
$p_t$ exists in $H^4$ at $t=0$ and satisfies $\nm{p_t}\le C\noo p6$ (using
$g(0,0)=0$). Local invariance and the common Lipschitz bound imply
$\nm{u_t}+\nm{q_t}\le C\noo p6$ at $t=0$ by the difference-quotient and weak
lower semicontinuity argument of Lemma~\ref{lem:forced}. The slow equation
then yields $\nm q\le C\noo p6/(1+N)$.

Set $w=U(p)-h(p)$, and let $B_0$ be the integral average of $f_u$ between
$h(p)$ and $U(p)$ at fixed $p$. Rearranging the fast equation gives
\[
 (d\Delta+\ep^{-1}B_0)w
 =u_t-d\Delta h(p)-A U(p)
          -\ep^{-1}\big(f(U(p),p+q)-f(U(p),p)\big).
\]
Differentiating $h(\xi,p)$ twice in space in $H^4$ and using $h(\xi,0)=0$
together with the interpolation inequality $\noo p5^2\le\nm p\noo p6$ yields
$\noo{h(p)}6\le C\noo p6$. The right-hand side therefore lies in $H^4$, which
gives $w\in H^6$. Because $B_0$ is uniformly bounded in $H^4$ and close to
$F[p]$ in $C^0$, applying \eqref{eq:energy} to the constant path $w$ (with
reference $p$, $A=0$, and forcing equal to the negative of the right-hand
side) yields $\nm w\le C\delta_i'\noo p6$. If
$c_4 C\delta_i'\noo p6<\delta$, the estimate along the segment $tp$,
$0\le t\le1$, excludes a first point with
$\noo{U(tp)-h(tp)}{C^0}=\delta$ by continuity from zero.
If $c_4 C\delta_i'\noo p6\ge\delta$, the uniform $H^4$ bounds give
the same estimate, with a larger constant, for both $w$ and the graph tail.

For $p=Pv$ we use the sharper bound $\nm q\le C\noo p6/(1+N)$ only in the first case.
In either case, $\nm{Qv}\le(1+N)^{-1}\noo v6$ and Lipschitz continuity of $h$
give \eqref{eq:universal} for $\sigma=2$. For $0\le\sigma\le2$, let $v'$ be the
truncation of $v$ to energies $|k|^2\le 1/\delta_i'$. Then
\[
 \nm{v-v'}+\delta_i'\noo{v'}6
       \le C(\delta_i')^{\sigma/2}\noo v{4+\sigma}.
\]
Applying the $\sigma=2$ estimate to $v'$ and using the common Lipschitz bound
gives \eqref{eq:universal}. Uniform convergence on compact subsets of $B_R$
follows from density of $H^6$ and equicontinuity.

\partlab{2} Fix $v\in B_R$, $r>0$, and a trigonometric polynomial $p_*\in B_R$
with $\nm{p_*-v}<r$. Pass to a subsequence attaining $\liminf_i L_i(v,r)$, and
repeat the proof of Proposition~\ref{prop:point} using the pair of initial
projections $p_*$ and $p_*+\delta_i e_k a'$ ($\delta_i\downarrow0$) and
applying the exponential rescaling to their \emph{difference} to define
$(X,V)$. Since $p_*$ is eventually retained, part~(1) gives
$\Gamma_i(p_*)\to\Gamma_0(p_*)$ in $H^4$. The common Lipschitz bound
gives the same limit at $p_*+\delta_i e_k a'$. In fast time the
time-independent comparison path at $\Gamma_0(p_*)$ has residual $O(\ep_i)$ in $H^4$
since $p_*$ is smooth and $f(h(p_*),p_*)=0$. On each fixed $[0,T]$
the heat integral formula and Gronwall's inequality thus give convergence
of both solutions to this path. Their projections stay in the set of
\eqref{eq:localLip}. Applying the same estimates to the difference
bounds $(X,V)$ uniformly on $[0,T]$.

In the fast row of the difference equation, the reaction matrices converge in
$H^4$ to $F[p_*]$ and $B[p_*]$, and we again have $PV=e_k a'+o(1)$. By the
Lipschitz bounds and continuity of $\D h$ at $p_*$, the inequalities
\eqref{eq:radial} hold with $C_0=h_v(\xi,p_*(\xi))$ and
$L=\liminf_i L_i(v,r)$. Carrying out the pairing \eqref{eq:pointtest}, time
averaging, and localization yields \eqref{eq:localtest} at $p_*$ with $L$ in
place of $L^-(v)$. Letting $p_*\to v$ first and then $r\downarrow0$ proves
\eqref{eq:localtest}. When $\Theta\le a_0$, inverting $R[v](\tau)$ yields
$L^-(v)\ge D_\Theta(v)$.

\partlab{3} At $P_i v$, by \eqref{eq:formula} and \eqref{eq:slopes}, the
derivative $\D(\Gamma_i-\Gamma_0)(P_i v)$ restricted to retained increments
equals $(\mathcal T_v,0)+o(1)$ in operator norm. Indeed,
$\mathcal T_{P_i v}-\mathcal T_v\to0$ by \eqref{eq:symbol}, and the term from
differentiating the coefficient in $\mathcal T_p p$ at $p=P_i v$ has operator
norm bounded by $C\nm{\ep_i(-\Delta)P_i v}=o(1)$ by \eqref{eq:T}
and strong convergence on $H^4$. For smooth $v$ the upper bound in
the proof of Corollary~\ref{cor:min} applies to $\mathcal T_v$ with
bound $D_\Theta(v)+o(1)$ since its symbol vanishes at $\rho=0$.
Approximation in $H^4$ using \eqref{eq:symbol} and continuity of
$D_\Theta(v)$ gives the same upper limit for all $v\in B_R$.

Set $a_i=\nm{\D(\Gamma_i-\Gamma_0)(P_i v)}$. For $p$ in the set
in \eqref{eq:localLip}, orthogonal projection gives
$\nm{p-P_i v}=\nm{P_i(p-v)}\le\nm{p-v}<r$.
By \eqref{eq:formula}, \eqref{eq:slopes} and the uniform bounds on
the second derivatives of $\Psi$ and $h$ on $P_i B_R$, the derivative
of $\Gamma_i-\Gamma_0$ at $p$ differs from that at $P_i v$ by at
most $C(r+\mu_i)$. The set is relatively open and convex and contains
$P_i v$ for large $i$ since $P_i v\to v$. Thus
\[
 a_i\le L_i(v,r)\le a_i+C(r+\mu_i).
\]
Consequently $L^-(v)=\liminf_i a_i$ and $L^+(v)=\limsup_i a_i$. Combining the
upper bound just proved with part~(2) yields equality throughout.
\end{proof}

As in the remark following Proposition~\ref{prop:point}, if $d<1$ and at some
accessible pair $(\xi,v(\xi))$ (with $v\in B_R$, not necessarily stationary)
there exist $\lambda>0$ and $z\in\RR^l$ satisfying $F[v]^{\mathsf T}z=-\lambda z$
and $B[v]^{\mathsf T}z\ne0$, then any uniformly Lipschitz family of invariant
graphs through zero on $P_i B_R$ must satisfy $\Theta<\lambda/(1-d)$.

\section{The optimal uniform relative rate}\label{sec:optimal}
The resonance in Theorem~\ref{thm:sharp} obstructs the graph itself.
We now ask which relative rates are possible on a fixed neighborhood
of zero. We test the linearization on one retained and one omitted
wave. Spatial averaging enters the necessary condition even at cuts
without the separation in Lemma~\ref{lem:arith}(1).

\subsection{The criterion and the fast scale}
Evaluate the four reaction derivatives at $(\xi,0,0)$ and abbreviate
$F=f_u$, $B=f_v$, $G=g_u$, and $D=g_v$. Define
\begin{equation}\label{eq:realwidth}
 \begin{aligned}
 a_e&=-\max_{\xi\in\TT^3}\max\Re\sigma(F(\xi)),\\
 M(\theta)&=\avg{D+G\big((d-1)\theta I-F\big)^{-1}B},\\
 s(\theta)&=\max\Re\sigma(M(\theta))-\min\Re\sigma(M(\theta)).
 \end{aligned}
\end{equation}
Since $d>0$, the inverse exists even at $\theta=a_e$, and $M$ and $s$
are continuous on $[0,a_e]$. We take real parts of eigenvalues
\emph{after} spatial averaging. Their spread $s(\theta)$ can be strictly
smaller than the symmetric width $\wid M(\theta)$.

Take represented energies $n\in\mathcal S$ as the last retained shells. For
each $n\ge1$, let $j_-(n)\le n<j_+(n)$ denote the adjacent elements of the
residue set
\[
 \mathcal G=\{j\in\NN:j\bmod 8\in\{1,2,3,5,6\}\}.
\]
Every element of $\mathcal G$ belongs to $\mathcal S$, and consecutive
elements of $\mathcal G$ differ by at most three, so $j_+(n)-j_-(n)\le3$. For
example, at $n=126$ we have $j_-(126)=126$ and $j_+(126)=129$, while the
intervening energy $128=8^2+8^2+0^2$ belongs to $\mathcal S\setminus\mathcal G$
(Figure~\ref{fig:dual}). As we shall see, our necessity argument requires only
a single suitably directed wave at each of $j_-$ and $j_+$.

\begin{main}\label{thm:optimal}
Assume \eqref{eq:branch}.
\begin{enumerate}
\item Let $\ep_i\downarrow0$, $n_i\to\infty$, and suppose that there
are locally invariant $C^1$ graph germs through zero over $P_{n_i}v$
with $\nm{\D\Gamma_i(0)}$ bounded uniformly. Suppose at zero that
\begin{equation}\label{eq:uniformproduct}
 \nm{N_i(t)}\nm{T_i(t)^{-1}}\le C_1 e^{-\beta t}
                 \qquad(t\ge0)
\end{equation}
for common constants $C_1<\infty$ and $\beta\ge0$.
Then $\limsup\ep_i n_i\le a_e$. If $\ep_i n_i\to\theta_0$, then
\begin{equation}\label{eq:rateupper}
 s(\theta_0)+\beta\le
 h_0:=\liminf_{i\to\infty}\big(j_+(n_i)-j_-(n_i)\big)\le3 .
\end{equation}
Equality in the first inequality requires all eigenvalues of
$M(\theta_0)$ of maximal or minimal real part to be semisimple.
If $\theta_0=a_e$, then each eigenvalue of $F$ of real part $-a_e$
at one spatial point must occur at every point with constant
multiplicity and be semisimple.
\item Fix $0\le\theta_0<a_e$, $0<\beta<3-s(\theta_0)$, and
$0<\mu\le1/2$. There exist a fixed radius $R_0>0$ and, for every
sufficiently small $\ep>0$, cuts $n=n(\ep)\to\infty$ with
$\ep n\to\theta_0$ and locally invariant $C^1$ graphs through zero
on $P_n B_{R_0}$. On these balls, the estimates of Theorems~\ref{thm:graphs}
and~\ref{thm:limits} hold with relative exponent $2\nu=\beta$ and
slope tolerance $\mu$. The radius and constants may depend on
$\theta_0$ and $\beta$, independently of $\ep$, with the same convention
for dependence on $\mu$ as in Section~\ref{sec:statements}.
\end{enumerate}
\end{main}

Thus for $0\le\theta_0<a_e$ a positive uniform relative exponent with
uniformly bounded slopes is possible on some fixed neighborhood
along cuts with $\ep n\to\theta_0$ exactly when $s(\theta_0)<3$.
The supremum over choices of cuts and fixed neighborhoods is then
$3-s(\theta_0)$. To see why it need not be attained, take $l=m=2$,
$d=1$, $A=0$, $f=-u+v+(v_1^2,v_2^2)^{\mathsf T}$ and $g=u+Jv$,
where $J\ne0$ and $J^2=0$. Then $M(\theta)=I+J$ and $s(\theta)=0$.
The supremum is three, but equality in \eqref{eq:rateupper} at
$\beta=3$ would require the eigenvalue $1$ to be semisimple.

If $\{\theta\in[0,a_e):s(\theta)<3\}$ is nonempty, its supremum
is the supremum of possible limiting ratios for such families.
The endpoint $a_e$ can contribute only if $s(a_e)<3$, in which
case all sufficiently close smaller ratios are already in the set.

We prove necessity on two time scales. The fast scale restricts
$\theta_0$. A comparison at fixed time will then bound the relative
exponent. For sufficiency we shall change the inner product on the
slow components.

\subsection{A test on the fast time scale}
We begin the proof of Theorem~\ref{thm:optimal}(1) by comparing the tangent
evolution with a fast-scale perturbation at the zero equilibrium.

\partlab{1} Suppressing the sequence index $i$, we complexify the ambient
$H^4$ product space $\mathcal X$ and set $\pi(X,V)=PV$. Let $E$ be the tangent
space to the graph at zero, let $J=\D\Gamma(0)$ be the lift from the base (so
$\pi J=I$), and write $[\,\cdot\,]$ for the quotient projection onto
$\mathcal X/E$. The linearized generator at zero is
\begin{equation}\label{eq:varlin}
 \mathcal L=\begin{pmatrix}
 d\Delta+A+\ep^{-1}F & \ep^{-1}B\\
 G&\Delta+D
 \end{pmatrix}.
\end{equation}
Local invariance at zero implies that $E$ is invariant under $e^{t\mathcal L}$
for short times and hence for all $t\ge0$. Since the restriction $T(t)$ is a
continuous finite-dimensional semigroup, we have $E\subset\op{Dom}(\mathcal L)$
and $T(t)$ is invertible for every $t\ge0$. Because $I-J\pi$ is a uniformly
bounded projection along $E$, there exists a constant $c>0$ independent of $i$
such that
\begin{equation}\label{eq:quot}
 \nm{[b]}\ge c\nm{(I-J\pi)b}\qquad (b\in\mathcal X).
\end{equation}

In base coordinates the tangent generator is $\Delta_P+P(G,D)J$,
where $\Delta_P$ is the restriction of $\Delta$ to $PH^4$ and
$\nm{P(G,D)J}\le C$ uniformly. Variation of constants for the inverse
evolution in these coordinates gives
\[
 \nm{\pi T(t)^{-1}J-e^{-t\Delta_P}}\le e^{nt}(e^{Ct}-1).
\]
Testing on a unit wave of energy $n$ and using boundedness of $J$
gives $\nm{T(t)^{-1}}\ge c e^{nt}$ for all sufficiently small $t\ge0$,
uniformly in $i$.

Now fix $r\ge0$ and set $t=\ep r$. We claim that for every $X\in H^4$,
\[
 e^{\ep r\mathcal L}(X,0)\longrightarrow(e^{rF(\cdot)}X,0)
 \qquad\text{in }\mathcal X.
\]
Indeed, in the rescaled time variable $r$, the free heat semigroups converge
strongly to the identity uniformly on bounded $r$-intervals, while the bounded
reaction matrices converge in operator norm to the block matrix with first row
$(F,B)$ and second row $(0,0)$. Subtracting the limiting integral equation and
applying Gronwall's inequality proves the claim (since strong convergence of
contractions is uniform on the compact image of the continuous limiting
integrand).

By \eqref{eq:quot} and the fact that $\pi(e^{rF(\cdot)}X,0)=0$, we obtain
$\liminf\nm{N(\ep r)}\ge c\nm{e^{rF(\cdot)}X}$ for every unit $X\in H^4$.
Choosing $X$ to be a constant unit eigenvector of $F(\xi_*)$ corresponding to
an eigenvalue of maximal real part $-a_e$ and evaluating at $\xi_*$ gives
$\nm{e^{rF(\cdot)}X}\ge c_4^{-1}e^{-a_e r}$. Combining this with
$\nm{T(\ep r)^{-1}}\ge ce^{\ep nr}$ and \eqref{eq:uniformproduct} first rules
out $\limsup\ep_i n_i=\infty$. At any finite subsequential limit $\theta_0$ of
$\ep_i n_i$, the same comparison yields
\begin{equation}\label{eq:endpoint}
 \nm{e^{r(F(\cdot)+\theta_0 I)}X}\le C\nm X\qquad(r\ge0)
\end{equation}
for all $X\in H^4$, with $C$ independent of $r$. Evaluating at $\xi_*$ now
gives $\theta_0\le a_e$.

At the endpoint $\theta_0=a_e$, we obtain an additional structural constraint.
If $-a_e+i\omega$ is an eigenvalue of $F(\xi)$ at some point, then taking
constant inputs in \eqref{eq:endpoint} shows that all pointwise shifted
exponentials $e^{r(F(\xi)+(a_e-i\omega)I)}$ are uniformly bounded for $r\ge0$,
which rules out any Jordan block of size greater than one at $-a_e+i\omega$.
Moreover, the ergodic averages
\[
 L^{-1}\int_0^L e^{r(F(\cdot)+(a_e-i\omega)I)}\dd r
\]
converge pointwise as $L\to\infty$ to the spectral projection onto the
$(-a_e+i\omega)$-eigenspace (zero where this eigenvalue is absent). Because
these averages are uniformly bounded in $H^4$ by \eqref{eq:endpoint} applied
to the coordinate basis vectors, compactness of $H^4\subset C^0$ implies that
the limiting projection is continuous in $\xi$. Its trace is integer-valued
and hence constant across $\TT^3$, so the eigenvalue occurs at every point
with constant multiplicity.

\subsection{Approximate modes and dual tests}
Continuing the proof of Theorem~\ref{thm:optimal}(1), suppose
$\ep n\to\theta_0\le a_e$, and set
\[
 H(\xi)=M_{\theta_0}(\xi,0),\qquad M_0=\avg H=M(\theta_0).
\]
At either energy $j=j_\pm(n)\in\mathcal G$ we construct bounded
linear maps $Y_j:\mathbb C^m\to\mathcal X$ and
$Z_j:\mathbb C^m\to\mathcal X'$. We pair $H^{-4}$ with $H^4$ via the
complex bilinear extension of the integral pairing and denote the
transpose by $\mathcal L^{\mathsf T}$.

For $j\to\infty$ in $\mathcal G$, the points
$\{k/\sqrt j:|k|^2=j,\ k\in\ZZ^3\}$ are equidistributed on the unit
sphere for normalized surface area. The sphere theorem in this form
includes nonsquarefree energies in $\mathcal G$
\cite[\S4, pp.~2474--2475]{RWY}. Fix a unit vector orthogonal to no
nonzero lattice vector. Each open cap about it eventually contains a
point at every such energy, so we can choose $k/\sqrt j$ tending to
this direction. Consequently
\begin{equation}\label{eq:nonres}
 \big||k+l|^2-j\big|=\big|2k\cdot l+|l|^2\big|\to\infty
 \qquad (0\ne l\in\ZZ^3\text{ fixed}).
\end{equation}
Set $D_k=\Delta+2i k\cdot\nabla$, and define the matrix field $W=I+w$ by
setting $\widehat w(l)=\widehat H(l)/(|k+l|^2-j)$ when $|k+l|^2\ne j$ and
$\widehat w(l)=0$ otherwise. Because every nonzero denominator has modulus at
least one, the rapid decay of $\widehat H(l)$ and \eqref{eq:nonres} yield, by
dominated convergence,
\begin{equation}\label{eq:W}
 W=I+o(1),\qquad D_k W=M_0-H+o(1)
\end{equation}
in every fixed $C^h$ norm. Let $W'$ denote the analogous matrix field
constructed for $-k$ and $H^{\mathsf T}$.

Set $e=(1+j)^{-2}e^{ik\cdot\xi}$ and $e'=(1+j)^2 e^{-ik\cdot\xi}$. These are
unit vectors in $H^4$ and $H^{-4}$ with bilinear pairing $(e',e)_0=1$, and they
satisfy $\nm{e b'}+\noo{e'b'}{-4}\le C\nm{b'}$ by \eqref{eq:modulate}. We seek
maps $Y_j,Z_j$ (with slow rows $eW,e'W'$ and fast row of $Z_j$ equal to
$o(1)$) satisfying in operator norm
\begin{equation}\label{eq:quasi}
 \begin{aligned}
 \mathcal L Y_j&=Y_j(-jI+M_0)+o(1),\\
 \mathcal L^{\mathsf T} Z_j&=Z_j(-jI+M_0^{\mathsf T})+o(1).
 \end{aligned}
\end{equation}
Define the matrix field $R_j=\big((d-1)\ep j I-F\big)^{-1}$ and the operator
$\mathcal P_k U=d D_k U+AU-U M_0$. Since $|j-n|\le3$, we have
$\ep j\to\theta_0\le a_e$. By $d>0$ the inverses $R_j$ are uniformly
bounded in every fixed smooth norm for large $n$.

For the right quasimode $Y_j$, define recursively
\[
 U_0=R_j B W,\qquad U_{r+1}=\ep R_j\mathcal P_k U_r\quad(r=0,1),
 \qquad U=U_0+U_1+U_2,\qquad
 Y_j=e\binom{U}{W}.
\]
For every fixed integer $h\ge0$, we have
$\noo{\mathcal P_k U_r}{C^h}\le C_h\sqrt j\,\noo{U_r}{C^{h+2}}$.
Since $\ep=O(1/j)$, induction gives $U_r=O(j^{-r/2})$ in every fixed
smooth norm.
Removing the scalar factor $e$, the fast residual in the first equation of
\eqref{eq:quasi} telescopes to
\[
 \mathcal P_k U+\ep^{-1}(B W-R_j^{-1}U)
     =\mathcal P_k U_2=O(j^{-1/2}),
\]
and the slow residual is $D_k W+GU+DW-WM_0=o(1)$ by \eqref{eq:W} and
$D+GR_jB\to H$.

For the dual quasimode $Z_j$, we set
\[
 Z_j=e'\binom{\ep R_j^{\mathsf T}G^{\mathsf T}W'}{W'} .
\]
After removing $e'$, the leading terms
$-R_j^{-\mathsf T}R_j^{\mathsf T}G^{\mathsf T}W'$ and $G^{\mathsf T}W'$
cancel identically in the fast row, leaving a fast residual of order
$O(\ep\sqrt j)=O(j^{-1/2})$. The slow residual equals
\[
 D_{-k}W'+(D+G R_j B)^{\mathsf T}W'-W'M_0^{\mathsf T}=o(1)
\]
by \eqref{eq:W} applied to $W'$. Applying \eqref{eq:modulate} verifies both
estimates in \eqref{eq:quasi}.

\subsection{The comparison of relative rates}
On the space of bounded linear operators $L:E\to\mathcal X/E$, consider the
conjugated evolution $\mathcal U(t)L=N(t)L T(t)^{-1}$. By
\eqref{eq:uniformproduct}, its operator norm satisfies
$\nm{\mathcal U(t)}\le C_1 e^{-\beta t}$ for all $t\ge0$. To transfer
this decay to a matrix evolution without estimating global forward
growth, pass to a subsequence with $j_+-j_-=h_0$, possible since
these gaps are bounded integers. For each complex $m\times m$ matrix
$B'$ we define the lift in Figure~\ref{fig:dual} by
\begin{equation}\label{eq:matrixlift}
 \mathcal J(B')=[Y_{j_+}] B'\, Z_{j_-}^{\mathsf T}|_E .
\end{equation}
We claim that $c\nm{B'}\le\nm{\mathcal J(B')}\le C\nm{B'}$ uniformly
for large indices. The upper bound follows from the bounds for the
two maps. To prove the lower bound let $\psi_\pm,\psi'_\pm$ be the waves
$e,e'$ chosen at $j_\pm$. By \eqref{eq:W} and \eqref{eq:modulate},
the slow row of $Y_{j_+}$ equals $\psi_+I+o(1)$ in $H^4$ in operator
norm. The wave $\psi_+$ has omitted energy $j_+$, so $\pi Y_{j_+}=o(1)$.
Since $J$ is uniformly bounded, \eqref{eq:quot} bounds $[Y_{j_+}]$
uniformly below on unit vectors.

For $b'\in\mathbb C^m$, the slow component of $J(\psi_-b')$ has
$P$-projection $\psi_-b'$. Its remaining modes pair to zero with $\psi'_-$.
The slow row of $Z_{j_-}$ is $\psi'_-I+o(1)$ in $H^{-4}$, and the fast
row is $o(1)$. Thus
\[
 Z_{j_-}^{\mathsf T}J(\psi_-b')=b'+o(1)\sz{b'} .
\]
Inverting this near-identity matrix gives a uniformly bounded right
inverse for $Z_{j_-}^{\mathsf T}|_E$. Composing \eqref{eq:matrixlift}
with that inverse proves the lower bound.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fa picture,fa map/.append style={shorten <=.68mm,shorten >=.68mm}]
 \node[fa head,anchor=west] at (0,76) {Selecting energies};
 \node[anchor=east,fa label] at (149,76) {Example $n=126$};
 \draw[fa guide] (68.5,46) -- (68.5,72);
 \node[anchor=east,text=faLow,fa label] at (66,70) {retained};
 \node[anchor=west,text=faHigh,fa label] at (71,70) {omitted};
 \node[anchor=west,fa label] at (0,63) {energy};
 \node[anchor=west,fa label] at (0,56) {represented};
 \node[anchor=west,fa label] at (0,49) {in $\mathcal G$};
 \foreach \x/\j in {40/125,59/126,78/127,97/128,116/129,135/130}
     \node at (\x,63) {$\j$};
 \foreach \x in {40,59,97,116,135}
     \fill[fill=faInk,draw=none] (\x,56) circle[radius=.9mm];
 \foreach \x in {40,135}
     \draw[draw=faInk,line width=.83pt] (\x-.84,48.16) rectangle (\x+.84,49.84);
 \fill[draw=none,fill=faLow] (57.9,47.9) rectangle (60.1,50.1);
 \fill[draw=none,fill=faHigh] (114.9,47.9) rectangle (117.1,50.1);
 \foreach \x/\y in {78/56,78/49,97/49}
   \draw[fa rule] (\x-1.15,\y)--(\x+1.15,\y);
 \draw[draw=faMark] (59,46.8)--(59,44)--(116,44)--(116,46.8);
 \node[below=.2mm,text=faLow] at (59,44) {$j_-$};
 \node[below=.2mm,text=faHigh] at (116,44) {$j_+$};
 \node[fill=white,text=faMark] at (87.5,44) {$j_+-j_-=3$};
 \draw[fa rule] (0,36)--(149,36);
 \node[fa head,anchor=west] at (0,30.5) {The lift along the sequence};
 \node[anchor=east,fa label] at (149,30.5) {$j_+-j_-=h_0$ on a subsequence};
 \node (E) at (6,16.5) {$E$};
 \node (a) at (55,16.5) {$\mathbb C^m$};
 \node (b) at (94,16.5) {$\mathbb C^m$};
 \node (c) at (142,16.5) {$\mathcal X/E$};
 \draw[fa map,draw=faLow] (E.east) -- (a.west)
    node[midway,above=1mm,text=faLow] {$Z_{j_-}^{\mathsf T}|_E$}
    node[midway,below=1mm,fa label] {bounded right inverse};
 \draw[fa map] (a.east) -- (b.west) node[midway,above=1mm] {$B'$};
 \draw[fa map,draw=faHigh] (b.east) -- (c.west)
    node[midway,above=1mm,text=faHigh] {$[Y_{j_+}]$}
    node[midway,below=1mm,fa label] {bounded below};
 \draw[fa map,draw=faMark,rounded corners=1.2mm] (E.south)--(6,3)--(142,3)--(c.south);
 \node[fill=white,text=faMark] at (74,3) { $\mathcal J(B')$ };
 \node[fa label] at (75,-6) {$N(t)\,\mathcal J(B')\,T(t)^{-1}
    =\mathcal J(e^{-h_0t}e^{t M_0} B' e^{-t M_0})+o(1)\nm{B'}\quad(t\text{ fixed})$};
\end{tikzpicture}
\caption{Test energies in $\mathcal G$ (filled squares) at the
example cut $n=126$. Below, the diagram factors the exact lift
\eqref{eq:matrixlift}. The evolution comparison is asymptotic
along the subsequence for fixed $t$.}
\label{fig:dual}
\end{figure}

Let $\mathcal A$ denote the generator of $\mathcal U$. Differentiating
$\mathcal U(t)\mathcal J(B')$ at $t=0$ (which is valid because the columns of
$Y_{j_+}$ and $Z_{j_-}$ are smooth and $E\subset\op{Dom}(\mathcal L)$) and
applying \eqref{eq:quasi} gives
\begin{equation}\label{eq:commutator}
 \mathcal A\mathcal J(B')=
   \mathcal J(\mathcal B B')+o(1)\nm{B'},\qquad
 \mathcal B B'=-h_0 B'+M_0 B'-B'M_0 ,
\end{equation}
since the derivative acts via $[\mathcal LY_{j_+}]$ on the left factor and
$-(\mathcal L^{\mathsf T}Z_{j_-})^{\mathsf T}|_E$ on the right factor, and the
diagonal terms $(-j_+I)-(-j_-I)$ combine to give $-h_0 B'$.

For any fixed $t\ge0$, integrating
$\frac{\dd}{\dd r}\big(\mathcal U(t-r)\mathcal J(e^{r\mathcal B}B')\big)$ over
$r\in[0,t]$ and applying \eqref{eq:uniformproduct} and \eqref{eq:commutator}
yields
\[
 \nm{\mathcal U(t)\mathcal J(B')-\mathcal J(e^{t\mathcal B}B')}
       =o(1)\nm{B'} .
\]
Using \eqref{eq:uniformproduct}, the uniform norm equivalence of $\mathcal J$,
and letting $i\to\infty$ first, we conclude that
$\nm{e^{t\mathcal B}}\le Ce^{-\beta t}$ with $C$ independent of $t\ge0$.
Because $e^{t\mathcal B}B'=e^{-h_0t}e^{tM_0}B'e^{-tM_0}$, testing on rank-one
matrices formed from unit singular vectors gives
\[
 \nm{e^{tM_0}}\nm{e^{-tM_0}}\le C e^{(h_0-\beta)t}\qquad(t\ge0).
\]
Comparing the exponential growth rates via the spectral radii of $e^{tM_0}$ and
$e^{-tM_0}$ yields \eqref{eq:rateupper}. If equality holds in the first
inequality of \eqref{eq:rateupper}, then any Jordan block of size greater than
one at an eigenvalue of $M_0$ of maximal or minimal real part would contribute
polynomial growth in $t$ to $\nm{e^{tM_0}}$ or $\nm{e^{-tM_0}}$, contradicting
the uniform bound. This completes the proof of Theorem~\ref{thm:optimal}(1).

\subsection{Realizing all smaller positive rates}
We now prove Theorem~\ref{thm:optimal}(2) by choosing a slow inner product
adapted to the real Jordan form of $M(\theta_0)$ before applying
Theorem~\ref{thm:graphs}.

\partlab{2} Set $M_0=M(\theta_0)$. In real Jordan form the diagonal
blocks are scalars or sums of a scalar matrix and a skew-symmetric
matrix of order two. By scaling successive vectors or pairs in each
chain, we can make the off-diagonal blocks arbitrarily small. The
symmetric width then approaches $s(\theta_0)$. Since $s(\theta_0)<3-\beta$,
we can choose an invertible real $m\times m$ matrix $S$ with
$\wid(SM_0S^{-1})<3-\beta$.

We apply the linear change of slow coordinates $\tilde v=Sv$. This commutes
with $\Delta$ and with every Fourier cutoff projection $P_n$. The transformed
response matrix at $\tilde v=Sv$ equals $SM_\theta(\xi,v)S^{-1}$, whose
spatial mean at $(\theta,v)=(\theta_0,0)$ is $SM_0S^{-1}$. Choose $a_0,a$ with
$\theta_0<a_0<a<a_e$. By uniform continuity on the compact pointwise range,
there exist a closed interval $J\subset[0,a_0]$ of positive length
about $\theta_0$ (one-sided at zero), a margin $\gamma\in(\beta,3)$
and a small radius in the transformed coordinates such that on a slightly larger
ball, \eqref{eq:branch} holds with rate $a$ and the averaged symmetric width
satisfies $\sup_J\Omega\le 3-\gamma$. We apply Theorem~\ref{thm:graphs} in the
transformed coordinates with $2\nu=\beta$ and slope tolerance divided by
$\nm S\nm{S^{-1}}$. For $\theta_0>0$, we select $n=\theta_0/\ep+O_*(1)$ from
the resulting progression. For $\theta_0=0$ we select $n=\ep^{-1/2}+O_*(1)$.

Pull the graphs back to $v$ and choose $R_0>0$ with $\nm S R_0$
strictly below the transformed chart radius. Norm equivalence preserves
the exponential rates, including those for the quotient. In
\eqref{eq:psioriginal} the response transforms to $K_\theta S^{-1}$
with the same input change. For $0<r<r'<R_0$, we apply the subset
assertion of Theorem~\ref{thm:limits} to $SB_r$. The transformed
reduced solutions stay within radius $\nm S r'$. After pulling back,
\eqref{eq:plow} excludes exit from $P B_{R_0}$ for large $n$.
Similarly, in \eqref{eq:tracking} we decrease $e_r$ so that the
projected trajectories in the original norm stay at distance less
than $R_0-r$. This proves Theorem~\ref{thm:optimal}(2).

\subsection{Sharper tests for constant linearizations}
When the coefficients of the linearized system \eqref{eq:varlin} are constant
in space, exact eigenvectors allow us to relax the uniformity assumptions in
Theorem~\ref{thm:optimal}(1) and replace the residue-class gap $j_+-j_-$ by
the actual spectral gap $e_+(n_i)-n_i$.

\begin{prop}
Let\label{prop:fast} $A,F,B,G,D$ be constant. Suppose there are $\ep_i\downarrow0$,
represented energies $n_i\to\infty$, and locally invariant $C^1$ graph germs
through zero over $P_{n_i}v$.
\begin{enumerate}
\item If the fast slopes $\nm{\D U_i(0)}$ are uniformly bounded and
$\nm{N_i(t)}\nm{T_i(t)^{-1}}\to0$ at zero as $t\to\infty$ for each fixed
$i$, then $\limsup\ep_i n_i\le a_e$.
\item Let $\ep_i n_i\to\theta_0\le a_e$ and assume
\eqref{eq:uniformproduct} with fixed $\beta\ge0$, but allowing the prefactor
$C_1$ to depend on $i$. Writing $e_+(n)$ for the next represented energy
above $n$, we have
\begin{equation}\label{eq:constupper}
 s(\theta_0)+\beta\le\liminf_{i\to\infty}\big(e_+(n_i)-n_i\big).
\end{equation}
No uniform slope bound is needed.
\end{enumerate}
\end{prop}
\begin{proof}
\partlab{1} On a Fourier shell of energy $j$, the linearized generator
multiplied by $\ep$ is the constant matrix
\[
 B_j^\ep=
 \begin{pmatrix}
 f_u+\ep A-d\ep j I& f_v\\
 \ep g_u&\ep g_v-\ep j I
 \end{pmatrix},
\]
with all reaction derivatives evaluated at zero. At $j=0$, continuity of the
roots of the characteristic polynomial supplies an eigenvalue of real part
$-a_e+o(1)$. By the second row a unit eigenvector for this eigenvalue
has slow component of size $O(\ep)$, so it is outside the complexified
tangent space for small $\ep$ by the uniform bound on $\nm{\D U_i(0)}$.
Its nonzero class is an eigenvector of the quotient evolution. Thus
$\nm{N(t)}\ge\exp((-a_e+o(1))t/\ep)$.

Suppose for contradiction that $\ep n\ge a_e+c$ for some fixed $c>0$ along a
subsequence. We claim there exists $c'>0$ such that for all sufficiently small
$\ep$, every eigenvalue of $B_n^\ep$ has real part at most $-a_e-c'$.
For bounded $\ep n$ this follows by passing to block triangular
limits and using $d>0$. For large $\ep n$ the symmetric part is
bounded above by $(C-\min(d,1)\ep n)I$. The projection of the
complexified tangent space onto all components at energy $n$ is
nonzero because the slow projection is onto. The projection
intertwines the tangent evolution with that generated by
$\ep^{-1}B_n^\ep$ on each wave. Its image is invariant and is a
quotient of the tangent space. This
shows that some tangent eigenvalue has real part at most $-(a_e+c')/\ep$, so
$\nm{T(t)^{-1}}\ge\exp((a_e+c')t/\ep)$ by the spectral radius. Hence
$\nm{N(t)}\nm{T(t)^{-1}}$ cannot tend to zero as $t\to\infty$, a contradiction.

\partlab{2} Near $(\ep,\theta)=(0,\theta_0)$, consider the matrix equation
\begin{equation}\label{eq:riccati}
 \big(F-(d-1)\theta I\big)K+B+
                     \ep\big(AK-K(GK+D)\big)=0.
\end{equation}
At $\ep=0$ the solution is $K=K_\theta(0)$. At $(0,\theta_0)$
the derivative in $K$ is left multiplication by $F-(d-1)\theta_0 I$,
invertible even for $\theta_0=a_e$ since $d>0$. The implicit function
theorem gives a smooth solution $K=K(\ep,\theta)$ locally. For an
energy $j$ with $(\ep,\ep j)$ in this neighborhood, set $\theta=\ep j$.
In coordinates $(u-Kv,v)$ the generator on one Fourier wave, shifted
by $+jI$, has the block form
\begin{equation}\label{eq:exactblock}
 \begin{pmatrix}
 \ep^{-1}(F-(d-1)\theta I)+A-KG&0\\
 G&GK+D
 \end{pmatrix}.
\end{equation}
As $\ep\to0$ and $\ep j\to\theta_0$, every eigenvalue of the upper-left block
has real part at most $-c/\ep$ for some $c>0$, while the lower-right block
converges to $M(\theta_0)$. This applies to $j=n_i$ and
$j=e_+(n_i)$ since $0<e_+(n_i)-n_i\le3$ by Lemma~\ref{lem:arith},
so $\ep_i e_+(n_i)\to\theta_0$ as well.

Let $a_-\le a_+$ be the extreme real parts of the eigenvalues
of $M(\theta_0)$. On one omitted wave of energy $e_+(n_i)$ the
generator has an eigenvalue with real part $-e_+(n_i)+a_++o(1)$.
A corresponding eigenvector has zero base projection, so its
nonzero quotient class gives
$\nm{N_i(t)}\ge\exp((-e_+(n_i)+a_++o(1))t)$.

On one wave of energy $n_i$, project the complexified tangent space
onto all fast and slow components. Its image is invariant and has
dimension at least $m$, since its slow projection is onto. By
intertwining, its eigenvalues occur in the tangent spectrum and in the
spectrum on that wave, counting algebraic multiplicities. The $m$
largest real parts on the wave come from the lower-right block in
\eqref{eq:exactblock} shifted back by $-n_i$. Thus some tangent
eigenvalue has real part at most $-n_i+a_-+o(1)$ and
$\nm{T_i(t)^{-1}}\ge\exp((n_i-a_-+o(1))t)$ by the spectral radius.
Multiplication gives
\[
 \nm{N_i(t)}\nm{T_i(t)^{-1}}
 \ge \exp\!\big((s(\theta_0)-e_+(n_i)+n_i+o(1))t\big),
\]
with $o(1)$ independent of $t$. For each fixed $i$ we compare with
\eqref{eq:uniformproduct} and let $t\to\infty$ to remove the prefactor.
Taking the lower limit in $i$ gives \eqref{eq:constupper}.
\end{proof}

\subsection{Rank, graph error and domination for the same reaction}
We now specialize to the spatially homogeneous system of
Corollary~\ref{cor:hom} under \eqref{eq:target}, where $D$ again denotes the
scalar coefficient in \eqref{eq:family}. Fix $R>1$ and $\Theta\in[0,\theta_*)$,
and let $\beta_{\sup}$ be the supremum of positive uniform relative exponents
on $P_n B_R$ over all choices of represented cuts $n=n(\ep)\to\infty$ with
$\ep n\to\Theta$ and all families of locally invariant $C^1$ graphs through
zero with uniformly bounded slopes. Setting $c_+=\max\{1,c\}$, we have
\begin{equation}\label{eq:threebounds}
 \frac{D_\Theta}{c_+}=\frac{(1-d)\Theta}{1-(1-d)\Theta},\qquad
 \beta_{\sup}+\omega\frac{D_\Theta}{c_+}=3-D-\omega .
\end{equation}
To verify \eqref{eq:threebounds}, observe that at the zero equilibrium ($W=0$)
we have $F=-I$ and the two rows of $h_v$ act by $cy$ and $x$.
Thus $K_\theta=(1-(1-d)\theta)^{-1}h_v$ and $\nm{h_v}=c_+$ in Euclidean
operator norm, giving the error formula. The mean response is diagonal
with
\[
 s(\Theta)=\Omega(\Theta)=D+\frac{\omega}{1-(1-d)\Theta}.
\]
Theorem~\ref{thm:optimal}(1) gives the upper bound $\beta_{\sup}\le
3-s(\Theta)$. Conversely, for every $0<\beta<3-s(\Theta)$, we can choose a
closed interval $J$ around $\Theta$ (one-sided at $\Theta=0$) with
$\sup_J\Omega<3-\beta$, so Theorems~\ref{thm:graphs} and~\ref{thm:limits}
achieve exponent $\beta$ on the fixed ball $P_n B_R$. Choosing $\mu\to0$ as in
Section~\ref{sec:flow} simultaneously attains the least limiting derivative
error $D_\Theta$ at zero by Corollary~\ref{cor:min}.

At the threshold $\Theta=\theta_*$, the graphs of Corollary~\ref{cor:hom}
still attain $D_{\theta_*}=c_+(3-D-\omega)/\omega$ in the limit (equal to
$c_+/3$ for the parameters of Figure~\ref{fig:edge}). No positive
uniform relative exponent is possible at zero for this graph class,
since $s(\theta_*)=3$. For $\Theta>\theta_*$ there is no uniformly
bounded, uniformly Lipschitz invariant family on $P_n B_R$, even
without requiring the graphs to pass through zero. This exclusion
uses the distinct equilibria with $W=W_*$.

Figure~\ref{fig:trade} displays \eqref{eq:threebounds} for the homogeneous
system with $d=1/2$, $D=5/3$, $\omega=1$ and $L_\alpha=5$.
The solid curve gives the least limiting $H^4$ derivative error at
zero on retained increments, divided by $c_+$. The dashed curve gives
the supremum of the relative exponents, with no assertion of attainment.
The shading marks the strict range $0<\beta<\beta_{\sup}$.

\begin{figure}[htbp]
\centering
\def\ErrorPlot{%
  (0.000000000,0.000000000) -- (0.010000000,0.005025126) -- (0.020000000,0.010101010) --
  (0.030000000,0.015228426) -- (0.040000000,0.020408163) -- (0.050000000,0.025641026) --
  (0.060000000,0.030927835) -- (0.070000000,0.036269430) -- (0.080000000,0.041666667) --
  (0.090000000,0.047120419) -- (0.100000000,0.052631579) -- (0.110000000,0.058201058) --
  (0.120000000,0.063829787) -- (0.130000000,0.069518717) -- (0.140000000,0.075268817) --
  (0.150000000,0.081081081) -- (0.160000000,0.086956522) -- (0.170000000,0.092896175) --
  (0.180000000,0.098901099) -- (0.190000000,0.104972376) -- (0.200000000,0.111111111) --
  (0.210000000,0.117318436) -- (0.220000000,0.123595506) -- (0.230000000,0.129943503) --
  (0.240000000,0.136363636) -- (0.250000000,0.142857143) -- (0.260000000,0.149425287) --
  (0.270000000,0.156069364) -- (0.280000000,0.162790698) -- (0.290000000,0.169590643) --
  (0.300000000,0.176470588) -- (0.310000000,0.183431953) -- (0.320000000,0.190476190) --
  (0.330000000,0.197604790) -- (0.340000000,0.204819277) -- (0.350000000,0.212121212) --
  (0.360000000,0.219512195) -- (0.370000000,0.226993865) -- (0.380000000,0.234567901) --
  (0.390000000,0.242236025) -- (0.400000000,0.250000000) -- (0.410000000,0.257861635) --
  (0.420000000,0.265822785) -- (0.430000000,0.273885350) -- (0.440000000,0.282051282) --
  (0.450000000,0.290322581) -- (0.460000000,0.298701299) -- (0.470000000,0.307189542) --
  (0.480000000,0.315789474) -- (0.490000000,0.324503311) -- (0.500000000,0.333333333)}
\def\RatePlot{%
  (0.000000000,0.333333333) -- (0.010000000,0.328308208) -- (0.020000000,0.323232323) --
  (0.030000000,0.318104907) -- (0.040000000,0.312925170) -- (0.050000000,0.307692308) --
  (0.060000000,0.302405498) -- (0.070000000,0.297063903) -- (0.080000000,0.291666667) --
  (0.090000000,0.286212914) -- (0.100000000,0.280701754) -- (0.110000000,0.275132275) --
  (0.120000000,0.269503546) -- (0.130000000,0.263814617) -- (0.140000000,0.258064516) --
  (0.150000000,0.252252252) -- (0.160000000,0.246376812) -- (0.170000000,0.240437158) --
  (0.180000000,0.234432234) -- (0.190000000,0.228360958) -- (0.200000000,0.222222222) --
  (0.210000000,0.216014898) -- (0.220000000,0.209737828) -- (0.230000000,0.203389831) --
  (0.240000000,0.196969697) -- (0.250000000,0.190476190) -- (0.260000000,0.183908046) --
  (0.270000000,0.177263969) -- (0.280000000,0.170542636) -- (0.290000000,0.163742690) --
  (0.300000000,0.156862745) -- (0.310000000,0.149901381) -- (0.320000000,0.142857143) --
  (0.330000000,0.135728543) -- (0.340000000,0.128514056) -- (0.350000000,0.121212121) --
  (0.360000000,0.113821138) -- (0.370000000,0.106339468) -- (0.380000000,0.098765432) --
  (0.390000000,0.091097308) -- (0.400000000,0.083333333) -- (0.410000000,0.075471698) --
  (0.420000000,0.067510549) -- (0.430000000,0.059447983) -- (0.440000000,0.051282051) --
  (0.450000000,0.043010753) -- (0.460000000,0.034632035) -- (0.470000000,0.026143791) --
  (0.480000000,0.017543860) -- (0.490000000,0.008830022) -- (0.500000000,0.000000000)}
\begin{tikzpicture}[fa picture]
 \draw[fa heavy,draw=faHigh] (4,64)--(13,64);
 \node[anchor=west,text=faHigh] at (14,64) {$D_\Theta/c_+=\Theta/(2-\Theta)$};
 \draw[fa heavy,fa dash,draw=faLow] (75,64)--(85,64);
 \node[anchor=west,text=faLow] at (86,64) {$\beta_{\sup}=1/3-\Theta/(2-\Theta)$};
 \begin{scope}[shift={(8,10)},x=166mm,y=134mm]
  \fill[draw=none,fill=faLow!11] \RatePlot --(0,0)--cycle;
  \draw[fa guide] (0,1/3)--(.5,1/3)--(.5,0);
  \draw[fa axis] (0,0)--(.55,0) node[below=1mm] {$\Theta$};
  \draw[fa axis] (0,0)--(0,.369);
  \node[left=.9mm] at (0,1/3) {$\frac13$};
  \node[below left=.7mm] at (0,0) {$0$};
  \draw (.25,0)--(.25,-.006) node[below=.5mm] {$\frac14$};
  \node[below=2mm] at (.5,0) {$\frac12$};
  \draw[draw=faHigh,fa heavy] \ErrorPlot;
  \draw[draw=faLow,fa heavy,fa dash] \RatePlot;
  \fill[draw=none,fill=faHigh] (0,0) circle[radius=.8mm] (.5,1/3) circle[radius=.96mm];
  \fill[draw=none,fill=faLow] (0,1/3) circle[radius=.8mm];
  \draw[draw=faLow,fill=white,line width=1pt] (.5,0) circle[radius=1.1mm];
  \node[fa label,text=faLow] at (.135,.155) {$0<\beta<\beta_{\sup}$};
 \end{scope}
 \node[fa head,text=faHigh] at (125,54.8) {At $\Theta=1/2$};
 \node[fa label,align=center] at (125,44) {Graphs approach from\\below. No positive uniform\\relative rate at zero.};
 \draw[fa rule] (103,35)--(147,35);
 \node[fa head] at (125,30) {For $\Theta>1/2$};
 \node[fa label,align=center] at (125,18.7) {No uniformly bounded,\\uniformly Lipschitz\\invariant family on $P_nB_R$.};
 \node[fa label] at (48,0) {Error and rate test at $W=0$};
 \node[fa label] at (124,0) {Exclusion via $W=W_*$};
\end{tikzpicture}
\caption{Error and rate in \eqref{eq:threebounds} for the system
of Corollary~\ref{cor:hom} with $d=1/2$, $D=5/3$, $\omega=1$,
$L_\alpha=5$ and $R>1$ (step $1/100$). Both curves concern $C^1$
graphs through zero with uniformly bounded slopes. At $\Theta=1/2$
the error endpoint is included and the open circle marks the
left limit of the rate supremum.}
\label{fig:trade}
\end{figure}

\subsection{Scope of the criterion}
The width condition \eqref{eq:introtest} is sharp as a sufficient criterion
over the full class \eqref{eq:branch}, although individual systems may admit
invariant graphs above this threshold. In the inertial-manifold setting,
Romanov \cite[proof of Proposition~3.5]{Rom} obtains a manifold for an
uncoupled system by taking the product of two scalar inertial manifolds.
Here we also need a common cut. Consider the direct product of two
systems \eqref{eq:scalar} with the same $d,c,\beta$ and with $\rho$
values differing by more than three. We can apply the construction
to both factors with common bounds, band and progression. Their product
restricts to a locally invariant graph over the ball even though the
width exceeds three. At zero, $s(\theta_0)=|\rho_1-\rho_2|>3$ for
every $0\le\theta_0<1$. By Proposition~\ref{prop:fast}(2) no such
family through zero admits a positive uniform relative exponent at
any of these limiting ratios.

A general criterion characterizing existence of exact invariant graphs
\emph{without} normal domination above the width threshold remains open.
Likewise, our results apply to the specified low-mode projections retaining
complete eigenspaces, leaving open a general theory for alternative
projections and for nonlinear graphs defined over the entire slow field.

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively to assist in developing and checking
the mathematical arguments, searching the literature, preparing and
revising the manuscript and its figures, and preparing and running
reproducibility checks. An additional AI system assisted with revising
the prose and presentation of the proofs and with updating the build
and verification records. The author takes responsibility for the
content of this article.

\end{document}